%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25.5mm,bottom=26mm,headheight=14pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,graphicx,xcolor,tikz,caption,fancyhdr,titlesec}
\usetikzlibrary{arrows.meta}
\usepackage[unicode,bookmarksnumbered=true]{hyperref}
\input glyphtounicode
\definecolor{ink}{HTML}{172F43}
\definecolor{sea}{HTML}{096562}
\definecolor{fog}{HTML}{EDF4F3}
\definecolor{thin}{HTML}{94AEAF}
\definecolor{coral}{HTML}{BC481D}
\definecolor{slate}{HTML}{455F73}
\definecolor{ice}{HTML}{C9E3DE}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={The ideal circle of the dyadic Cayley domain},pdfauthor={Mingli Yuan},
  pdfsubject={Prime ends, the complementary continuum and the Cayley tree},
  pdfkeywords={MSC 2020: 51M10, 30C20, 30C85, 28A80, 54F50, prime ends, Cayley tree, T-square, harmonic measure}}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\textcolor{sea}{\thesection}}{.75em}{}
\titlespacing*{\section}{0pt}{2.2ex plus 0.4ex}{1.2ex}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{sea}}{\thesubsection}{.75em}{}
\titlespacing*{\subsection}{0pt}{1.7ex plus 0.3ex}{.6ex}
\newtheoremstyle{result}{7pt}{7pt}{\itshape}{}{\bfseries\color{ink}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\W}{\mathcal W}
\newcommand{\cA}{\mathcal A}
\newcommand{\ph}{\varphi}
\newcommand{\Fb}{\overline F}
\newcommand{\Fbd}{\ell}
\newcommand{\diam}{\operatorname{diam}}
\newcommand{\inte}{\operatorname{int}}
\newcommand{\one}{\mathbf 1}
\newcommand{\rootw}{\varnothing}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{\color{ink}#1.\enspace}\ignorespaces}
\newcommand{\midtitle}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak\smallskip\noindent\ignorespaces}

\begin{document}
\thispagestyle{plain}
\noindent{\sffamily\small\color{sea}\textbf{HYPERBOLIC GEOMETRY}\hfill 23 December 2026}\par
\vspace{5pt}\noindent{\color{sea}\rule{\linewidth}{.6pt}}\par\vspace{8pt}
\noindent{\fontsize{20.4}{25}\selectfont\bfseries\color{ink}The ideal circle of the dyadic Cayley domain\par}
\vspace{8pt}
\noindent{\large Mingli Yuan}\quad{\sffamily\footnotesize\href{https://orcid.org/0000-0002-6202-5671}{ORCID 0000-0002-6202-5671}}\par
\vspace{11pt}
{\small\noindent\textbf{\color{sea}Abstract.\enspace}Equip the open T-square domain with its complete hyperbolic metric. The centers of the recursive squares embed the four-valent tree quasi-isometrically. Its ends form a Cantor subset of the ideal circle and land on the entire Euclidean boundary. We count the prime ends over each boundary point by its binary addresses and its incidences with finite squares. The count ranges from one to four and equals the number of complementary branches after deletion. At dyadic points a single grid refinement recovers this count. The gaps between word ends are indexed by cosets of the cyclic subgroup generated by the commutator. An exponential estimate gives zero angular measure and a dimension bound for the Cantor set. Harmonic measure typically sees two prime ends and uniform words see one. Uniform measures on dyadic boundary grids converge weakly to the word distribution, yet the proportions of grid points of multiplicity two, three and four tend to $1/4,1/2,1/4$.\par
\par}
\section{Where do the ideal points land?}\label{sec:intro}
How many geodesic rays from the center of a hyperbolic plane
can land at the same point of a Euclidean drawing? Start with an
open square. Put a half-size open square at each corner and repeat,
omitting the corner leading back into the parent. The union is dense
in a larger square. The boundary of the open union reaches halfway in from the frame.

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\input{fig-stages}\par\captionof{figure}{The first two panels show the open union. The third shows the outer frame, exposed sides and permanent seams through depth four. Removing the marked lower endpoint leaves three components, shown in blue, green and orange.}\label{fig:stages}\end{minipage}\par\medskip

At the marked point in Figure~\ref{fig:stages}, one ray arrives
through the initial square and two follow successively smaller squares.
Deleting the point leaves three branches. Theorems~\ref{thm:fiber}
and~\ref{thm:dual} explain the agreement at every point.
Theorems~\ref{thm:grid} and~\ref{thm:sampling} show what finite
grids recover and how sampling can change the answer.

The ideal circle belongs to the complete metric of curvature $-1$
on this open union. Its relation to the plane drawing is a continuous
landing map. The recursive tree singles out a Cantor subset of the
circle. Even though this subset lands on the whole boundary, a ray
chosen by angle almost surely misses it.

The T-square is familiar from recursive drawings \cite{Cornell,Think}.
Aguilar and Sabugo-Llamas \cite{Aguilar} used its tree to study
Friedrichs' inequality. We call the open union the \emph{dyadic
Cayley domain}. Its squares are indexed by the Cayley tree of the free
group on two generators. Section~\ref{sec:geometry} constructs the
domain and derives the boundary addresses from the way the squares
meet.
\clearpage
\section{The open domain and its Euclidean boundary}\label{sec:geometry}
Let $\W$ consist of the finite reduced words in
$\cA=\{A,B,A^{-1},B^{-1}\}$, including the empty word $\rootw$.
Consecutive letters cannot be inverses. Set
$\delta(A)=1$, $\delta(B)=i$ and $\delta(a^{-1})=-\delta(a)$. For
$w=a_1\cdots a_n$ define
\begin{equation}\label{eq:centers}
 z_w=\sum_{j=1}^n 2^{1-j}\delta(a_j),\qquad
 r_w=2^{-n},\qquad
 R_w=\{z:\|z-z_w\|_1\le r_w\},\quad Q_w=\inte R_w ,
\end{equation}
where $\|x+iy\|_1=|x|+|y|$. Let $S_w$ be the closed diamond with the
same center and twice the radius. Write
\[
 S=S_{\rootw},\qquad \Omega=\bigcup_{w\in\W}Q_w,\qquad E=S\setminus\Omega .
\]
The similarity $Tz=(1+i)z$ takes the diamonds to axis-parallel squares,
since $\|Tz\|_\infty=\|z\|_1$. In these coordinates $S=[-2,2]^2$ and
the letters, in the displayed order, have signs
\[
 (+,+),\qquad (-,+),\qquad (-,-),\qquad (+,-).
\]
A step is forbidden exactly when both signs change. We use these square
coordinates in geometric proofs and state explicitly when we return to $z$.

\begin{lemma}[Intersections]\label{lem:blocks}
Two distinct closed blocks $R_u,R_v$ meet precisely when one word is the
parent of the other. In that case $Q_u\cap Q_v$ is nonempty and convex,
and its closure is $R_u\cap R_v$. The domain $\Omega$ is simply connected.
\end{lemma}
\begin{proof}
Before imposing reduction, the four choices for the next center give
the four closed quadrants of $S_w$. The interiors of incomparable squares
$S_u,S_v$ are therefore disjoint, and $R_u\subset\inte S_u$.
Inside $S_{wa}$ the quadrant pointing back towards $z_w$ lies in $R_w$.
Each permitted grandchild square $S_{wab}$ has interior disjoint from
$R_w$, which separates $R_w$ from every block at least two levels below it.
A child is centered at a corner of its parent, so the overlap is a quarter
of the child, with the asserted closure property.

Adding open blocks in order of increasing length attaches each to the
preceding union along a single nonempty convex overlap. Van Kampen's
theorem gives simple connectivity at each finite stage. The image of
any loop is compact and hence lies in some finite stage.
\end{proof}

\begin{proposition}[The residual set and its addresses]\label{prop:residual}
For $n\ge0$,
\begin{equation}\label{eq:finite}
 E_n=S\setminus\bigcup_{|w|\le n}Q_w
   =\bigcup_{|v|=n+2}S_v,\qquad
 \frac{\mathrm{area}(E_n)}{\mathrm{area}(S)}=(3/4)^{n+1}.
\end{equation}
Consequently $\overline\Omega=S$, $\partial\Omega=E$ and
$E=\pi(\Sigma)$, where $\Sigma$ is the space of infinite reduced words
and $\pi(\alpha)=\lim_n z_{\alpha|n}$ for the length-$n$ prefix $\alpha|n$.
\end{proposition}
\begin{proof}
Put $X_m=\bigcup_{|v|=m}S_v$, so $X_1=S$. For $|wa|=m$ the only
open block of depth $m-1$ meeting $S_{wa}$ is $Q_w$, since each
such block lies strictly inside its own tile. In $S_{wa}$ deleting
$Q_w$ leaves the three closed quadrants $S_{wab}$, $b\ne a^{-1}$,
including their shared edges. Thus
$X_{m+1}=X_m\setminus\bigcup_{|w|=m-1}Q_w$. Each step keeps three
quarters of the area, proving \eqref{eq:finite}.

The set $E=\bigcap_m X_m$ has area zero. Hence $\Omega$ is dense in
$S$ and $\partial\Omega=E$. For $p\in E$ the tiles containing $p$
form a finitely branching tree of unbounded depth. An infinite branch
gives nested tiles shrinking to $p$. Conversely every infinite reduced
word gives such a branch and its limit survives all deletions.
\end{proof}

In particular, $\partial\overline{\Omega}=\partial S$ while
$\partial\Omega=E\supsetneq\partial S$. For example, $(0,1)$ in square
coordinates is on the root side and belongs to none of the open blocks.
Filling the square would erase it.
\clearpage
\section{The landing map}\label{sec:landing}
For a finite word $w$ let $[w]\subset\Sigma$ be its cylinder of extensions
and put $K_w=\pi([w])$. We use the product topology on $\Sigma$.
Agreement on a long prefix forces both landing points into the same
small square $S_w$, so $\pi$ is continuous.

\begin{lemma}\label{lem:local}
Every $K_w$ is connected. In particular $E$ is a locally connected continuum.
\end{lemma}
\begin{proof}
For $j\ge0$ take the union of $S_{wv}$ over all allowed extensions
of length $j$. These compact sets decrease to $K_w$. They are connected
by induction on $j$, simultaneously for all $w$. Indeed, for any two
adjacent permitted directions $a,b$ in the cyclic order, the two
subunions intersect at
\[
 \pi(wab^\infty)=\pi(wba^\infty)=z_w+r_w(\delta(a)+\delta(b)).
\]
Both words are reduced. The permitted directions form a connected path
or cycle in the four-cycle of directions. This proves the induction
and hence connectedness of the intersection.

At level $n$, the finitely many $K_w$ cover $E$ and have diameter at most
$4\cdot 2^{-n}$ in the original plane. The union of those containing
$p$ is connected, has diameter at most $8\cdot 2^{-n}$, and is a relative
neighborhood of $p$, since the other finitely many compact sets miss $p$.
These connected neighborhoods at every point imply local connectivity.
\end{proof}

Let $F:\D\to\Omega$ be the Riemann map with $F(0)=0$ and $F'(0)>0$,
and let $\ph=F^{-1}$. By Carath\'eodory's theorems
\cite[\S\S15--16, Thms.~15.9 and 16.6]{Milnor}, $\T=\partial\D$
parametrizes the prime ends and $F$ extends continuously to a map
$\Fb:\overline{\D}\to S$. Its image is $S$ by compactness.
A point of $\T$ cannot map into $\Omega$, by continuity of $\ph$
there. Thus the \emph{landing map} $\Fbd=\Fb|_{\T}$ maps onto $E$.

Equip $\Omega$ with the complete metric of curvature $-1$
\begin{equation}\label{eq:poincare}
 ds_\Omega=\lambda_\Omega(z)\,|dz|
   =\frac{2|\ph'(z)|}{1-|\ph(z)|^2}\,|dz|.
\end{equation}
Then $F$ is an isometry from the hyperbolic disk. The rays
$r\mapsto F(r\xi)$, $0\le r<1$, identify the ideal boundary with $\T$,
and $\Fbd(\xi)$ is their Euclidean limit. 

Every fiber of $\Fbd$ is totally disconnected. Otherwise it would contain
a nondegenerate arc. If the value on that arc were $p$, reflection of
$F-p$ across a smaller arc and the identity theorem would force $F=p$
everywhere. We will use this fact to prove uniqueness of individual
approaches before counting them.

\midtitle{The counting theorem}
Write
\[
 N(p)=\#\pi^{-1}(p),\qquad
 P=E\cap\bigcup_{w\in\W}R_w .
\]
Thus $P$ records the points reachable from inside a fixed finite block.
For $p\in E$ let $a(p)=\#\Fbd^{-1}(p)$.

\begin{theorem}\label{thm:fiber}
There is a continuous injection $\iota:\Sigma\to\T$ with
$\Fbd\circ\iota=\pi$. Its image $\Lambda$ is a Cantor set.
For every $p\in E$,
\begin{equation}\label{eq:fiber}
 \boxed{\displaystyle a(p)=N(p)+\one_P(p)\le4.}
\end{equation}
The restriction of $\Fbd$ to $\T\setminus\Lambda$ is a bijection onto $P$.
All four possible values of $a(p)$ occur.
\end{theorem}
Sections~\ref{sec:types} and~\ref{sec:bound} prove the theorem.
\clearpage
\section{Two ways to reach a boundary point}\label{sec:types}
For any $U\subset\Omega$ use the compact set
$C(U)=\overline{\ph(U)}\subset\overline{\D}$.
If $U$ is connected, so is $C(U)$, and $\Fb(C(U))\subset\overline U$.
For each word put
\[
 U_w=\bigcup_{\text{$v$ extends $w$}} Q_v ,
\]
including $Q_w$ itself. The overlaps in Lemma~\ref{lem:blocks} make $U_w$
connected.

\lead{An infinite word}
If $\alpha\in\Sigma$, the sets $C(U_{\alpha|n})$ are nested nonempty
compact connected sets. Their intersection maps under $\Fb$ into
$\bigcap_n S_{\alpha|n}=\{\pi(\alpha)\}\subset E$. Thus the intersection
lies on $\T$. It is connected and lies in a totally disconnected fiber,
so it consists of a single point $\iota(\alpha)$. In particular,
$\ph(z_{\alpha|n})\to\iota(\alpha)$. The diameters of these nested compact
sets tend to zero, since their intersection is a singleton. This proves
continuity of $\iota$ at $\alpha$.

\lead{A fixed block}
For $p\in E\cap R_v$, the intersections $Q_v\cap B(p,1/j)$ are nonempty
and convex. Applying the same argument to their images gives a single
limit $\eta_v(p)\in\T$ for \emph{every} approach to $p$ inside $Q_v$.
If $p$ lies in two closed blocks, it lies in the closure of their open
overlap by Lemma~\ref{lem:blocks}. Taking a sequence there shows the two
limits agree. Denote the result by $\eta(p)$.

\lead{Exhaustion}
Given $\xi\in\T$, choose $t_j\uparrow1$ and words $v_j$ with
$F(t_j\xi)\in Q_{v_j}$. If a subsequence of lengths is bounded,
a further subsequence lies in a fixed block, giving $\xi=\eta(\Fbd(\xi))$.
Otherwise $|v_j|\to\infty$. By successive extraction, a subsequence
agrees on every fixed initial segment with some $\alpha\in\Sigma$ for
all sufficiently large indices. Then $\xi$ lies in every
$C(U_{\alpha|n})$, so $\xi=\iota(\alpha)$.

\lead{Separation}
For a nonempty word $w$ with parent $w^-$, let $V_w$ be the union of
all open blocks whose words do not extend $w$. We have
\[
 \Omega=U_w\cup V_w,\qquad U_w\cap V_w=Q_w\cap Q_{w^-}.
\]
If $\xi\in C(U_w)\cap C(V_w)\cap\T$, join pairs of points of
$\ph(U_w)$ and $\ph(V_w)$ tending to $\xi$ by straight segments in $\D$.
Their images under $F$ must meet the overlap. The segments shrink to
$\xi$, so continuity implies
\begin{equation}\label{eq:separation}
 \Fbd(\xi)\in R_w\cap R_{w^-}.
\end{equation}
For two different infinite words, choose $w$ to end at the first
disagreement along one of them. The other lands in a sibling square
$S_{w'}$ disjoint from $R_w$, contradicting \eqref{eq:separation} if
the ends coincide. To distinguish $\iota(\alpha)$ from $\eta_v(p)$,
take $w=\alpha|n$ with $n\ge |v|+2$. Then $Q_v\subset V_w$ and
$R_v\cap R_w=\varnothing$.

It follows that $\iota$ embeds the compact, perfect, totally disconnected
space $\Sigma$ in the circle. The two types are disjoint and exhaustive,
which proves the equality in \eqref{eq:fiber} and the asserted bijection.

\midtitle{A useful finite approximation on the circle}
Define the compact set
\begin{equation}\label{eq:finite-circle}
 G_j=\bigcup_{|w|<j}\big(C(Q_w)\cap\T\big),\qquad G_0=\varnothing .
\end{equation}
It consists exactly of the ends accessible through a block of depth
less than $j$. Thus $G_j$ increases to $\T\setminus\Lambda$. In
particular a compact subset of $\T\setminus G_j$ stays a positive
distance from the closures of all those finitely many disk images.
This observation will allow boundary estimates without assuming that
$\ph$ has a single value at a multiply accessible point.
\clearpage
\section{The sharp bound and a single slit}\label{sec:bound}
In $T$-coordinates each coordinate of an address is a signed binary sum
$\sum_{j\ge1} 2^{1-j}\sigma_j$, with $\sigma_j=\pm1$.
For a coordinate $x$, replacing the signs by bits gives the binary
expansion of $(x+2)/4$. There are at most two choices, so $N(p)\le4$.
To exclude a fifth prime end we must do better on $P$.

\begin{lemma}\label{lem:side}
For each $w$, $E\cap R_w$ is a union of closed side segments with dyadic
endpoints in $T$-coordinates. For $p\in E$ let
$d=\#\{i:(Tp)_i\in(-2,2)\cap\mathbb Z[1/2]\}$ and
$m_p=\#\{v:p\in R_v\}$. Then $N(p)=2^{d-m_p}$, at most two on $P$.
\end{lemma}
\begin{proof}
Translate and rescale in the square coordinates to $R_w=[-1,1]^2$.
The only open blocks other than $Q_w$ meeting it are the children and
possibly the parent. At each corner a child covers the end quarter of
each incident side, excluding its inner endpoint. At a forbidden corner
the parent instead covers the incident sides up to their midpoints,
excluding the midpoints. This proves the segment assertion. In particular
the middle half of a side opposite the parent is fully exposed.

Now allow all sign pairs before imposing reduction. The $2^d$
expansions specify the eventual side of approach in each ambiguous
coordinate. If the first forbidden step produces $vaa^{-1}$, its tile
and all subsequent tiles lie in $R_v$. Thus $p\in R_v$, and the small
tile interiors approach from inside this block. Conversely, if
$p\in R_v$, every legal address starts with $v$ since
$R_v\subset\inte S_v$. Two more steps put the tile interior outside
$R_v$. Legality is therefore equivalent to eventual avoidance of
the interiors of all incident blocks by the tile interiors.

A block corner lies in another open block. Each incidence at $p\in E$
is consequently a side contact, fixing the outward choice of one
internal dyadic coordinate. Two incidences occur only at a parent--child
joint, where the side normals are perpendicular. The $m_p$ conditions
are independent, giving $N(p)=2^{d-m_p}$.
\end{proof}

The corner $T p=(2,2)$ has one address and no incident block. Consider the slit
\[
 L=\{t(1+i):1/2\le t\le1\},\qquad T(L)=\{(0,y):1\le y\le2\}.
\]
The zero coordinate has two sign strings, each constant after reversing
once at the second position. To avoid a simultaneous change the other coordinate starts with $++$.
Every tail giving the prescribed sum after these signs is allowed. Thus $L\subset E$. Only the lower endpoint lies on a finite block. Indeed,
every nonroot block lies strictly inside a first-level quadrant.
Thus $a=3$ at $y=1$, $a=4$ at interior dyadic heights, and $a=2$
at every other height, including $2$. This completes
Theorem~\ref{thm:fiber}.

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\input{fig-access}\par\captionof{figure}{The same slit in three views. Shortened arrows trace approaches along chains of block centers. The upward arrow at $y=1$ stays in the root. At $y=3/2$ four different words suffice. The background is truncated at depth six.}\label{fig:access}\end{minipage}\par\medskip
\clearpage
\section{The complement counts the same ideal points}\label{sec:dual}
Set $K=\widehat{\C}\setminus\Omega=E\cup(\widehat{\C}\setminus\inte S)$.
Write $b_X(p)$ for the number of connected components of $X\setminus\{p\}$.
The equality $b_K=a$ is the finite case of Schleicher's external-ray
lemma \cite[Lemma~A.8]{Schleicher}. Indeed $K$ is locally connected
by gluing $E$ to the closed exterior along the frame. Inversion
$z\mapsto1/z$ takes $K$ to a full plane continuum with exterior map
$1/F(1/z)$. We give the separation argument to identify the branches
of $E$ as well.

\begin{theorem}[Complementary branches]\label{thm:dual}
For every $p\in E$,
\begin{equation}\label{eq:dual}
 \boxed{\displaystyle b_K(p)=b_E(p)=a(p)=N(p)+\one_P(p).}
\end{equation}
The outer frame $\partial S$ is the only simple closed curve in $E$.
Each component of $E\setminus\partial S$ closes up to a dendrite meeting
the frame at exactly one point. In square coordinates the attachment
points are precisely the noncorner dyadic points on the four sides,
with one dendrite at each.
\end{theorem}

\begin{proof}
\emph{The branches.}
Deleting the fiber of $p$ leaves $k=a(p)$ open arcs. Their images are
connected and cover $E\setminus\{p\}$. If $k>1$, take the endpoints
of one arc. The images of the closed radii to them form a Jordan
curve through $0,p$ by interior injectivity. It meets $E$ only at $p$.
The images of the two open sectors lie on opposite sides, as one sees
locally across either radius by conformality. Landings other than $p$
remain on their respective sides since the curve misses them.
This separates the chosen arc image from all the others. For any $k$,
each image is relatively closed by compactness of the closed arc and
hence relatively open by finiteness. These images are the components.

The closed exterior with $p$ removed is connected and relatively closed
in $K\setminus\{p\}$. It meets the punctured residual set in the
nonempty connected set $\partial S\setminus\{p\}$. Adjoining it to that
one component preserves the finite closed partition.

\emph{The frame.}
A Jordan curve in $E$ encloses a region in $S$ by convexity. By
density and connectedness this region meets and then contains
$\Omega$. Its closure is $S$, so the Jordan curve is $\partial S$.

Let $D$ be a component off the frame. It is open in $E$ by local
connectivity and closed off the frame. Hence $\overline D$ meets the
frame by connectedness. The space $E$ has arbitrarily small
path-connected neighborhoods. Use the images of a fine subdivision
of $\T$ under $\Fbd$ and unite the pieces containing the given point
as in Lemma~\ref{lem:local}. Thus $D$ is path connected. At two distinct
contacts we could join points of $D$ to the frame in disjoint neighborhoods,
stopping at first contact. Joining the starting points in $D$ gives a
path containing an arc with interior in $D$ between distinct frame points.
Part of the frame closes this arc to a second Jordan curve.

Write $p_D$ for the unique contact. The identity on $\overline D$
and the constant $p_D$ on $E\setminus D$ agree on their closed overlap.
This retraction makes $\overline D$ a continuous image of the circle,
hence locally connected. It contains no Jordan curve and is a dendrite.

\emph{The attachment points.} For $p$ on the frame, each $D$ with $p_D=p$ is clopen after deleting $p$.
All other closures attach to the connected remaining frame. Thus
$b_E(p)=1+\#\{D:p_D=p\}$. No finite block reaches the frame. On its top
side the vertical signs are positive throughout and the horizontal
string has two choices exactly at noncorner dyadic positions. Symmetry
finishes the count.
\end{proof}

The distinction between local directions and global components matters.
At $(0,2)$ the two frame directions remain connected around the square,
leaving two components. At $(0,1)$ deletion separates the two arms
of the root side from each other and from the frame, as in
Figure~\ref{fig:stages}.
\clearpage
\midtitle{One refinement suffices at every dyadic point}
In square coordinates let $j$ be a nonnegative integer, $h=2^{-j}$
and $V_j=E\cap h\mathbb Z^2$. Form $H_j$ by joining pairs of vertices
of $V_j$ at distance $h$ along an axis. Include the edges as segments.

\begin{theorem}[Recovery from a finite grid]\label{thm:grid}
The graph $H_j$ lies in $E$, is connected and has just one cycle,
the frame. At every $p\in V_j$,
\begin{equation}\label{eq:grid}
 b_{H_{j+1}}(p)=a(p).
\end{equation}
The same equality holds at every finer level. It can fail in $H_j$.
\end{theorem}

\begin{proof}
In grid units, blocks through depth $j$ have integer boundaries and
side at least two. If such an open block meets the interior of a unit
edge, it contains an endpoint. The same holds at depth $j+1$, where both
center coordinates are odd and the radius is $1/2$. Before rescaling, deeper closed blocks miss the grid lines since each center
coordinate is an odd multiple of $2r_w$ and $4r_w$ divides $h$.
Hence the retained edges lie in $E$.

Every vertex is a corner of a unit cell $S_v$ in \eqref{eq:finite} for
$n=j$. Of its four corners in $E_j$, the odd--odd one is the center
of its parent block at depth $j+1$. The other three survive and form
a two-edge path. In $H_0$ the frame has four pendant edges, one at
each side midpoint. For $j\ge1$ the even--even vertices are exactly
$V_{j-1}$. Each new vertex has mixed parity. It has a neighbor by
the cell argument, and can only have even--even neighbors along
one axis. If it has two, it bisects an old edge. Conversely every old
edge is subdivided since it lies in $E$. Thus each step subdivides
edges and adds leaves, preserving connectivity and the unique cycle.

At $p\in V_j$ all incident blocks have depth at most $j$, since each
block at depth $j+1$ meets $h\mathbb Z^2$ only at its deleted center.
Of the $2+d$ directions into the closed square, exactly the $m_p$
inward normals enter an open block of depth at most $j$ in a
half-step. Indeed a nonincident block at those depths is at least
one grid unit away, and the incident sides have distinct normals
by Lemma~\ref{lem:side}. The new endpoint has a half-integral
coordinate, missing open blocks of depth $j+1$, and lies on an old
grid line, clear of all deeper blocks. The refined degree
is therefore $2+d-m_p$.

Deletion separates all incident edges except the two frame edges
at a frame vertex. Off the frame $d=2$ and $m_p=0,1,2$ give $4,3,2$
components. On it $m_p=0$ and $d=0,1$ give $1,2$. These counts agree
with \eqref{eq:fiber}. Iterate using $V_j\subset V_{j+1}$. At $(0,1)$
only the upward edge survives in $H_0$, yet $a=3$
(Figure~\ref{fig:grid}).
\end{proof}

The seams drawn in Figure~\ref{fig:stages} can also be read from the
addresses. On a side of $R_w$ with two permitted corners, prefix the
rotated slit addresses of Section~\ref{sec:bound} by $w$. This gives
the segment from the midpoint of that side to the corresponding edge
of $S_w$. Together with the exposed sides these segments are dense in
$E$, since every $S_w$ contains an exposed side.

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\input{fig-grid}\par\captionof{figure}{Delete the white vertex $(0,1)$. The unit grid misses both horizontal branches. The half grid recovers them, and further refinement preserves the count.}\label{fig:grid}\end{minipage}\par\medskip
\clearpage
\section{The tree inside the hyperbolic plane}\label{sec:tree}
Give the Cayley tree $\mathcal T$ of $G=F(A,B)$ its unit edge metric
$d_{\mathcal T}$. Map each vertex $w$ to $z_w$ and each edge linearly
to the Euclidean segment between its centers. Denote this map by $j$.
The next estimate explains why word ends occur in the ideal circle.

\begin{theorem}\label{thm:quasi}
For vertices $u,v$ with $m=d_{\mathcal T}(u,v)$,
\begin{equation}\label{eq:qi}
 \kappa(m-1)\le d_\Omega(z_u,z_v)\le M m,\qquad
 \kappa=\tfrac12\log(1+1/(4\sqrt2)),\quad M=6\sqrt2\log 2 .
\end{equation}
The map $j$ is a quasi-isometric embedding. Its map on ideal boundaries
is $\iota$, and every tree ray from the root stays at uniformly bounded
Hausdorff distance in $\Omega$ from the geodesic ray to its word end.
\end{theorem}

\begin{proof}
Use Euclidean boundary distance $\delta_E(z)$ and Manhattan boundary
distance $L_1(z)=\operatorname{dist}_1(z,E)$ in the original plane.
The Koebe quarter theorem and comparison with an inscribed disk
\cite[Thms.~8.2 and 8.6]{BM} give
\begin{equation}\label{eq:density}
 \frac{1}{2\delta_E(z)}\le\lambda_\Omega(z)
 \le\frac{2}{\delta_E(z)}\le\frac{2\sqrt2}{L_1(z)} .
\end{equation}
At fraction $t$ of the way from $z_w$ to $z_{wa}$, the two open blocks
give $L_1\ge r_w\max(1-t,t-1/2)>0$. Thus each edge has hyperbolic
length at most
\[
 2\sqrt2\left(\int_0^{3/4}\frac{dt}{1-t}
 +\int_{3/4}^1\frac{dt}{t-1/2}\right)=M.
\]

For the lower bound, write $v_0=u,\ldots,v_m=v$ for the vertices
of the tree path. Any path in $\Omega$ between the centers meets
$Q_{v_{i-1}}\cap Q_{v_i}$ at points $x_i$ in that order.
Indeed each center lies only in its own open block. Cutting the first
edge gives the two open sets of Section~\ref{sec:types}, so the path
must meet their overlap. The overlap point belongs to $Q_{v_i}$, on the starting side
of the next cut, and no third open block contains it. Iterate
on the remaining subpath.

Normalize $R_{v_i}$ to $[-1,1]^2$ in square coordinates. The overlaps
with children occupy corner squares of side $1/2$. The overlap with
the parent occupies the unit quadrant at the forbidden corner.
Two different overlaps are therefore at least $1/2$ apart. Returning
to the original plane gives
$|x_{i+1}-x_i|\ge r_{v_i}/(2\sqrt2)$, whereas
$\delta_E(x_i)\le2r_{v_i}$ by an exposed point of the block.
Along a curve of Euclidean arclength parameter $t$ from $x_i$, the
boundary distance is at most $\delta_E(x_i)+t$. Integrating the lower
bound in \eqref{eq:density} to $x_{i+1}$ costs at least
$\frac12\log(1+|x_{i+1}-x_i|/\delta_E(x_i))\ge\kappa$.
There are $m-1$ such intervals when $m\ge1$.

Points on an edge are within $M$ of a vertex, so the inequalities
extend to all tree points with an additive constant. By the Morse
lemma \cite[Thm.~1.1]{Morse}, the initial segments of each ray stay
a uniformly bounded Hausdorff distance from the geodesics joining
their endpoints. The vertex images in disk coordinates converge to
$\iota(\alpha)$ by Section~\ref{sec:types}. The corresponding geodesic
segments from the origin converge on bounded sets to the radius
ending there. Properness of the hyperbolic plane and the lower bound
in \eqref{eq:qi} pass the Hausdorff bound to the two limiting rays.
This identifies the boundary map.
\end{proof}
\clearpage
\subsection{Successive steps on a straight branch}\label{sec:metric}
The preceding bounds allow different hyperbolic edge lengths. Along one
straight branch we can go further and show that no two successive
lengths agree. We work throughout in the original complex coordinate
$z$, with the normalization in \eqref{eq:poincare}.

\begin{theorem}\label{thm:metric}
Set $f(z)=1+z/2$, $z_n=z_{A^n}=2(1-2^{-n})$ and
$d_n=d_\Omega(z_n,z_{n+1})$. The sequence $d_n$ is strictly decreasing,
and
\begin{equation}\label{eq:metric}
 d_n\ \downarrow\ d_{\Omega_\infty}(0,1)>\log4,\qquad
 \Omega_\infty=\bigcup_{n\ge0}f^{-n}(\Omega).
\end{equation}
The limit is the translation length of the automorphism $f$ of
$\Omega_\infty$.
\end{theorem}

\begin{proof}
If $Aw$ is reduced, $f(Q_w)=Q_{Aw}$. If $w$ starts with $A^{-1}$,
$Q_w$ lies in $\inte S_{A^{-1}}$ and $f(\inte S_{A^{-1}})\subset
Q_{\rootw}$, as seen from the southwest quadrant in square coordinates.
Thus $f(\Omega)\subset\Omega$. The image lies in the open northeast
quadrant in those coordinates and misses $0$. Strict Schwarz--Pick
\cite[Thm.~6.4]{BM} applied to $z_n,z_{n+1}$ gives $d_{n+1}<d_n$.

The increasing simply connected domains $\Omega_n=f^{-n}(\Omega)$
lie in the right-angle region $W=\{z:|\Im z|<2-\Re z\}$, which is
invariant under $f$. Their union is simply connected by compactness of
loops. It is a proper subdomain of $W$. Indeed $p_*=(1+i)/2\in W$
has an address beginning with $A$, for instance $AB(A^{-1})^\infty$.
Prefixing $A^n$ shows $f^n(p_*)\in E$ for all $n$. Thus $p_*$ is
missing at every scale. Strict Schwarz--Pick for the inclusion and the
map $z\mapsto(2-z)^2$ from $W$ onto the right half-plane yield
\[
 d_{\Omega_\infty}(0,1)>d_W(0,1)=\int_1^4 \frac{dt}{t}=\log4 .
\]

By conformal invariance $d_n=d_{\Omega_n}(0,1)\ge d_{\Omega_\infty}(0,1)$.
For a Riemann map $b:\D\to\Omega_\infty$ with $b(0)=0$, let $a=b^{-1}(1)$.
If $|a|<r<1$, the compact set $b(r\overline{\D})$ lies in $\Omega_n$
for all large $n$. Comparing with $b(r\D)$ gives
$d_n\le d_{\D}(0,a/r)$. Letting $r\uparrow1$ proves the limit.

Finally $f(\Omega_\infty)=\Omega_\infty$ by nesting. Conjugation
$z\mapsto\bar z$ preserves this domain. Its real locus is a complete
geodesic, as follows by choosing $b'(0)>0$ and using uniqueness to obtain
$b(\bar z)=\overline{b(z)}$. On this geodesic $f$ acts increasingly and
takes $0$ to $1$. It therefore acts by a nonzero translation. In
half-plane coordinates with this geodesic as the vertical axis, the
map is a positive dilation. The length of any path from $u$ to its
image bounds the absolute change in log height, with equality for the geodesic segment on the axis. Hence the infimum displacement is $d_{\Omega_\infty}(0,1)$.
\end{proof}

Even after arbitrarily many magnifications, the omitted point $p_*$
separates the limiting step from the value for the full angle.
The limiting distance is also the
model-distance formula of \cite[Lemma~3.16]{AB} applied to the inclusion
$\Omega\hookrightarrow\Omega_\infty$, with our metric normalization.

\midtitle{Why Manhattan depth gives a different metric}
Take $z=x+iy$ with $y>0$ and $|x|+y<1/2$. In square coordinates
both components of $Tz$ have modulus less than $1/2$. Moving a
component of largest modulus straight out to the nearest root side
reaches its exposed middle half by Lemma~\ref{lem:side}. Since $E$
misses the open root block, this point realizes the distance to all of
$E$. Consequently $L_1(z)=1-|x|-y$ throughout this triangle.

For the length element $e^u|dz|$ with $u=-\log L_1$, the curvature
measure is $-\Delta u=\Delta\log L_1$ in distributions. Off the axis its density
is $-2/L_1^2$ with respect to Euclidean area. Across $x=0$ the
one-sided values of $\partial_x\log L_1$ jump from $1/(1-y)$ to
$-1/(1-y)$. Integration by parts on the two half-triangles therefore
gives the additional line measure $-2\,dy/(1-y)$ on the axis.
This singular term persists for the depth of the full domain.
\clearpage
\subsection{Recovering the exact depth}
The estimate used in Theorem~\ref{thm:quasi} has a useful converse.
This also clarifies which lengths in the drawing are constant.

\begin{proposition}\label{prop:depth}
For $z\in\Omega$, with $t_+=\max(t,0)$,
\[
 L_1(z)=\max_w\big(r_w-\|z-z_w\|_1\big)_+ .
\]
The same formula holds for the distance to the complement of any finite
union containing the ancestors of every included block, taking the
maximum over the included blocks. In the length element
$ds_L=|dz|/L_1(z)$ every drawn center-to-child segment has length
$3\log 2$. On $\Omega$,
\[
 \tfrac12 ds_L\ \le\ ds_\Omega\ \le\ 2\sqrt2\,ds_L .
\]
\end{proposition}
\begin{proof}
Use the square coordinates, so the relevant norm is the supremum norm.
The maximum is a lower bound, attained in a block containing $z$ since
at most two open blocks do. Normalize a maximizing block to $(-1,1)^2$
and use the symmetries of the square to write the point as $(x,y)$,
where $0\le x\le y<1$. The maximum in these units is $M=1-y$.
If $(x,1)$ is outside the union, it realizes $M$.

Otherwise, by Lemma~\ref{lem:blocks}, that point is covered at the top
right corner. A child there has center $(1,1)$ and radius $1/2$.
Then $x>1/2$, and the penetration of $(x,y)$ in that child is
$x-1/2\le M$. The joint $(1/2,1)$ lies outside the open union and is
at distance $M$. A parent there has center $(2,2)$ and radius $2$.
In this case $x>0$ and the penetration in the parent is $x\le M$.
Use the joint $(0,1)$ instead. No third block covers either joint
by the intersection lemma.

On a segment towards a child, only the two adjacent blocks contribute
positive penetration. In the original coordinates at parameter $t$
the depth is exactly $r_w\max(1-t,t-1/2)$. Integrating as in
Theorem~\ref{thm:quasi} gives the segment length. The comparison of
length elements follows from \eqref{eq:density} and
$\delta_E\le L_1\le\sqrt2\,\delta_E$.
\end{proof}

Both path metrics are complete and the identity is bi-Lipschitz.
The value $3\log 2$ measures a specified path in $ds_L$. The distances
$d_n$ in Theorem~\ref{thm:metric} are measured in $ds_\Omega$.

At a center, the depth is also the minimum norm of the remaining
displacement among all continuations.
\[
 L_1(z_w)=\min_{\alpha\in[w]}\|\pi(\alpha)-z_w\|_1=r_w,\qquad
 \max_{\alpha\in[w]}\|\pi(\alpha)-z_w\|_1=2r_w .
\]
Indeed $K_w\subset S_w\setminus Q_w$, every exposed point of $R_w$
has prefix $w$, and repeating a permitted next letter attains the maximum.

\midtitle{A strict bound on the first intrinsic step}
In the original plane the four rays $i^j t(1+i)$, $t\ge1/2$,
$0\le j<4$, miss $\Omega$ by the slit in Section~\ref{sec:bound}
and the outer frame. Consequently $z^4\notin(-\infty,-1/4]$ in
$\Omega$. With principal square roots set
\[
 \chi(z)=\sqrt{1+4z^4},\qquad
 u(z)=\frac{\sqrt2\,z}{\sqrt{1+\chi(z)}} .
\]
Then $u^4=(\chi-1)/(\chi+1)$ has modulus less than one, because
$\Re\chi>0$. Also $z^2=u^2/(1-u^4)$, so the boundedness of $\Omega$
prevents $u$ from mapping onto $\D$. Strict Schwarz--Pick at
$0,1$ gives
\[
 \tanh(d_0/2)>u(1)=\sqrt{(\sqrt5-1)/2},\qquad
 \cosh d_0>2+\sqrt5>\cosh(3\log2)=65/16.
\]
The real diameter is geodesic by conjugation symmetry.
Even on that diameter the first intrinsic step is longer than
the drawn segment measured with $ds_L$.
\clearpage
\section{The open arcs between word ends}\label{sec:gaps}
Two word ends can have a common Euclidean landing point. A different
relation pairs the endpoints of a component of $\T\setminus\Lambda$.
We now identify every pair of the second kind.

Identify $\W$ with $G$ and reduce products of words. The action on $\Sigma$ is concatenation followed by
cancellation. Let $\rho$ cycle the directions $A,B,A^{-1},B^{-1}$ and put
\[
 c=ABA^{-1}B^{-1},\qquad
 c^{+\infty}=ccc\cdots,\qquad
 c^{-\infty}=c^{-1}c^{-1}c^{-1}\cdots .
\]

\begin{theorem}[Complementary arcs]\label{thm:gaps}
The gaps, i.e.\ the components of $\T\setminus\Lambda$, are indexed by the left cosets
$g\langle c\rangle$. The component indexed by $g\langle c\rangle$ has
endpoints
\begin{equation}\label{eq:pair}
 \iota(g c^{-\infty}),\qquad \iota(g c^{+\infty}).
\end{equation}
Its closed arc maps homeomorphically under $\Fbd$ to a rectifiable arc
made of countably many straight segments and their two limit points.
If $v$ is the vertex closest to the root on the associated tree path, the Euclidean
length of this arc in the original plane is $\sqrt 2\,r_v$.
\end{theorem}

\begin{proof}
Label each corner of $R_g$ by its direction $s\in\cA$ in the square
coordinates. The neighboring block that overlaps this corner is $R_{gs}$.
If $s$ cancels the last letter of $g$, that block is the parent. Let $I(g,s)$ be the exposed closed part of the
side from corner $\rho s$ to corner $s$, oriented in that order.
Lemma~\ref{lem:side} shows that it is a single nondegenerate segment.

At the terminal endpoint of this segment the next oriented segment is
given by
\begin{equation}\label{eq:turn}
 (g,s)\longmapsto(gs,\rho s).
\end{equation}
Indeed, at the top right corner $s=A$ of a normalized parent, the top
side ends at $(1/2,1)$. The child's left side starts there and runs up
to $(1/2,5/4)$. At the other joint $(1,1/2)$ the child's bottom side
runs left into the parent's right side. These are the two possible
directions across this edge. Rotation gives all others. The overlap
rectangle contributes exactly these two points to $E$. Thus the only
identifications between segments occur at the prescribed joints.

The map $\eta:P\to\T\setminus\Lambda$ of Section~\ref{sec:types} is
continuous on each segment. Indeed, $C(Q_g)\cap\T$ is compact and maps
bijectively under $\Fbd$ onto $E\cap R_g$, so the inverse there is
continuous. The state transition is invertible, and the underlying path never backtracks
because $\rho s\ne s^{-1}$. In particular a block never occurs twice
on this path. Each bi-infinite orbit of \eqref{eq:turn} gives
a continuous injective path $\R\to\T\setminus\Lambda$ by concatenation.
Its image is open in the circle, as is seen by restricting to small
intervals in a circle chart. The resulting disjoint open paths cover
$\T\setminus\Lambda$, so each is a component.

Every orbit has a state $(g,A)$, and four steps carry it to $(gc,A)$.
This proves the coset indexing. In each direction the path eventually
follows the successive prefixes of $g c^{\pm\infty}$. The nested compact
sets of Section~\ref{sec:types} then give the limits in \eqref{eq:pair}.
\clearpage
In the original coordinates one copy of $c$ contributes
$1+i/2-1/4-i/8$ and one copy of $c^{-1}$ contributes
$i+1/2-i/4-1/8$. Each repetition scales the contribution by $1/16$.
Summing gives
\begin{equation}\label{eq:limits}
 \pi(c^{+\infty})=\frac{4+2i}{5},\qquad
 \pi(c^{-\infty})=\frac{2+4i}{5}.
\end{equation}
Both square coordinates of these points are nondyadic. Deleting finitely
many signs or adjoining a finite prefix preserves this property. Thus
each endpoint in \eqref{eq:pair} has a unique address and lands outside
$P$. Their words differ because left multiplication by $g$ is invertible on $\Sigma$.
The two endpoints therefore have distinct landings. Since $\Fbd$ is injective
off $\Lambda$, it is injective on the closed arc and hence a homeomorphism
there.

A bi-infinite geodesic in a rooted tree has a unique vertex $v$ closest
to the root. At $v$ neither incident edge of the path leads to the parent.
The exposed side has length $r_v$ in square coordinates. At each of the
two vertices $j\ge1$ steps away, the parent is incident, leaving length
$2^{-j}r_v/2$. The total is
$r_v+2\sum_{j\ge1}2^{-j}r_v/2=2r_v$.
Dividing by the dilation factor of $T$ proves the length formula.
\end{proof}

\par\medskip\noindent\begin{minipage}{\linewidth}\centering
\input{fig-turns}\par\captionof{figure}{The top chain in square coordinates, with only its own blocks shaded to depth five. The highlighted chain approaches $(-2/5,6/5)$ on the left and $(2/5,6/5)$ on the right. The arrows in the enlarged view follow the first four turns on the right. The central dot on the long side is the three-access point of Figure~\ref{fig:access}.}\label{fig:turns}\end{minipage}\par\medskip

\midtitle{A circle obtained by a different identification}
Give the first letter probability $1/4$ and each subsequent permitted
choice probability $1/3$. Write $\nu$ for this probability on $\Sigma$.
The nonatomic measure $\iota_*\nu$ has support $\Lambda$.
Integrate it counterclockwise from a fixed point of $\Lambda$ and take
the cumulative value modulo one. This gives a continuous map
$\tau:\T\to\R/\mathbb Z$ of degree one. Two distinct points have equal
values exactly when one of the intervening open arcs misses $\Lambda$.
Thus the map collapses precisely the closed complementary arcs. Restricted
to $\Lambda$, it proves
\[
 \Sigma\big/\big(g c^{-\infty}\sim g c^{+\infty}
                  \text{ for }g\in G\big)\ \simeq\ \T .
\]
This is the circle decomposition for the boundary word of a
once-punctured torus \cite[Thm.~6.1]{Cashen}. See also
\cite[Thm.~1.3 and Rem.~1.4]{Manning} for the relative boundary. Here the actual arcs removed
by this quotient have been identified in a specific prime-end circle.
The quotient identifies the two words in \eqref{eq:limits}, whereas
$\pi$ separates them. In the opposite direction, summing the constant
tails gives $\pi(AB^\infty)=1+i=\pi(BA^\infty)$. In the square
chart the common landing point is $(0,2)$. Both coordinates are dyadic, so no gap
endpoint lands there. The two words remain distinct in the quotient.
\clearpage
\section{Harmonic measure and the distribution of words}\label{sec:harmonic}
Let $m$ be normalized angular measure on $\T$. Harmonic measure at $0$
in $\Omega$ is $\omega=\Fbd_*m$. In fact, the Poisson integral of a
continuous boundary function composed with $\Fbd$, transported by $\ph$,
solves the Dirichlet problem in $\Omega$. At any $p\in E$ all cluster
points of $\ph$ lie in the fiber over $p$, where these data agree.

\begin{theorem}[Depth estimate]\label{thm:tail}
For $G_j$ as in \eqref{eq:finite-circle}, one may take $q=6249/6250$ in the estimate
\begin{equation}\label{eq:tail}
 m(\T\setminus G_{2k})\le q^k \qquad(k=0,1,2,\ldots).
\end{equation}
In particular $m(\Lambda)=0$, although $\Fbd(\Lambda)=E$.
\end{theorem}

\begin{proof}
Fix $k\ge1$ and a compact $X\subset\T\setminus G_{2k}$. Let $h$ be the
Poisson integral of $\one_X$ on $\D$, composed with $\ph$. Then
$0\le h\le1$ and $h(0)=m(X)$. Consider $z\in Q_w$ with $|w|<2k$. In the formula
\[
 h(z)=\int_X\frac{1-|\ph(z)|^2}{|\xi-\ph(z)|^2}\,dm(\xi)
\]
the denominator is bounded away from zero because $C(Q_w)$ and $X$ are
disjoint compact sets. The numerator tends to zero as $z$ approaches
$E$, since $F$ maps compact subsets of $\D$ into compact subsets of
$\Omega$. Thus $h$ tends to zero at $E$ along every such block.

Put $D_j=\bigcup_{|v|<j}Q_v$ and $M_j=\sup\{h(z):z\in Q_v,\ |v|=j\}$.
For $0\le n\le 2k-2$ we claim that
\begin{equation}\label{eq:finite-max}
 h\le M_{n+2}\quad\text{in }D_{n+2}.
\end{equation}
A point of $\partial D_{n+2}$ in $\Omega$ lies in an open block of
depth at least $n+2$ touching a closed block of depth at most $n+1$.
Lemma~\ref{lem:blocks} forces depth $n+2$. At a point of $E$ the
limit from $D_{n+2}$ is zero by finiteness. Apply the maximum principle.

Normalize any $R_w$ of depth $n$ to $R=[-1,1]^2$ and orient it so the
parent, if present, lies towards the lower left. In these coordinates set
\[
 H=(-5/4,5/4)^2,\qquad J=[-1/4,1/4]\times\{1\}.
\]
The segment $J$ lies in $E$ by Lemma~\ref{lem:side}. No closed block at depth $n+2$ meets the open square $H$. Indeed, in a grandchild center
$u+v/2$, the sign pairs $u,v$ agree in at least one coordinate, giving
absolute value $3/2$ there. Its radius is $1/4$, so it can touch $\partial H$. Other blocks at
that depth lie outside $\inte S_w$. Hence $\partial D_{n+2}\cap H$
is contained in $E$.

For a conformal bijection $\psi:H\to\D$ integrate the Green kernel
\[
 V_0(z)=\int_J\log\left|
 \frac{1-\overline{\psi(t)}\psi(z)}{\psi(z)-\psi(t)}
 \right|\,d\mathcal H^1(t).
\]
The only local singularity is $-\log|z-t|$ plus a continuous term.
Its integral within distance $\delta$ is uniformly
$O(\delta|\log\delta|)$ for small $\delta$, proving continuity across
$J$. The kernel tends uniformly to zero for $t\in J$ as $z$ approaches
$\partial H$, since $\psi(J)$ is compact in $\D$ and $|\psi(z)|\to1$.
Positivity and harmonicity off $J$ follow from the disk kernel.
Put $V=V_0/2$.

For the upper bound, $H$ is contained in the disk of radius two.
By Schwarz--Pick, its Green kernel is bounded above by that disk's
kernel, hence by $\log(4/|z-t|)$. The integral is greatest for this
majorant at the midpoint of $J$, by projection and symmetry. Thus
$V_0\le (1+\log 16)/2<2$.
\clearpage
For $z\in R$, $t\in J$, the two straight segments via $0$ give
\[
 d_H(z,t)\le (2\sqrt2+\sqrt{17}/2)\log 5 < 5\log5 .
\]
Indeed, at fraction $u$ along either radial segment from $0$, the
boundary distance is at least $5/4-u$. Integrate the upper bound
in \eqref{eq:density} for $H$. The kernel
$-\log\tanh(d_H(z,t)/2)$ is at least $2e^{-d_H(z,t)}$.
As $J$ has length $1/2$, this gives $V(z)\ge1/6250$ on $R$.

On $H\cap D_{n+2}$ compare $h$ with $M_{n+2}(1-V)$. Both are
harmonic there since $J$ is omitted. On the boundary inside $H$,
$h$ tends to zero. On $\partial H$ use \eqref{eq:finite-max} and
$V=0$. The maximum principle gives $h\le M_{n+2}(1-V)$, whence
$M_n\le qM_{n+2}$. Therefore
$m(X)=h(0)\le M_0\le q^k M_{2k}\le q^k$. Inner regularity proves
\eqref{eq:tail}. Since $\Lambda=\bigcap_k(\T\setminus G_{2k})$,
we have $m(\Lambda)=0$.
\end{proof}

\subsection{Two typical multiplicities}
Let $\mu=\pi_*\nu$ be the distribution of the limit of a uniformly
chosen reduced word, with the letter probabilities of Section~\ref{sec:gaps}.
The sets $P$ and $E\setminus P$ distinguish two ways of sampling $E$.

\begin{theorem}\label{thm:measures}
The measure $\mu$ is Ahlfors regular of dimension $s=\log_2 3$, and
$\dim_{\mathrm H}E=s$. Harmonic measure $\omega$ and length
$\mathcal H^1|_P$ have the same null sets on $E$. In particular
$\omega\perp\mu$ and
\begin{equation}\label{eq:typical}
 a(p)=1\ \text{for $\mu$-almost every $p$},\qquad
 a(p)=2\ \text{for $\omega$-almost every $p$}.
\end{equation}
\end{theorem}

\begin{proof}
Every level-$n$ cylinder, $n\ge1$, has probability $1/(4\cdot3^{n-1})$.
A ball of radius comparable to $2^{-n}$ meets a bounded number of
level-$n$ squares by the grid structure. Conversely, for any $p\in E$
one can follow one of its addresses until the first scale at which
$4\cdot2^{-n}$ is smaller than the ball radius. The corresponding
cylinder maps entirely into the ball. Thus uniformly for $p\in E$ and
$0<r\le\diam E$,
\[
 c_1 r^s\le \mu(B(p,r))\le c_2 r^s
\]
for positive constants $c_1,c_2$. The upper mass bound gives the lower
dimension bound by summing over a cover. The $4\cdot3^{n-1}$ squares
give the reverse bound. Since $s>1$, every line has $\mu$-measure zero.
Off the countably many lines with a dyadic square coordinate both digit
strings are unique and $p\notin P$. This proves the first part of
\eqref{eq:typical}.

Theorem~\ref{thm:tail} and the bijection in Theorem~\ref{thm:fiber} give
$\omega(P)=1$. On the relative interior of any exposed segment,
$\ph$ restricted to the incident block extends continuously from that side
with boundary values $\eta(p)$ on $\T$. Schwarz reflection across the
segment gives a holomorphic extension locally. Its derivative cannot vanish
there. After straightening the target circle, a leading term of order
$d\ge2$ with real coefficient would take imaginary parts of both signs
in a half-disk. Thus $\eta$ is locally a smooth change of length parameter.

The countably many segment endpoints and points with two dyadic
coordinates have finite fibers and carry zero mass for both length and
$\omega$. The local changes of parameter, together with $m(\Lambda)=0$,
give the claimed equivalence of null sets. In fact on each open
segment the density relative to arclength is $|\ph'_v|/(2\pi)$,
using the extension from the incident block $Q_v$. At the remaining points of
$P$ the free coordinate in Lemma~\ref{lem:side} is nondyadic, so there is
exactly one address and one finite-block end. Finally $\mu(P)=0$,
which proves singularity. Singularity alone follows already from
$s>1$ and the dimension bound in \cite[Theorem~1]{JW}. The argument
above identifies the carrier $P$ and the typical fibers.
\end{proof}
\clearpage
\subsection{How large is the set of word ends?}\label{sec:dimension}
The decay in Theorem~\ref{thm:tail} gives more than zero length. For
the reverse estimate we use the relation between H\"older continuity
and hyperbolic distance studied by Becker and Pommerenke \cite{BP}.
The general boundary theorem \cite[Theorem~6.5(2)]{BS} also gives a
quasisymmetric embedding of the tree boundary. Here we give bounds
directly in the curvature $-1$ normalization.

\begin{theorem}\label{thm:dimension}
With $q=6249/6250$ from Theorem~\ref{thm:tail} and $s=\log_2 3$,
\begin{equation}\label{eq:dimension}
 0<\frac{s}{6\sqrt2}\ \le\ \dim_{\mathrm H}\Lambda\
 \le\ \frac{\log 9}{\log 9-\log q}<1 .
\end{equation}
Here $\Lambda$ has the ordinary metric of the unit circle.
\end{theorem}

\begin{proof}
Each $C(Q_w)\cap\T$ is a union of four closed arcs by
Lemma~\ref{lem:side} and the blockwise homeomorphism in
Theorem~\ref{thm:gaps}. Thus $G_{2k}$ is a union of at most $C9^k$
arcs, for an absolute constant $C$. For $k\ge1$ its complement covers
$\Lambda$ by at most that many intervals, of total normalized length at
most $q^k$. For $0<t<1$, concavity gives
\[
 \sum_I m(I)^t\le (C9^k)^{1-t}q^{kt}.
\]
The maximum diameter tends to zero. Whenever $9^{1-t}q^t<1$ the sum
also tends to zero, proving the upper bound.

For the lower bound use Section~\ref{sec:tree} to estimate the distance from the origin.
For $z\in Q_w$ put $r=r_w$ and $b=L_1(z)\le2r$, using an exposed
point of $R_w$. On the segment from $z$ to $z_w$ at fraction $t$ of
the journey, the inclusion $Q_w\subset\Omega$ and the Lipschitz property of
distance give $L_1\ge\max(tr,b-tr)$. Splitting the integral at
$b/(2r)$ bounds its length by $2\sqrt2(1+\log(2r/b))$.
Summing along the $|w|$ edges with the upper bound from
\eqref{eq:qi} and adding this last segment gives
\[
 d_\Omega(0,z)\le M|w|+2\sqrt2(1+\log(2r/b))
 \le 2\sqrt2+6\sqrt2\log(2/b).
\]
For $z=F(\zeta)$ the left side equals $\log((1+|\zeta|)/(1-|\zeta|))$.
With $\alpha=1/(6\sqrt2)$ we get $b\le C_1(1-|\zeta|)^\alpha$.
The Koebe quarter theorem \cite[Thm.~8.5]{BM} applied after a disk
automorphism gives
\[
 (1-|\zeta|^2)|F'(\zeta)|\le4\operatorname{dist}(z,E)\le4b.
\]
For two angles at small separation $u$, go radially in to radius $1-u$,
follow the shorter arc and return radially. Integrating the derivative
bound gives $O(u^\alpha)$ on each piece. Thus $\Fbd$ is $\alpha$-H\"older.
Since $\Fbd(\Lambda)=E$, the dimension inequality for H\"older images
gives $s\le \dim_{\mathrm H}\Lambda/\alpha$.
\end{proof}

\midtitle{What an exterior observer sees}
The interior of the full complement $K$ is
$\Omega^*=\widehat{\C}\setminus S$. Its boundary is the frame, and
the exterior Riemann map extends homeomorphically to that frame by the
Jordan case of Carath\'eodory's theorem. Regard exterior harmonic measure
$\omega^*$ at infinity as a measure on $E$. The three measures below
are pairwise singular. Each assigns mass one to its indicated set.
\[
 \begin{array}{c|ccc}
  \text{measure} & \omega^* & \omega & \mu\\ \hline
  \text{set of full measure} & \partial S & P &
                         E\setminus(P\cup\partial S)
 \end{array}
\]
Indeed $P$ misses the frame, and both are countable unions of segments. The exterior domain sees only the unique cycle of $E$.
\clearpage
\section{What a uniform boundary grid samples}\label{sec:sampling}
Uniform sampling of boundary grid points gives a different distribution
of multiplicities from sampling by angle or by infinite word. Use square
coordinates as in Theorem~\ref{thm:grid}, identifying $V_j$ with
the corresponding subset of $E$ in either chart. Let $\mu_j$ be
uniform on $V_j$ and let $n_i(j)$ count its points with $a(p)=i$.

\begin{theorem}[Position and multiplicity]\label{thm:sampling}
For $L=2^j$ and $B=3^j$ the $16B+4L$ points of $V_j$ have the following multiplicities.
\[
\begin{array}{c|rrrr}
 i&1&2&3&4\\ \hline
 n_i(j)&4&4B+16L-8&8B-8L+4&4B-4L
\end{array}
\]
On $E\times\{1,2,3,4\}$ we have weak convergence
\begin{equation}\label{eq:joint}
 (\mathrm{id},a)_*\mu_j\ \longrightarrow\
 \mu\otimes\big(\tfrac14\delta_2+\tfrac12\delta_3+\tfrac14\delta_4\big).
\end{equation}
In particular $\mu_j$ converges weakly to $\mu$, even though
$a=1$ almost everywhere for $\mu$. The count $a$ is Borel by
Lemma~\ref{lem:side} and \eqref{eq:fiber}.
\end{theorem}

\begin{proof}
The closed square contains $(4L+1)^2$ grid points.
The root removes $(2L-1)^2$. A block of depth $n$ between $1$ and $j$
has radius $r=L/2^n$. It removes $(2r-1)^2-(r-1)^2$ new points,
subtracting the overlap with its parent. Each block one level beyond
$j$ removes only its center. Thus
\[
 |V_j|=(4L+1)^2-(2L-1)^2-
 \sum_{n=1}^j 4\cdot3^{n-1}\big(3(L/2^n)^2-2L/2^n\big)-4B
 =16B+4L .
\]
The $16L$ frame vertices give four corners of multiplicity one and
$16L-4$ points of multiplicity two. Off the frame, multiplicity two
occurs exactly at the joints by Lemma~\ref{lem:side} and \eqref{eq:fiber}.
Every nonroot block through depth $j$ has two such joints with its
parent, both on the grid. They are distinct since no three closed
blocks meet. Deeper blocks cannot meet $V_j$ by the proof of
Theorem~\ref{thm:grid}. This gives $4(B-1)$ joints.

To separate the two remaining counts, each of the $12B$ unit cells
in the proof of Theorem~\ref{thm:grid} contributes three surviving
corners. Each such corner has exactly one address with that cell's
prefix. After the prefix both signs point constantly to that corner,
and only the deleted corner would require a reversal. Counting these
incidences by addresses gives
\[
 36B=4+2(16L-4)+4(B-1)+2n_3(j)+4n_4(j).
\]
Together with the total count this proves the table.

Fix $i\in\{2,3,4\}$ and $k\ge1$. Given length-$k$ prefixes $w,w'$,
rotate about the center of $S_w$ by a multiple of $\pi/2$ aligning
their last directions, then translate the center to that of $S_{w'}$.
Both centers are grid points for $j\ge k$. In $\inte S_w$ every
address starts with $w$. Replacing $w$ by $w'$ and rotating all tail
directions preserves reduction, including the first tail step, and
gives a bijection on addresses. Thus $N$ is preserved. At interior
grid points $d=2$, so $N$ determines $a$ by Lemma~\ref{lem:side} and
\eqref{eq:fiber}. All tile interiors have equal counts of type $i$.

For fixed $k$ the tile boundaries contain $O_k(2^j)$ grid points.
Dividing by $n_i(j)$ gives $O_k((2/3)^j)$. Thus conditioning on $a=i$ gives
each interior limiting mass
$1/(4\cdot3^{k-1})$, equal to its $\mu$-mass since lines are
$\mu$-null. For a continuous test function the error from replacing
it by a constant on each interior is bounded by its oscillation at
scale $4\sqrt2\,2^{-k}$. First let $j\to\infty$, then $k\to\infty$.
Each conditional law tends weakly to $\mu$. The table gives the
weights in \eqref{eq:joint}, with $n_1(j)/|V_j|\to0$.
\end{proof}
\clearpage
\section{What the different measurements see}\label{sec:comparison}
At $p_*=(1+i)/2$, the words $AB(A^{-1})^\infty$ and
$BA(B^{-1})^\infty$ give two prime ends. The approach through the
initial square gives a third. In the complement, deleting $p_*$
separates the two side branches from each other and from the part
meeting the frame. Filling the square makes $p_*$ an interior point
at finite hyperbolic distance. Only the frame remains as boundary,
and the Riemann map of the filled square extends homeomorphically
to it.

\midtitle{Sampling the landing point}
A geodesic ray with uniform initial angle almost surely arrives through
a finite block and shares its landing point with one word end.
Indeed away from the countably many joints the reflected inverse
map in Theorem~\ref{thm:measures} is locally invertible on the open
side, so a terminal part of the ray lies in the block.
Sampling an infinite word almost surely gives a landing point with
no second approach. Both distributions give positive mass to every
relative neighborhood in $E$ by continuity and surjectivity.

Uniform grids approach the latter distribution when tested on
continuous functions of position. For example, at mesh $1/128$,
\[
\begin{array}{c|rrrr|r}
a(p)&1&2&3&4&\text{total}\\\hline
\#\text{ points}&4&10\,788&16\,476&8\,236&35\,504.
\end{array}
\]
For $j\ge1$ deletion in $H_j$ undercounts exactly on
$V_j\setminus V_{j-1}$. Old vertices are exact by Theorem~\ref{thm:grid}.
At a new vertex, say even--odd in grid units, both horizontal
neighbors are missing. At least one horizontal half-step is available.
Off the frame at most one horizontal normal is excluded.
On the frame the inward step survives. Subdivision retains all old directions.
Thus $H_7$ undercounts at $35\,504-11\,920=23\,584$ vertices.
Using $H_8$ corrects them all.

By Theorem~\ref{thm:sampling} the mean count on these grids tends to
three, while its integral against the weak limit is one. In fact all
four multiplicity classes are dense in $E$. For multiplicities two,
three and four use the conditional limits in \eqref{eq:joint} and
full support of $\mu$. For one use Theorem~\ref{thm:measures}.
The counting function is discontinuous everywhere.

\midtitle{Measuring the gaps}
Each gap has a unique nearest vertex on its tree path as in
Theorem~\ref{thm:gaps}. At the root there are four choices of exposed
side. At a nonroot vertex two sides have neither end at the parent
corner. These and only these give paths nearest the root there.
Consequently there are four gaps of plane length $\sqrt2$ and
$8\cdot3^{n-1}$ of length $\sqrt2\,2^{-n}$ for each $n\ge1$.
The sum of the $t$th powers of the plane lengths converges exactly
when $t>\log_2 3$.

The corresponding angular lengths are different data. If $\tau$ is the
circle quotient of Section~\ref{sec:gaps}, then
$\tau_*m=\sum_I m(I)\delta_{\tau(I)}$, summing over the open gaps, since
$m(\Lambda)=0$. Here $\tau(I)$ denotes the single image point. Determining
these weights and the exact dimension of $\Lambda$ remains open in
this analysis. The complement alone gives the count at a point.
The word labels require the marked tree.

\input{governance}

\end{document}

%% file: fig-stages.tex
\begingroup
\newcommand{\sqblock}[3]{\pgfpathrectangle{\pgfpointxy{#1}{#2}}{\pgfpointxy{#3}{#3}}}
\begin{tikzpicture}[font=\small\sffamily]

\begin{scope}[shift={(0.0cm,0)},x=1.07cm,y=1.07cm]
\fill[fog] (-2,-2) rectangle (2,2);
\begin{scope}[x=0.2675cm,y=0.2675cm]
\pgfsetfillcolor{ink}
\sqblock{-4}{-4}{8}
\sqblock{2}{2}{4}
\sqblock{-6}{2}{4}
\sqblock{-6}{-6}{4}
\sqblock{2}{-6}{4}
\sqblock{5}{5}{2}
\sqblock{1}{5}{2}
\sqblock{5}{1}{2}
\sqblock{-3}{5}{2}
\sqblock{-7}{5}{2}
\sqblock{-7}{1}{2}
\sqblock{-7}{-3}{2}
\sqblock{-7}{-7}{2}
\sqblock{-3}{-7}{2}
\sqblock{5}{-3}{2}
\sqblock{1}{-7}{2}
\sqblock{5}{-7}{2}
\pgfusepath{fill}
\end{scope}
\draw[draw=thin,line width=.4pt] (-2,-2) rectangle (2,2);
\draw[white,line width=2.35pt] (0,1) -- (0,2);
\draw[coral,line width=1.25pt] (0,1) -- (0,2);
\filldraw[draw=white,fill=coral,line width=.45pt] (0,1) circle[radius=2.15pt];
\filldraw[draw=white,fill=coral,line width=.45pt] (0,2) circle[radius=2.15pt];
\node[below=4pt,ink] at (0,-2) {Depth $2$};
\end{scope}
\begin{scope}[shift={(5.1cm,0)},x=1.07cm,y=1.07cm]
\fill[fog] (-2,-2) rectangle (2,2);
\begin{scope}[x=0.0334375cm,y=0.0334375cm]
\pgfsetfillcolor{ink}
\sqblock{-32}{-32}{64}
\sqblock{16}{16}{32}
\sqblock{-48}{16}{32}
\sqblock{-48}{-48}{32}
\sqblock{16}{-48}{32}
\sqblock{40}{40}{16}
\sqblock{8}{40}{16}
\sqblock{40}{8}{16}
\sqblock{-24}{40}{16}
\sqblock{-56}{40}{16}
\sqblock{-56}{8}{16}
\sqblock{-56}{-24}{16}
\sqblock{-56}{-56}{16}
\sqblock{-24}{-56}{16}
\sqblock{40}{-24}{16}
\sqblock{8}{-56}{16}
\sqblock{40}{-56}{16}
\sqblock{52}{52}{8}
\sqblock{36}{52}{8}
\sqblock{52}{36}{8}
\sqblock{20}{52}{8}
\sqblock{4}{52}{8}
\sqblock{4}{36}{8}
\sqblock{52}{20}{8}
\sqblock{36}{4}{8}
\sqblock{52}{4}{8}
\sqblock{-12}{52}{8}
\sqblock{-28}{52}{8}
\sqblock{-12}{36}{8}
\sqblock{-44}{52}{8}
\sqblock{-60}{52}{8}
\sqblock{-60}{36}{8}
\sqblock{-60}{20}{8}
\sqblock{-60}{4}{8}
\sqblock{-44}{4}{8}
\sqblock{-44}{-12}{8}
\sqblock{-60}{-12}{8}
\sqblock{-60}{-28}{8}
\sqblock{-60}{-44}{8}
\sqblock{-60}{-60}{8}
\sqblock{-44}{-60}{8}
\sqblock{-12}{-44}{8}
\sqblock{-28}{-60}{8}
\sqblock{-12}{-60}{8}
\sqblock{52}{-12}{8}
\sqblock{36}{-12}{8}
\sqblock{52}{-28}{8}
\sqblock{4}{-44}{8}
\sqblock{4}{-60}{8}
\sqblock{20}{-60}{8}
\sqblock{52}{-44}{8}
\sqblock{36}{-60}{8}
\sqblock{52}{-60}{8}
\sqblock{58}{58}{4}
\sqblock{50}{58}{4}
\sqblock{58}{50}{4}
\sqblock{42}{58}{4}
\sqblock{34}{58}{4}
\sqblock{34}{50}{4}
\sqblock{58}{42}{4}
\sqblock{50}{34}{4}
\sqblock{58}{34}{4}
\sqblock{26}{58}{4}
\sqblock{18}{58}{4}
\sqblock{26}{50}{4}
\sqblock{10}{58}{4}
\sqblock{2}{58}{4}
\sqblock{2}{50}{4}
\sqblock{2}{42}{4}
\sqblock{2}{34}{4}
\sqblock{10}{34}{4}
\sqblock{58}{26}{4}
\sqblock{50}{26}{4}
\sqblock{58}{18}{4}
\sqblock{34}{10}{4}
\sqblock{34}{2}{4}
\sqblock{42}{2}{4}
\sqblock{58}{10}{4}
\sqblock{50}{2}{4}
\sqblock{58}{2}{4}
\sqblock{-6}{58}{4}
\sqblock{-14}{58}{4}
\sqblock{-6}{50}{4}
\sqblock{-22}{58}{4}
\sqblock{-30}{58}{4}
\sqblock{-30}{50}{4}
\sqblock{-6}{42}{4}
\sqblock{-14}{34}{4}
\sqblock{-6}{34}{4}
\sqblock{-38}{58}{4}
\sqblock{-46}{58}{4}
\sqblock{-38}{50}{4}
\sqblock{-54}{58}{4}
\sqblock{-62}{58}{4}
\sqblock{-62}{50}{4}
\sqblock{-62}{42}{4}
\sqblock{-62}{34}{4}
\sqblock{-54}{34}{4}
\sqblock{-54}{26}{4}
\sqblock{-62}{26}{4}
\sqblock{-62}{18}{4}
\sqblock{-62}{10}{4}
\sqblock{-62}{2}{4}
\sqblock{-54}{2}{4}
\sqblock{-38}{10}{4}
\sqblock{-46}{2}{4}
\sqblock{-38}{2}{4}
\sqblock{-38}{-6}{4}
\sqblock{-46}{-6}{4}
\sqblock{-38}{-14}{4}
\sqblock{-54}{-6}{4}
\sqblock{-62}{-6}{4}
\sqblock{-62}{-14}{4}
\sqblock{-62}{-22}{4}
\sqblock{-62}{-30}{4}
\sqblock{-54}{-30}{4}
\sqblock{-54}{-38}{4}
\sqblock{-62}{-38}{4}
\sqblock{-62}{-46}{4}
\sqblock{-62}{-54}{4}
\sqblock{-62}{-62}{4}
\sqblock{-54}{-62}{4}
\sqblock{-38}{-54}{4}
\sqblock{-46}{-62}{4}
\sqblock{-38}{-62}{4}
\sqblock{-6}{-38}{4}
\sqblock{-14}{-38}{4}
\sqblock{-6}{-46}{4}
\sqblock{-30}{-54}{4}
\sqblock{-30}{-62}{4}
\sqblock{-22}{-62}{4}
\sqblock{-6}{-54}{4}
\sqblock{-14}{-62}{4}
\sqblock{-6}{-62}{4}
\sqblock{58}{-6}{4}
\sqblock{50}{-6}{4}
\sqblock{58}{-14}{4}
\sqblock{42}{-6}{4}
\sqblock{34}{-6}{4}
\sqblock{34}{-14}{4}
\sqblock{58}{-22}{4}
\sqblock{50}{-30}{4}
\sqblock{58}{-30}{4}
\sqblock{10}{-38}{4}
\sqblock{2}{-38}{4}
\sqblock{2}{-46}{4}
\sqblock{2}{-54}{4}
\sqblock{2}{-62}{4}
\sqblock{10}{-62}{4}
\sqblock{26}{-54}{4}
\sqblock{18}{-62}{4}
\sqblock{26}{-62}{4}
\sqblock{58}{-38}{4}
\sqblock{50}{-38}{4}
\sqblock{58}{-46}{4}
\sqblock{34}{-54}{4}
\sqblock{34}{-62}{4}
\sqblock{42}{-62}{4}
\sqblock{58}{-54}{4}
\sqblock{50}{-62}{4}
\sqblock{58}{-62}{4}
\sqblock{61}{61}{2}
\sqblock{57}{61}{2}
\sqblock{61}{57}{2}
\sqblock{53}{61}{2}
\sqblock{49}{61}{2}
\sqblock{49}{57}{2}
\sqblock{61}{53}{2}
\sqblock{57}{49}{2}
\sqblock{61}{49}{2}
\sqblock{45}{61}{2}
\sqblock{41}{61}{2}
\sqblock{45}{57}{2}
\sqblock{37}{61}{2}
\sqblock{33}{61}{2}
\sqblock{33}{57}{2}
\sqblock{33}{53}{2}
\sqblock{33}{49}{2}
\sqblock{37}{49}{2}
\sqblock{61}{45}{2}
\sqblock{57}{45}{2}
\sqblock{61}{41}{2}
\sqblock{49}{37}{2}
\sqblock{49}{33}{2}
\sqblock{53}{33}{2}
\sqblock{61}{37}{2}
\sqblock{57}{33}{2}
\sqblock{61}{33}{2}
\sqblock{29}{61}{2}
\sqblock{25}{61}{2}
\sqblock{29}{57}{2}
\sqblock{21}{61}{2}
\sqblock{17}{61}{2}
\sqblock{17}{57}{2}
\sqblock{29}{53}{2}
\sqblock{25}{49}{2}
\sqblock{29}{49}{2}
\sqblock{13}{61}{2}
\sqblock{9}{61}{2}
\sqblock{13}{57}{2}
\sqblock{5}{61}{2}
\sqblock{1}{61}{2}
\sqblock{1}{57}{2}
\sqblock{1}{53}{2}
\sqblock{1}{49}{2}
\sqblock{5}{49}{2}
\sqblock{5}{45}{2}
\sqblock{1}{45}{2}
\sqblock{1}{41}{2}
\sqblock{1}{37}{2}
\sqblock{1}{33}{2}
\sqblock{5}{33}{2}
\sqblock{13}{37}{2}
\sqblock{9}{33}{2}
\sqblock{13}{33}{2}
\sqblock{61}{29}{2}
\sqblock{57}{29}{2}
\sqblock{61}{25}{2}
\sqblock{53}{29}{2}
\sqblock{49}{29}{2}
\sqblock{49}{25}{2}
\sqblock{61}{21}{2}
\sqblock{57}{17}{2}
\sqblock{61}{17}{2}
\sqblock{37}{13}{2}
\sqblock{33}{13}{2}
\sqblock{33}{9}{2}
\sqblock{33}{5}{2}
\sqblock{33}{1}{2}
\sqblock{37}{1}{2}
\sqblock{45}{5}{2}
\sqblock{41}{1}{2}
\sqblock{45}{1}{2}
\sqblock{61}{13}{2}
\sqblock{57}{13}{2}
\sqblock{61}{9}{2}
\sqblock{49}{5}{2}
\sqblock{49}{1}{2}
\sqblock{53}{1}{2}
\sqblock{61}{5}{2}
\sqblock{57}{1}{2}
\sqblock{61}{1}{2}
\sqblock{-3}{61}{2}
\sqblock{-7}{61}{2}
\sqblock{-3}{57}{2}
\sqblock{-11}{61}{2}
\sqblock{-15}{61}{2}
\sqblock{-15}{57}{2}
\sqblock{-3}{53}{2}
\sqblock{-7}{49}{2}
\sqblock{-3}{49}{2}
\sqblock{-19}{61}{2}
\sqblock{-23}{61}{2}
\sqblock{-19}{57}{2}
\sqblock{-27}{61}{2}
\sqblock{-31}{61}{2}
\sqblock{-31}{57}{2}
\sqblock{-31}{53}{2}
\sqblock{-31}{49}{2}
\sqblock{-27}{49}{2}
\sqblock{-3}{45}{2}
\sqblock{-7}{45}{2}
\sqblock{-3}{41}{2}
\sqblock{-15}{37}{2}
\sqblock{-15}{33}{2}
\sqblock{-11}{33}{2}
\sqblock{-3}{37}{2}
\sqblock{-7}{33}{2}
\sqblock{-3}{33}{2}
\sqblock{-35}{61}{2}
\sqblock{-39}{61}{2}
\sqblock{-35}{57}{2}
\sqblock{-43}{61}{2}
\sqblock{-47}{61}{2}
\sqblock{-47}{57}{2}
\sqblock{-35}{53}{2}
\sqblock{-39}{49}{2}
\sqblock{-35}{49}{2}
\sqblock{-51}{61}{2}
\sqblock{-55}{61}{2}
\sqblock{-51}{57}{2}
\sqblock{-59}{61}{2}
\sqblock{-63}{61}{2}
\sqblock{-63}{57}{2}
\sqblock{-63}{53}{2}
\sqblock{-63}{49}{2}
\sqblock{-59}{49}{2}
\sqblock{-59}{45}{2}
\sqblock{-63}{45}{2}
\sqblock{-63}{41}{2}
\sqblock{-63}{37}{2}
\sqblock{-63}{33}{2}
\sqblock{-59}{33}{2}
\sqblock{-51}{37}{2}
\sqblock{-55}{33}{2}
\sqblock{-51}{33}{2}
\sqblock{-51}{29}{2}
\sqblock{-55}{29}{2}
\sqblock{-51}{25}{2}
\sqblock{-59}{29}{2}
\sqblock{-63}{29}{2}
\sqblock{-63}{25}{2}
\sqblock{-63}{21}{2}
\sqblock{-63}{17}{2}
\sqblock{-59}{17}{2}
\sqblock{-59}{13}{2}
\sqblock{-63}{13}{2}
\sqblock{-63}{9}{2}
\sqblock{-63}{5}{2}
\sqblock{-63}{1}{2}
\sqblock{-59}{1}{2}
\sqblock{-51}{5}{2}
\sqblock{-55}{1}{2}
\sqblock{-51}{1}{2}
\sqblock{-35}{13}{2}
\sqblock{-39}{13}{2}
\sqblock{-35}{9}{2}
\sqblock{-47}{5}{2}
\sqblock{-47}{1}{2}
\sqblock{-43}{1}{2}
\sqblock{-35}{5}{2}
\sqblock{-39}{1}{2}
\sqblock{-35}{1}{2}
\sqblock{-35}{-3}{2}
\sqblock{-39}{-3}{2}
\sqblock{-35}{-7}{2}
\sqblock{-43}{-3}{2}
\sqblock{-47}{-3}{2}
\sqblock{-47}{-7}{2}
\sqblock{-35}{-11}{2}
\sqblock{-39}{-15}{2}
\sqblock{-35}{-15}{2}
\sqblock{-51}{-3}{2}
\sqblock{-55}{-3}{2}
\sqblock{-51}{-7}{2}
\sqblock{-59}{-3}{2}
\sqblock{-63}{-3}{2}
\sqblock{-63}{-7}{2}
\sqblock{-63}{-11}{2}
\sqblock{-63}{-15}{2}
\sqblock{-59}{-15}{2}
\sqblock{-59}{-19}{2}
\sqblock{-63}{-19}{2}
\sqblock{-63}{-23}{2}
\sqblock{-63}{-27}{2}
\sqblock{-63}{-31}{2}
\sqblock{-59}{-31}{2}
\sqblock{-51}{-27}{2}
\sqblock{-55}{-31}{2}
\sqblock{-51}{-31}{2}
\sqblock{-51}{-35}{2}
\sqblock{-55}{-35}{2}
\sqblock{-51}{-39}{2}
\sqblock{-59}{-35}{2}
\sqblock{-63}{-35}{2}
\sqblock{-63}{-39}{2}
\sqblock{-63}{-43}{2}
\sqblock{-63}{-47}{2}
\sqblock{-59}{-47}{2}
\sqblock{-59}{-51}{2}
\sqblock{-63}{-51}{2}
\sqblock{-63}{-55}{2}
\sqblock{-63}{-59}{2}
\sqblock{-63}{-63}{2}
\sqblock{-59}{-63}{2}
\sqblock{-51}{-59}{2}
\sqblock{-55}{-63}{2}
\sqblock{-51}{-63}{2}
\sqblock{-35}{-51}{2}
\sqblock{-39}{-51}{2}
\sqblock{-35}{-55}{2}
\sqblock{-47}{-59}{2}
\sqblock{-47}{-63}{2}
\sqblock{-43}{-63}{2}
\sqblock{-35}{-59}{2}
\sqblock{-39}{-63}{2}
\sqblock{-35}{-63}{2}
\sqblock{-3}{-35}{2}
\sqblock{-7}{-35}{2}
\sqblock{-3}{-39}{2}
\sqblock{-11}{-35}{2}
\sqblock{-15}{-35}{2}
\sqblock{-15}{-39}{2}
\sqblock{-3}{-43}{2}
\sqblock{-7}{-47}{2}
\sqblock{-3}{-47}{2}
\sqblock{-27}{-51}{2}
\sqblock{-31}{-51}{2}
\sqblock{-31}{-55}{2}
\sqblock{-31}{-59}{2}
\sqblock{-31}{-63}{2}
\sqblock{-27}{-63}{2}
\sqblock{-19}{-59}{2}
\sqblock{-23}{-63}{2}
\sqblock{-19}{-63}{2}
\sqblock{-3}{-51}{2}
\sqblock{-7}{-51}{2}
\sqblock{-3}{-55}{2}
\sqblock{-15}{-59}{2}
\sqblock{-15}{-63}{2}
\sqblock{-11}{-63}{2}
\sqblock{-3}{-59}{2}
\sqblock{-7}{-63}{2}
\sqblock{-3}{-63}{2}
\sqblock{61}{-3}{2}
\sqblock{57}{-3}{2}
\sqblock{61}{-7}{2}
\sqblock{53}{-3}{2}
\sqblock{49}{-3}{2}
\sqblock{49}{-7}{2}
\sqblock{61}{-11}{2}
\sqblock{57}{-15}{2}
\sqblock{61}{-15}{2}
\sqblock{45}{-3}{2}
\sqblock{41}{-3}{2}
\sqblock{45}{-7}{2}
\sqblock{37}{-3}{2}
\sqblock{33}{-3}{2}
\sqblock{33}{-7}{2}
\sqblock{33}{-11}{2}
\sqblock{33}{-15}{2}
\sqblock{37}{-15}{2}
\sqblock{61}{-19}{2}
\sqblock{57}{-19}{2}
\sqblock{61}{-23}{2}
\sqblock{49}{-27}{2}
\sqblock{49}{-31}{2}
\sqblock{53}{-31}{2}
\sqblock{61}{-27}{2}
\sqblock{57}{-31}{2}
\sqblock{61}{-31}{2}
\sqblock{13}{-35}{2}
\sqblock{9}{-35}{2}
\sqblock{13}{-39}{2}
\sqblock{5}{-35}{2}
\sqblock{1}{-35}{2}
\sqblock{1}{-39}{2}
\sqblock{1}{-43}{2}
\sqblock{1}{-47}{2}
\sqblock{5}{-47}{2}
\sqblock{5}{-51}{2}
\sqblock{1}{-51}{2}
\sqblock{1}{-55}{2}
\sqblock{1}{-59}{2}
\sqblock{1}{-63}{2}
\sqblock{5}{-63}{2}
\sqblock{13}{-59}{2}
\sqblock{9}{-63}{2}
\sqblock{13}{-63}{2}
\sqblock{29}{-51}{2}
\sqblock{25}{-51}{2}
\sqblock{29}{-55}{2}
\sqblock{17}{-59}{2}
\sqblock{17}{-63}{2}
\sqblock{21}{-63}{2}
\sqblock{29}{-59}{2}
\sqblock{25}{-63}{2}
\sqblock{29}{-63}{2}
\sqblock{61}{-35}{2}
\sqblock{57}{-35}{2}
\sqblock{61}{-39}{2}
\sqblock{53}{-35}{2}
\sqblock{49}{-35}{2}
\sqblock{49}{-39}{2}
\sqblock{61}{-43}{2}
\sqblock{57}{-47}{2}
\sqblock{61}{-47}{2}
\sqblock{37}{-51}{2}
\sqblock{33}{-51}{2}
\sqblock{33}{-55}{2}
\sqblock{33}{-59}{2}
\sqblock{33}{-63}{2}
\sqblock{37}{-63}{2}
\sqblock{45}{-59}{2}
\sqblock{41}{-63}{2}
\sqblock{45}{-63}{2}
\sqblock{61}{-51}{2}
\sqblock{57}{-51}{2}
\sqblock{61}{-55}{2}
\sqblock{49}{-59}{2}
\sqblock{49}{-63}{2}
\sqblock{53}{-63}{2}
\sqblock{61}{-59}{2}
\sqblock{57}{-63}{2}
\sqblock{61}{-63}{2}
\pgfusepath{fill}
\end{scope}
\draw[draw=thin,line width=.4pt] (-2,-2) rectangle (2,2);
\draw[white,line width=2.35pt] (0,1) -- (0,2);
\draw[coral,line width=1.25pt] (0,1) -- (0,2);
\filldraw[draw=white,fill=coral,line width=.45pt] (0,1) circle[radius=2.15pt];
\filldraw[draw=white,fill=coral,line width=.45pt] (0,2) circle[radius=2.15pt];
\node[below=4pt,ink] at (0,-2) {Depth $5$};
\end{scope}
\begin{scope}[shift={(10.2cm,0)},x=1.07cm,y=1.07cm]
\begin{scope}[x=.0334375cm,y=.0334375cm]
\newcommand{\twig}[4]{\pgfpathmoveto{\pgfpointxy{#1}{#2}}\pgfpathlineto{\pgfpointxy{#3}{#4}}}
\pgfsetstrokecolor{slate}
\pgfsetlinewidth{.46pt}
\twig{-64}{-64}{-64}{64}
\twig{-62}{-61}{-62}{-59}
\twig{-62}{-53}{-62}{-51}
\twig{-62}{-45}{-62}{-43}
\twig{-62}{-37}{-62}{-35}
\twig{-62}{-29}{-62}{-27}
\twig{-62}{-21}{-62}{-19}
\twig{-62}{-13}{-62}{-11}
\twig{-62}{-5}{-62}{-3}
\twig{-62}{3}{-62}{5}
\twig{-62}{11}{-62}{13}
\twig{-62}{19}{-62}{21}
\twig{-62}{27}{-62}{29}
\twig{-62}{35}{-62}{37}
\twig{-62}{43}{-62}{45}
\twig{-62}{51}{-62}{53}
\twig{-62}{59}{-62}{61}
\twig{-60}{-64}{-60}{-62}
\twig{-60}{-58}{-60}{-54}
\twig{-60}{-50}{-60}{-46}
\twig{-60}{-42}{-60}{-38}
\twig{-60}{-34}{-60}{-30}
\twig{-60}{-26}{-60}{-22}
\twig{-60}{-18}{-60}{-14}
\twig{-60}{-10}{-60}{-6}
\twig{-60}{-2}{-60}{2}
\twig{-60}{6}{-60}{10}
\twig{-60}{14}{-60}{18}
\twig{-60}{22}{-60}{26}
\twig{-60}{30}{-60}{34}
\twig{-60}{38}{-60}{42}
\twig{-60}{46}{-60}{50}
\twig{-60}{54}{-60}{58}
\twig{-60}{62}{-60}{64}
\twig{-58}{-61}{-58}{-60}
\twig{-58}{-52}{-58}{-51}
\twig{-58}{-45}{-58}{-44}
\twig{-58}{-36}{-58}{-35}
\twig{-58}{-29}{-58}{-28}
\twig{-58}{-20}{-58}{-19}
\twig{-58}{-13}{-58}{-12}
\twig{-58}{-4}{-58}{-3}
\twig{-58}{3}{-58}{4}
\twig{-58}{12}{-58}{13}
\twig{-58}{19}{-58}{20}
\twig{-58}{28}{-58}{29}
\twig{-58}{35}{-58}{36}
\twig{-58}{44}{-58}{45}
\twig{-58}{51}{-58}{52}
\twig{-58}{60}{-58}{61}
\twig{-56}{-64}{-56}{-60}
\twig{-56}{-52}{-56}{-44}
\twig{-56}{-36}{-56}{-28}
\twig{-56}{-20}{-56}{-12}
\twig{-56}{-4}{-56}{4}
\twig{-56}{12}{-56}{20}
\twig{-56}{28}{-56}{36}
\twig{-56}{44}{-56}{52}
\twig{-56}{60}{-56}{64}
\twig{-54}{-61}{-54}{-60}
\twig{-54}{-36}{-54}{-35}
\twig{-54}{-29}{-54}{-28}
\twig{-54}{-4}{-54}{-3}
\twig{-54}{3}{-54}{4}
\twig{-54}{28}{-54}{29}
\twig{-54}{35}{-54}{36}
\twig{-54}{60}{-54}{61}
\twig{-52}{-64}{-52}{-62}
\twig{-52}{-58}{-52}{-56}
\twig{-52}{-40}{-52}{-38}
\twig{-52}{-34}{-52}{-30}
\twig{-52}{-26}{-52}{-24}
\twig{-52}{-8}{-52}{-6}
\twig{-52}{-2}{-52}{2}
\twig{-52}{6}{-52}{8}
\twig{-52}{24}{-52}{26}
\twig{-52}{30}{-52}{34}
\twig{-52}{38}{-52}{40}
\twig{-52}{56}{-52}{58}
\twig{-52}{62}{-52}{64}
\twig{-50}{-61}{-50}{-59}
\twig{-50}{-37}{-50}{-35}
\twig{-50}{-29}{-50}{-27}
\twig{-50}{-5}{-50}{-3}
\twig{-50}{3}{-50}{5}
\twig{-50}{27}{-50}{29}
\twig{-50}{35}{-50}{37}
\twig{-50}{59}{-50}{61}
\twig{-48}{-64}{-48}{-56}
\twig{-48}{-40}{-48}{-24}
\twig{-48}{-8}{-48}{8}
\twig{-48}{24}{-48}{40}
\twig{-48}{56}{-48}{64}
\twig{-46}{-61}{-46}{-59}
\twig{-46}{-5}{-46}{-3}
\twig{-46}{3}{-46}{5}
\twig{-46}{59}{-46}{61}
\twig{-44}{-64}{-44}{-62}
\twig{-44}{-58}{-44}{-56}
\twig{-44}{-8}{-44}{-6}
\twig{-44}{-2}{-44}{2}
\twig{-44}{6}{-44}{8}
\twig{-44}{56}{-44}{58}
\twig{-44}{62}{-44}{64}
\twig{-42}{-61}{-42}{-60}
\twig{-42}{-4}{-42}{-3}
\twig{-42}{3}{-42}{4}
\twig{-42}{60}{-42}{61}
\twig{-40}{-64}{-40}{-60}
\twig{-40}{-52}{-40}{-48}
\twig{-40}{-16}{-40}{-12}
\twig{-40}{-4}{-40}{4}
\twig{-40}{12}{-40}{16}
\twig{-40}{48}{-40}{52}
\twig{-40}{60}{-40}{64}
\twig{-38}{-61}{-38}{-60}
\twig{-38}{-52}{-38}{-51}
\twig{-38}{-13}{-38}{-12}
\twig{-38}{-4}{-38}{-3}
\twig{-38}{3}{-38}{4}
\twig{-38}{12}{-38}{13}
\twig{-38}{51}{-38}{52}
\twig{-38}{60}{-38}{61}
\twig{-36}{-64}{-36}{-62}
\twig{-36}{-58}{-36}{-54}
\twig{-36}{-50}{-36}{-48}
\twig{-36}{-16}{-36}{-14}
\twig{-36}{-10}{-36}{-6}
\twig{-36}{-2}{-36}{2}
\twig{-36}{6}{-36}{10}
\twig{-36}{14}{-36}{16}
\twig{-36}{48}{-36}{50}
\twig{-36}{54}{-36}{58}
\twig{-36}{62}{-36}{64}
\twig{-34}{-61}{-34}{-59}
\twig{-34}{-53}{-34}{-51}
\twig{-34}{-13}{-34}{-11}
\twig{-34}{-5}{-34}{-3}
\twig{-34}{3}{-34}{5}
\twig{-34}{11}{-34}{13}
\twig{-34}{51}{-34}{53}
\twig{-34}{59}{-34}{61}
\twig{-32}{-64}{-32}{-48}
\twig{-32}{-16}{-32}{16}
\twig{-32}{48}{-32}{64}
\twig{-30}{-61}{-30}{-59}
\twig{-30}{-53}{-30}{-51}
\twig{-30}{51}{-30}{53}
\twig{-30}{59}{-30}{61}
\twig{-28}{-64}{-28}{-62}
\twig{-28}{-58}{-28}{-54}
\twig{-28}{-50}{-28}{-48}
\twig{-28}{48}{-28}{50}
\twig{-28}{54}{-28}{58}
\twig{-28}{62}{-28}{64}
\twig{-26}{-61}{-26}{-60}
\twig{-26}{-52}{-26}{-51}
\twig{-26}{51}{-26}{52}
\twig{-26}{60}{-26}{61}
\twig{-24}{-64}{-24}{-60}
\twig{-24}{-52}{-24}{-48}
\twig{-24}{48}{-24}{52}
\twig{-24}{60}{-24}{64}
\twig{-22}{-61}{-22}{-60}
\twig{-22}{60}{-22}{61}
\twig{-20}{-64}{-20}{-62}
\twig{-20}{-58}{-20}{-56}
\twig{-20}{56}{-20}{58}
\twig{-20}{62}{-20}{64}
\twig{-18}{-61}{-18}{-59}
\twig{-18}{59}{-18}{61}
\twig{-16}{-64}{-16}{-56}
\twig{-16}{-40}{-16}{-32}
\twig{-16}{56}{-16}{64}
\twig{-14}{-61}{-14}{-59}
\twig{-14}{-37}{-14}{-35}
\twig{-14}{59}{-14}{61}
\twig{-12}{-64}{-12}{-62}
\twig{-12}{-58}{-12}{-56}
\twig{-12}{-40}{-12}{-38}
\twig{-12}{-34}{-12}{-32}
\twig{-12}{56}{-12}{58}
\twig{-12}{62}{-12}{64}
\twig{-10}{-61}{-10}{-60}
\twig{-10}{-36}{-10}{-35}
\twig{-10}{60}{-10}{61}
\twig{-8}{-64}{-8}{-60}
\twig{-8}{-52}{-8}{-44}
\twig{-8}{-36}{-8}{-32}
\twig{-8}{44}{-8}{52}
\twig{-8}{60}{-8}{64}
\twig{-6}{-61}{-6}{-60}
\twig{-6}{-52}{-6}{-51}
\twig{-6}{-45}{-6}{-44}
\twig{-6}{-36}{-6}{-35}
\twig{-6}{44}{-6}{45}
\twig{-6}{51}{-6}{52}
\twig{-6}{60}{-6}{61}
\twig{-4}{-64}{-4}{-62}
\twig{-4}{-58}{-4}{-54}
\twig{-4}{-50}{-4}{-46}
\twig{-4}{-42}{-4}{-38}
\twig{-4}{-34}{-4}{-32}
\twig{-4}{38}{-4}{42}
\twig{-4}{46}{-4}{50}
\twig{-4}{54}{-4}{58}
\twig{-4}{62}{-4}{64}
\twig{-2}{-61}{-2}{-59}
\twig{-2}{-53}{-2}{-51}
\twig{-2}{-45}{-2}{-43}
\twig{-2}{-37}{-2}{-35}
\twig{-2}{35}{-2}{37}
\twig{-2}{43}{-2}{45}
\twig{-2}{51}{-2}{53}
\twig{-2}{59}{-2}{61}
\twig{0}{-64}{0}{-32}
\twig{0}{32}{0}{64}
\twig{2}{-61}{2}{-59}
\twig{2}{-53}{2}{-51}
\twig{2}{-45}{2}{-43}
\twig{2}{-37}{2}{-35}
\twig{2}{35}{2}{37}
\twig{2}{43}{2}{45}
\twig{2}{51}{2}{53}
\twig{2}{59}{2}{61}
\twig{4}{-64}{4}{-62}
\twig{4}{-58}{4}{-54}
\twig{4}{-50}{4}{-46}
\twig{4}{-42}{4}{-38}
\twig{4}{-34}{4}{-32}
\twig{4}{38}{4}{42}
\twig{4}{46}{4}{50}
\twig{4}{54}{4}{58}
\twig{4}{62}{4}{64}
\twig{6}{-61}{6}{-60}
\twig{6}{-52}{6}{-51}
\twig{6}{-45}{6}{-44}
\twig{6}{-36}{6}{-35}
\twig{6}{44}{6}{45}
\twig{6}{51}{6}{52}
\twig{6}{60}{6}{61}
\twig{8}{-64}{8}{-60}
\twig{8}{-52}{8}{-44}
\twig{8}{-36}{8}{-32}
\twig{8}{44}{8}{52}
\twig{8}{60}{8}{64}
\twig{10}{-61}{10}{-60}
\twig{10}{-36}{10}{-35}
\twig{10}{60}{10}{61}
\twig{12}{-64}{12}{-62}
\twig{12}{-58}{12}{-56}
\twig{12}{-40}{12}{-38}
\twig{12}{-34}{12}{-32}
\twig{12}{56}{12}{58}
\twig{12}{62}{12}{64}
\twig{14}{-61}{14}{-59}
\twig{14}{-37}{14}{-35}
\twig{14}{59}{14}{61}
\twig{16}{-64}{16}{-56}
\twig{16}{-40}{16}{-32}
\twig{16}{56}{16}{64}
\twig{18}{-61}{18}{-59}
\twig{18}{59}{18}{61}
\twig{20}{-64}{20}{-62}
\twig{20}{-58}{20}{-56}
\twig{20}{56}{20}{58}
\twig{20}{62}{20}{64}
\twig{22}{-61}{22}{-60}
\twig{22}{60}{22}{61}
\twig{24}{-64}{24}{-60}
\twig{24}{-52}{24}{-48}
\twig{24}{48}{24}{52}
\twig{24}{60}{24}{64}
\twig{26}{-61}{26}{-60}
\twig{26}{-52}{26}{-51}
\twig{26}{51}{26}{52}
\twig{26}{60}{26}{61}
\twig{28}{-64}{28}{-62}
\twig{28}{-58}{28}{-54}
\twig{28}{-50}{28}{-48}
\twig{28}{48}{28}{50}
\twig{28}{54}{28}{58}
\twig{28}{62}{28}{64}
\twig{30}{-61}{30}{-59}
\twig{30}{-53}{30}{-51}
\twig{30}{51}{30}{53}
\twig{30}{59}{30}{61}
\twig{32}{-64}{32}{-48}
\twig{32}{-16}{32}{16}
\twig{32}{48}{32}{64}
\twig{34}{-61}{34}{-59}
\twig{34}{-53}{34}{-51}
\twig{34}{-13}{34}{-11}
\twig{34}{-5}{34}{-3}
\twig{34}{3}{34}{5}
\twig{34}{11}{34}{13}
\twig{34}{51}{34}{53}
\twig{34}{59}{34}{61}
\twig{36}{-64}{36}{-62}
\twig{36}{-58}{36}{-54}
\twig{36}{-50}{36}{-48}
\twig{36}{-16}{36}{-14}
\twig{36}{-10}{36}{-6}
\twig{36}{-2}{36}{2}
\twig{36}{6}{36}{10}
\twig{36}{14}{36}{16}
\twig{36}{48}{36}{50}
\twig{36}{54}{36}{58}
\twig{36}{62}{36}{64}
\twig{38}{-61}{38}{-60}
\twig{38}{-52}{38}{-51}
\twig{38}{-13}{38}{-12}
\twig{38}{-4}{38}{-3}
\twig{38}{3}{38}{4}
\twig{38}{12}{38}{13}
\twig{38}{51}{38}{52}
\twig{38}{60}{38}{61}
\twig{40}{-64}{40}{-60}
\twig{40}{-52}{40}{-48}
\twig{40}{-16}{40}{-12}
\twig{40}{-4}{40}{4}
\twig{40}{12}{40}{16}
\twig{40}{48}{40}{52}
\twig{40}{60}{40}{64}
\twig{42}{-61}{42}{-60}
\twig{42}{-4}{42}{-3}
\twig{42}{3}{42}{4}
\twig{42}{60}{42}{61}
\twig{44}{-64}{44}{-62}
\twig{44}{-58}{44}{-56}
\twig{44}{-8}{44}{-6}
\twig{44}{-2}{44}{2}
\twig{44}{6}{44}{8}
\twig{44}{56}{44}{58}
\twig{44}{62}{44}{64}
\twig{46}{-61}{46}{-59}
\twig{46}{-5}{46}{-3}
\twig{46}{3}{46}{5}
\twig{46}{59}{46}{61}
\twig{48}{-64}{48}{-56}
\twig{48}{-40}{48}{-24}
\twig{48}{-8}{48}{8}
\twig{48}{24}{48}{40}
\twig{48}{56}{48}{64}
\twig{50}{-61}{50}{-59}
\twig{50}{-37}{50}{-35}
\twig{50}{-29}{50}{-27}
\twig{50}{-5}{50}{-3}
\twig{50}{3}{50}{5}
\twig{50}{27}{50}{29}
\twig{50}{35}{50}{37}
\twig{50}{59}{50}{61}
\twig{52}{-64}{52}{-62}
\twig{52}{-58}{52}{-56}
\twig{52}{-40}{52}{-38}
\twig{52}{-34}{52}{-30}
\twig{52}{-26}{52}{-24}
\twig{52}{-8}{52}{-6}
\twig{52}{-2}{52}{2}
\twig{52}{6}{52}{8}
\twig{52}{24}{52}{26}
\twig{52}{30}{52}{34}
\twig{52}{38}{52}{40}
\twig{52}{56}{52}{58}
\twig{52}{62}{52}{64}
\twig{54}{-61}{54}{-60}
\twig{54}{-36}{54}{-35}
\twig{54}{-29}{54}{-28}
\twig{54}{-4}{54}{-3}
\twig{54}{3}{54}{4}
\twig{54}{28}{54}{29}
\twig{54}{35}{54}{36}
\twig{54}{60}{54}{61}
\twig{56}{-64}{56}{-60}
\twig{56}{-52}{56}{-44}
\twig{56}{-36}{56}{-28}
\twig{56}{-20}{56}{-12}
\twig{56}{-4}{56}{4}
\twig{56}{12}{56}{20}
\twig{56}{28}{56}{36}
\twig{56}{44}{56}{52}
\twig{56}{60}{56}{64}
\twig{58}{-61}{58}{-60}
\twig{58}{-52}{58}{-51}
\twig{58}{-45}{58}{-44}
\twig{58}{-36}{58}{-35}
\twig{58}{-29}{58}{-28}
\twig{58}{-20}{58}{-19}
\twig{58}{-13}{58}{-12}
\twig{58}{-4}{58}{-3}
\twig{58}{3}{58}{4}
\twig{58}{12}{58}{13}
\twig{58}{19}{58}{20}
\twig{58}{28}{58}{29}
\twig{58}{35}{58}{36}
\twig{58}{44}{58}{45}
\twig{58}{51}{58}{52}
\twig{58}{60}{58}{61}
\twig{60}{-64}{60}{-62}
\twig{60}{-58}{60}{-54}
\twig{60}{-50}{60}{-46}
\twig{60}{-42}{60}{-38}
\twig{60}{-34}{60}{-30}
\twig{60}{-26}{60}{-22}
\twig{60}{-18}{60}{-14}
\twig{60}{-10}{60}{-6}
\twig{60}{-2}{60}{2}
\twig{60}{6}{60}{10}
\twig{60}{14}{60}{18}
\twig{60}{22}{60}{26}
\twig{60}{30}{60}{34}
\twig{60}{38}{60}{42}
\twig{60}{46}{60}{50}
\twig{60}{54}{60}{58}
\twig{60}{62}{60}{64}
\twig{62}{-61}{62}{-59}
\twig{62}{-53}{62}{-51}
\twig{62}{-45}{62}{-43}
\twig{62}{-37}{62}{-35}
\twig{62}{-29}{62}{-27}
\twig{62}{-21}{62}{-19}
\twig{62}{-13}{62}{-11}
\twig{62}{-5}{62}{-3}
\twig{62}{3}{62}{5}
\twig{62}{11}{62}{13}
\twig{62}{19}{62}{21}
\twig{62}{27}{62}{29}
\twig{62}{35}{62}{37}
\twig{62}{43}{62}{45}
\twig{62}{51}{62}{53}
\twig{62}{59}{62}{61}
\twig{64}{-64}{64}{64}
\twig{-64}{-64}{64}{-64}
\twig{-61}{-62}{-59}{-62}
\twig{-53}{-62}{-51}{-62}
\twig{-45}{-62}{-43}{-62}
\twig{-37}{-62}{-35}{-62}
\twig{-29}{-62}{-27}{-62}
\twig{-21}{-62}{-19}{-62}
\twig{-13}{-62}{-11}{-62}
\twig{-5}{-62}{-3}{-62}
\twig{3}{-62}{5}{-62}
\twig{11}{-62}{13}{-62}
\twig{19}{-62}{21}{-62}
\twig{27}{-62}{29}{-62}
\twig{35}{-62}{37}{-62}
\twig{43}{-62}{45}{-62}
\twig{51}{-62}{53}{-62}
\twig{59}{-62}{61}{-62}
\twig{-64}{-60}{-62}{-60}
\twig{-58}{-60}{-54}{-60}
\twig{-50}{-60}{-46}{-60}
\twig{-42}{-60}{-38}{-60}
\twig{-34}{-60}{-30}{-60}
\twig{-26}{-60}{-22}{-60}
\twig{-18}{-60}{-14}{-60}
\twig{-10}{-60}{-6}{-60}
\twig{-2}{-60}{2}{-60}
\twig{6}{-60}{10}{-60}
\twig{14}{-60}{18}{-60}
\twig{22}{-60}{26}{-60}
\twig{30}{-60}{34}{-60}
\twig{38}{-60}{42}{-60}
\twig{46}{-60}{50}{-60}
\twig{54}{-60}{58}{-60}
\twig{62}{-60}{64}{-60}
\twig{-61}{-58}{-60}{-58}
\twig{-52}{-58}{-51}{-58}
\twig{-45}{-58}{-44}{-58}
\twig{-36}{-58}{-35}{-58}
\twig{-29}{-58}{-28}{-58}
\twig{-20}{-58}{-19}{-58}
\twig{-13}{-58}{-12}{-58}
\twig{-4}{-58}{-3}{-58}
\twig{3}{-58}{4}{-58}
\twig{12}{-58}{13}{-58}
\twig{19}{-58}{20}{-58}
\twig{28}{-58}{29}{-58}
\twig{35}{-58}{36}{-58}
\twig{44}{-58}{45}{-58}
\twig{51}{-58}{52}{-58}
\twig{60}{-58}{61}{-58}
\twig{-64}{-56}{-60}{-56}
\twig{-52}{-56}{-44}{-56}
\twig{-36}{-56}{-28}{-56}
\twig{-20}{-56}{-12}{-56}
\twig{-4}{-56}{4}{-56}
\twig{12}{-56}{20}{-56}
\twig{28}{-56}{36}{-56}
\twig{44}{-56}{52}{-56}
\twig{60}{-56}{64}{-56}
\twig{-61}{-54}{-60}{-54}
\twig{-36}{-54}{-35}{-54}
\twig{-29}{-54}{-28}{-54}
\twig{-4}{-54}{-3}{-54}
\twig{3}{-54}{4}{-54}
\twig{28}{-54}{29}{-54}
\twig{35}{-54}{36}{-54}
\twig{60}{-54}{61}{-54}
\twig{-64}{-52}{-62}{-52}
\twig{-58}{-52}{-56}{-52}
\twig{-40}{-52}{-38}{-52}
\twig{-34}{-52}{-30}{-52}
\twig{-26}{-52}{-24}{-52}
\twig{-8}{-52}{-6}{-52}
\twig{-2}{-52}{2}{-52}
\twig{6}{-52}{8}{-52}
\twig{24}{-52}{26}{-52}
\twig{30}{-52}{34}{-52}
\twig{38}{-52}{40}{-52}
\twig{56}{-52}{58}{-52}
\twig{62}{-52}{64}{-52}
\twig{-61}{-50}{-59}{-50}
\twig{-37}{-50}{-35}{-50}
\twig{-29}{-50}{-27}{-50}
\twig{-5}{-50}{-3}{-50}
\twig{3}{-50}{5}{-50}
\twig{27}{-50}{29}{-50}
\twig{35}{-50}{37}{-50}
\twig{59}{-50}{61}{-50}
\twig{-64}{-48}{-56}{-48}
\twig{-40}{-48}{-24}{-48}
\twig{-8}{-48}{8}{-48}
\twig{24}{-48}{40}{-48}
\twig{56}{-48}{64}{-48}
\twig{-61}{-46}{-59}{-46}
\twig{-5}{-46}{-3}{-46}
\twig{3}{-46}{5}{-46}
\twig{59}{-46}{61}{-46}
\twig{-64}{-44}{-62}{-44}
\twig{-58}{-44}{-56}{-44}
\twig{-8}{-44}{-6}{-44}
\twig{-2}{-44}{2}{-44}
\twig{6}{-44}{8}{-44}
\twig{56}{-44}{58}{-44}
\twig{62}{-44}{64}{-44}
\twig{-61}{-42}{-60}{-42}
\twig{-4}{-42}{-3}{-42}
\twig{3}{-42}{4}{-42}
\twig{60}{-42}{61}{-42}
\twig{-64}{-40}{-60}{-40}
\twig{-52}{-40}{-48}{-40}
\twig{-16}{-40}{-12}{-40}
\twig{-4}{-40}{4}{-40}
\twig{12}{-40}{16}{-40}
\twig{48}{-40}{52}{-40}
\twig{60}{-40}{64}{-40}
\twig{-61}{-38}{-60}{-38}
\twig{-52}{-38}{-51}{-38}
\twig{-13}{-38}{-12}{-38}
\twig{-4}{-38}{-3}{-38}
\twig{3}{-38}{4}{-38}
\twig{12}{-38}{13}{-38}
\twig{51}{-38}{52}{-38}
\twig{60}{-38}{61}{-38}
\twig{-64}{-36}{-62}{-36}
\twig{-58}{-36}{-54}{-36}
\twig{-50}{-36}{-48}{-36}
\twig{-16}{-36}{-14}{-36}
\twig{-10}{-36}{-6}{-36}
\twig{-2}{-36}{2}{-36}
\twig{6}{-36}{10}{-36}
\twig{14}{-36}{16}{-36}
\twig{48}{-36}{50}{-36}
\twig{54}{-36}{58}{-36}
\twig{62}{-36}{64}{-36}
\twig{-61}{-34}{-59}{-34}
\twig{-53}{-34}{-51}{-34}
\twig{-13}{-34}{-11}{-34}
\twig{-5}{-34}{-3}{-34}
\twig{3}{-34}{5}{-34}
\twig{11}{-34}{13}{-34}
\twig{51}{-34}{53}{-34}
\twig{59}{-34}{61}{-34}
\twig{-64}{-32}{-48}{-32}
\twig{-16}{-32}{16}{-32}
\twig{48}{-32}{64}{-32}
\twig{-61}{-30}{-59}{-30}
\twig{-53}{-30}{-51}{-30}
\twig{51}{-30}{53}{-30}
\twig{59}{-30}{61}{-30}
\twig{-64}{-28}{-62}{-28}
\twig{-58}{-28}{-54}{-28}
\twig{-50}{-28}{-48}{-28}
\twig{48}{-28}{50}{-28}
\twig{54}{-28}{58}{-28}
\twig{62}{-28}{64}{-28}
\twig{-61}{-26}{-60}{-26}
\twig{-52}{-26}{-51}{-26}
\twig{51}{-26}{52}{-26}
\twig{60}{-26}{61}{-26}
\twig{-64}{-24}{-60}{-24}
\twig{-52}{-24}{-48}{-24}
\twig{48}{-24}{52}{-24}
\twig{60}{-24}{64}{-24}
\twig{-61}{-22}{-60}{-22}
\twig{60}{-22}{61}{-22}
\twig{-64}{-20}{-62}{-20}
\twig{-58}{-20}{-56}{-20}
\twig{56}{-20}{58}{-20}
\twig{62}{-20}{64}{-20}
\twig{-61}{-18}{-59}{-18}
\twig{59}{-18}{61}{-18}
\twig{-64}{-16}{-56}{-16}
\twig{-40}{-16}{-32}{-16}
\twig{32}{-16}{40}{-16}
\twig{56}{-16}{64}{-16}
\twig{-61}{-14}{-59}{-14}
\twig{-37}{-14}{-35}{-14}
\twig{35}{-14}{37}{-14}
\twig{59}{-14}{61}{-14}
\twig{-64}{-12}{-62}{-12}
\twig{-58}{-12}{-56}{-12}
\twig{-40}{-12}{-38}{-12}
\twig{-34}{-12}{-32}{-12}
\twig{32}{-12}{34}{-12}
\twig{38}{-12}{40}{-12}
\twig{56}{-12}{58}{-12}
\twig{62}{-12}{64}{-12}
\twig{-61}{-10}{-60}{-10}
\twig{-36}{-10}{-35}{-10}
\twig{35}{-10}{36}{-10}
\twig{60}{-10}{61}{-10}
\twig{-64}{-8}{-60}{-8}
\twig{-52}{-8}{-44}{-8}
\twig{-36}{-8}{-32}{-8}
\twig{32}{-8}{36}{-8}
\twig{44}{-8}{52}{-8}
\twig{60}{-8}{64}{-8}
\twig{-61}{-6}{-60}{-6}
\twig{-52}{-6}{-51}{-6}
\twig{-45}{-6}{-44}{-6}
\twig{-36}{-6}{-35}{-6}
\twig{35}{-6}{36}{-6}
\twig{44}{-6}{45}{-6}
\twig{51}{-6}{52}{-6}
\twig{60}{-6}{61}{-6}
\twig{-64}{-4}{-62}{-4}
\twig{-58}{-4}{-54}{-4}
\twig{-50}{-4}{-46}{-4}
\twig{-42}{-4}{-38}{-4}
\twig{-34}{-4}{-32}{-4}
\twig{32}{-4}{34}{-4}
\twig{38}{-4}{42}{-4}
\twig{46}{-4}{50}{-4}
\twig{54}{-4}{58}{-4}
\twig{62}{-4}{64}{-4}
\twig{-61}{-2}{-59}{-2}
\twig{-53}{-2}{-51}{-2}
\twig{-45}{-2}{-43}{-2}
\twig{-37}{-2}{-35}{-2}
\twig{35}{-2}{37}{-2}
\twig{43}{-2}{45}{-2}
\twig{51}{-2}{53}{-2}
\twig{59}{-2}{61}{-2}
\twig{-64}{0}{-32}{0}
\twig{32}{0}{64}{0}
\twig{-61}{2}{-59}{2}
\twig{-53}{2}{-51}{2}
\twig{-45}{2}{-43}{2}
\twig{-37}{2}{-35}{2}
\twig{35}{2}{37}{2}
\twig{43}{2}{45}{2}
\twig{51}{2}{53}{2}
\twig{59}{2}{61}{2}
\twig{-64}{4}{-62}{4}
\twig{-58}{4}{-54}{4}
\twig{-50}{4}{-46}{4}
\twig{-42}{4}{-38}{4}
\twig{-34}{4}{-32}{4}
\twig{32}{4}{34}{4}
\twig{38}{4}{42}{4}
\twig{46}{4}{50}{4}
\twig{54}{4}{58}{4}
\twig{62}{4}{64}{4}
\twig{-61}{6}{-60}{6}
\twig{-52}{6}{-51}{6}
\twig{-45}{6}{-44}{6}
\twig{-36}{6}{-35}{6}
\twig{35}{6}{36}{6}
\twig{44}{6}{45}{6}
\twig{51}{6}{52}{6}
\twig{60}{6}{61}{6}
\twig{-64}{8}{-60}{8}
\twig{-52}{8}{-44}{8}
\twig{-36}{8}{-32}{8}
\twig{32}{8}{36}{8}
\twig{44}{8}{52}{8}
\twig{60}{8}{64}{8}
\twig{-61}{10}{-60}{10}
\twig{-36}{10}{-35}{10}
\twig{35}{10}{36}{10}
\twig{60}{10}{61}{10}
\twig{-64}{12}{-62}{12}
\twig{-58}{12}{-56}{12}
\twig{-40}{12}{-38}{12}
\twig{-34}{12}{-32}{12}
\twig{32}{12}{34}{12}
\twig{38}{12}{40}{12}
\twig{56}{12}{58}{12}
\twig{62}{12}{64}{12}
\twig{-61}{14}{-59}{14}
\twig{-37}{14}{-35}{14}
\twig{35}{14}{37}{14}
\twig{59}{14}{61}{14}
\twig{-64}{16}{-56}{16}
\twig{-40}{16}{-32}{16}
\twig{32}{16}{40}{16}
\twig{56}{16}{64}{16}
\twig{-61}{18}{-59}{18}
\twig{59}{18}{61}{18}
\twig{-64}{20}{-62}{20}
\twig{-58}{20}{-56}{20}
\twig{56}{20}{58}{20}
\twig{62}{20}{64}{20}
\twig{-61}{22}{-60}{22}
\twig{60}{22}{61}{22}
\twig{-64}{24}{-60}{24}
\twig{-52}{24}{-48}{24}
\twig{48}{24}{52}{24}
\twig{60}{24}{64}{24}
\twig{-61}{26}{-60}{26}
\twig{-52}{26}{-51}{26}
\twig{51}{26}{52}{26}
\twig{60}{26}{61}{26}
\twig{-64}{28}{-62}{28}
\twig{-58}{28}{-54}{28}
\twig{-50}{28}{-48}{28}
\twig{48}{28}{50}{28}
\twig{54}{28}{58}{28}
\twig{62}{28}{64}{28}
\twig{-61}{30}{-59}{30}
\twig{-53}{30}{-51}{30}
\twig{51}{30}{53}{30}
\twig{59}{30}{61}{30}
\twig{-64}{32}{-48}{32}
\twig{48}{32}{64}{32}
\twig{-61}{34}{-59}{34}
\twig{-53}{34}{-51}{34}
\twig{51}{34}{53}{34}
\twig{59}{34}{61}{34}
\twig{-64}{36}{-62}{36}
\twig{-58}{36}{-54}{36}
\twig{-50}{36}{-48}{36}
\twig{-2}{36}{2}{36}
\twig{48}{36}{50}{36}
\twig{54}{36}{58}{36}
\twig{62}{36}{64}{36}
\twig{-61}{38}{-60}{38}
\twig{-52}{38}{-51}{38}
\twig{-4}{38}{-3}{38}
\twig{3}{38}{4}{38}
\twig{51}{38}{52}{38}
\twig{60}{38}{61}{38}
\twig{-64}{40}{-60}{40}
\twig{-52}{40}{-48}{40}
\twig{-4}{40}{4}{40}
\twig{48}{40}{52}{40}
\twig{60}{40}{64}{40}
\twig{-61}{42}{-60}{42}
\twig{-4}{42}{-3}{42}
\twig{3}{42}{4}{42}
\twig{60}{42}{61}{42}
\twig{-64}{44}{-62}{44}
\twig{-58}{44}{-56}{44}
\twig{-8}{44}{-6}{44}
\twig{-2}{44}{2}{44}
\twig{6}{44}{8}{44}
\twig{56}{44}{58}{44}
\twig{62}{44}{64}{44}
\twig{-61}{46}{-59}{46}
\twig{-5}{46}{-3}{46}
\twig{3}{46}{5}{46}
\twig{59}{46}{61}{46}
\twig{-64}{48}{-56}{48}
\twig{-40}{48}{-24}{48}
\twig{-8}{48}{8}{48}
\twig{24}{48}{40}{48}
\twig{56}{48}{64}{48}
\twig{-61}{50}{-59}{50}
\twig{-37}{50}{-35}{50}
\twig{-29}{50}{-27}{50}
\twig{-5}{50}{-3}{50}
\twig{3}{50}{5}{50}
\twig{27}{50}{29}{50}
\twig{35}{50}{37}{50}
\twig{59}{50}{61}{50}
\twig{-64}{52}{-62}{52}
\twig{-58}{52}{-56}{52}
\twig{-40}{52}{-38}{52}
\twig{-34}{52}{-30}{52}
\twig{-26}{52}{-24}{52}
\twig{-8}{52}{-6}{52}
\twig{-2}{52}{2}{52}
\twig{6}{52}{8}{52}
\twig{24}{52}{26}{52}
\twig{30}{52}{34}{52}
\twig{38}{52}{40}{52}
\twig{56}{52}{58}{52}
\twig{62}{52}{64}{52}
\twig{-61}{54}{-60}{54}
\twig{-36}{54}{-35}{54}
\twig{-29}{54}{-28}{54}
\twig{-4}{54}{-3}{54}
\twig{3}{54}{4}{54}
\twig{28}{54}{29}{54}
\twig{35}{54}{36}{54}
\twig{60}{54}{61}{54}
\twig{-64}{56}{-60}{56}
\twig{-52}{56}{-44}{56}
\twig{-36}{56}{-28}{56}
\twig{-20}{56}{-12}{56}
\twig{-4}{56}{4}{56}
\twig{12}{56}{20}{56}
\twig{28}{56}{36}{56}
\twig{44}{56}{52}{56}
\twig{60}{56}{64}{56}
\twig{-61}{58}{-60}{58}
\twig{-52}{58}{-51}{58}
\twig{-45}{58}{-44}{58}
\twig{-36}{58}{-35}{58}
\twig{-29}{58}{-28}{58}
\twig{-20}{58}{-19}{58}
\twig{-13}{58}{-12}{58}
\twig{-4}{58}{-3}{58}
\twig{3}{58}{4}{58}
\twig{12}{58}{13}{58}
\twig{19}{58}{20}{58}
\twig{28}{58}{29}{58}
\twig{35}{58}{36}{58}
\twig{44}{58}{45}{58}
\twig{51}{58}{52}{58}
\twig{60}{58}{61}{58}
\twig{-64}{60}{-62}{60}
\twig{-58}{60}{-54}{60}
\twig{-50}{60}{-46}{60}
\twig{-42}{60}{-38}{60}
\twig{-34}{60}{-30}{60}
\twig{-26}{60}{-22}{60}
\twig{-18}{60}{-14}{60}
\twig{-10}{60}{-6}{60}
\twig{-2}{60}{2}{60}
\twig{6}{60}{10}{60}
\twig{14}{60}{18}{60}
\twig{22}{60}{26}{60}
\twig{30}{60}{34}{60}
\twig{38}{60}{42}{60}
\twig{46}{60}{50}{60}
\twig{54}{60}{58}{60}
\twig{62}{60}{64}{60}
\twig{-61}{62}{-59}{62}
\twig{-53}{62}{-51}{62}
\twig{-45}{62}{-43}{62}
\twig{-37}{62}{-35}{62}
\twig{-29}{62}{-27}{62}
\twig{-21}{62}{-19}{62}
\twig{-13}{62}{-11}{62}
\twig{-5}{62}{-3}{62}
\twig{3}{62}{5}{62}
\twig{11}{62}{13}{62}
\twig{19}{62}{21}{62}
\twig{27}{62}{29}{62}
\twig{35}{62}{37}{62}
\twig{43}{62}{45}{62}
\twig{51}{62}{53}{62}
\twig{59}{62}{61}{62}
\twig{-64}{64}{64}{64}
\pgfusepath{stroke}
\pgfsetstrokecolor{sea}
\pgfsetlinewidth{.9pt}
\twig{-16}{32}{-16}{40}
\twig{-14}{35}{-14}{37}
\twig{-12}{32}{-12}{34}
\twig{-12}{38}{-12}{40}
\twig{-10}{35}{-10}{36}
\twig{-8}{32}{-8}{36}
\twig{-6}{35}{-6}{36}
\twig{-4}{32}{-4}{34}
\twig{-16}{32}{0}{32}
\twig{-13}{34}{-11}{34}
\twig{-5}{34}{-3}{34}
\twig{-16}{36}{-14}{36}
\twig{-10}{36}{-6}{36}
\twig{-13}{38}{-12}{38}
\twig{-16}{40}{-12}{40}
\pgfusepath{stroke}
\pgfsetstrokecolor{coral}
\pgfsetlinewidth{.9pt}
\twig{4}{32}{4}{34}
\twig{6}{35}{6}{36}
\twig{8}{32}{8}{36}
\twig{10}{35}{10}{36}
\twig{12}{32}{12}{34}
\twig{12}{38}{12}{40}
\twig{14}{35}{14}{37}
\twig{16}{32}{16}{40}
\twig{0}{32}{16}{32}
\twig{3}{34}{5}{34}
\twig{11}{34}{13}{34}
\twig{6}{36}{10}{36}
\twig{14}{36}{16}{36}
\twig{12}{38}{13}{38}
\twig{12}{40}{16}{40}
\pgfusepath{stroke}
\end{scope}
\draw[ink,fill=white,line width=.58pt] (0,1) circle[radius=2.1pt];
\node[below=4pt,ink] at (0,-2) {Residual set};
\end{scope}
\end{tikzpicture}
\endgroup

%% file: fig-access.tex
\begingroup
\newcommand{\sqblock}[3]{\pgfpathrectangle{\pgfpointxy{#1}{#2}}{\pgfpointxy{#3}{#3}}}
\begin{tikzpicture}[font=\small\sffamily]

\newcommand{\zoomcells}{%
\sqblock{-64}{-64}{128}
\sqblock{32}{32}{64}
\sqblock{-96}{32}{64}
\sqblock{-96}{-96}{64}
\sqblock{32}{-96}{64}
\sqblock{80}{80}{32}
\sqblock{16}{80}{32}
\sqblock{80}{16}{32}
\sqblock{-48}{80}{32}
\sqblock{-112}{80}{32}
\sqblock{-112}{16}{32}
\sqblock{-112}{-48}{32}
\sqblock{-112}{-112}{32}
\sqblock{-48}{-112}{32}
\sqblock{80}{-48}{32}
\sqblock{16}{-112}{32}
\sqblock{80}{-112}{32}
\sqblock{104}{104}{16}
\sqblock{72}{104}{16}
\sqblock{104}{72}{16}
\sqblock{40}{104}{16}
\sqblock{8}{104}{16}
\sqblock{8}{72}{16}
\sqblock{104}{40}{16}
\sqblock{72}{8}{16}
\sqblock{104}{8}{16}
\sqblock{-24}{104}{16}
\sqblock{-56}{104}{16}
\sqblock{-24}{72}{16}
\sqblock{-88}{104}{16}
\sqblock{-120}{104}{16}
\sqblock{-120}{72}{16}
\sqblock{-120}{40}{16}
\sqblock{-120}{8}{16}
\sqblock{-88}{8}{16}
\sqblock{-88}{-24}{16}
\sqblock{-120}{-24}{16}
\sqblock{-120}{-56}{16}
\sqblock{-120}{-88}{16}
\sqblock{-120}{-120}{16}
\sqblock{-88}{-120}{16}
\sqblock{-24}{-88}{16}
\sqblock{-56}{-120}{16}
\sqblock{-24}{-120}{16}
\sqblock{104}{-24}{16}
\sqblock{72}{-24}{16}
\sqblock{104}{-56}{16}
\sqblock{8}{-88}{16}
\sqblock{8}{-120}{16}
\sqblock{40}{-120}{16}
\sqblock{104}{-88}{16}
\sqblock{72}{-120}{16}
\sqblock{104}{-120}{16}
\sqblock{116}{116}{8}
\sqblock{100}{116}{8}
\sqblock{116}{100}{8}
\sqblock{84}{116}{8}
\sqblock{68}{116}{8}
\sqblock{68}{100}{8}
\sqblock{116}{84}{8}
\sqblock{100}{68}{8}
\sqblock{116}{68}{8}
\sqblock{52}{116}{8}
\sqblock{36}{116}{8}
\sqblock{52}{100}{8}
\sqblock{20}{116}{8}
\sqblock{4}{116}{8}
\sqblock{4}{100}{8}
\sqblock{4}{84}{8}
\sqblock{4}{68}{8}
\sqblock{20}{68}{8}
\sqblock{116}{52}{8}
\sqblock{100}{52}{8}
\sqblock{116}{36}{8}
\sqblock{68}{20}{8}
\sqblock{68}{4}{8}
\sqblock{84}{4}{8}
\sqblock{116}{20}{8}
\sqblock{100}{4}{8}
\sqblock{116}{4}{8}
\sqblock{-12}{116}{8}
\sqblock{-28}{116}{8}
\sqblock{-12}{100}{8}
\sqblock{-44}{116}{8}
\sqblock{-60}{116}{8}
\sqblock{-60}{100}{8}
\sqblock{-12}{84}{8}
\sqblock{-28}{68}{8}
\sqblock{-12}{68}{8}
\sqblock{-76}{116}{8}
\sqblock{-92}{116}{8}
\sqblock{-76}{100}{8}
\sqblock{-108}{116}{8}
\sqblock{-124}{116}{8}
\sqblock{-124}{100}{8}
\sqblock{-124}{84}{8}
\sqblock{-124}{68}{8}
\sqblock{-108}{68}{8}
\sqblock{-108}{52}{8}
\sqblock{-124}{52}{8}
\sqblock{-124}{36}{8}
\sqblock{-124}{20}{8}
\sqblock{-124}{4}{8}
\sqblock{-108}{4}{8}
\sqblock{-76}{20}{8}
\sqblock{-92}{4}{8}
\sqblock{-76}{4}{8}
\sqblock{-76}{-12}{8}
\sqblock{-92}{-12}{8}
\sqblock{-76}{-28}{8}
\sqblock{-108}{-12}{8}
\sqblock{-124}{-12}{8}
\sqblock{-124}{-28}{8}
\sqblock{-124}{-44}{8}
\sqblock{-124}{-60}{8}
\sqblock{-108}{-60}{8}
\sqblock{-108}{-76}{8}
\sqblock{-124}{-76}{8}
\sqblock{-124}{-92}{8}
\sqblock{-124}{-108}{8}
\sqblock{-124}{-124}{8}
\sqblock{-108}{-124}{8}
\sqblock{-76}{-108}{8}
\sqblock{-92}{-124}{8}
\sqblock{-76}{-124}{8}
\sqblock{-12}{-76}{8}
\sqblock{-28}{-76}{8}
\sqblock{-12}{-92}{8}
\sqblock{-60}{-108}{8}
\sqblock{-60}{-124}{8}
\sqblock{-44}{-124}{8}
\sqblock{-12}{-108}{8}
\sqblock{-28}{-124}{8}
\sqblock{-12}{-124}{8}
\sqblock{116}{-12}{8}
\sqblock{100}{-12}{8}
\sqblock{116}{-28}{8}
\sqblock{84}{-12}{8}
\sqblock{68}{-12}{8}
\sqblock{68}{-28}{8}
\sqblock{116}{-44}{8}
\sqblock{100}{-60}{8}
\sqblock{116}{-60}{8}
\sqblock{20}{-76}{8}
\sqblock{4}{-76}{8}
\sqblock{4}{-92}{8}
\sqblock{4}{-108}{8}
\sqblock{4}{-124}{8}
\sqblock{20}{-124}{8}
\sqblock{52}{-108}{8}
\sqblock{36}{-124}{8}
\sqblock{52}{-124}{8}
\sqblock{116}{-76}{8}
\sqblock{100}{-76}{8}
\sqblock{116}{-92}{8}
\sqblock{68}{-108}{8}
\sqblock{68}{-124}{8}
\sqblock{84}{-124}{8}
\sqblock{116}{-108}{8}
\sqblock{100}{-124}{8}
\sqblock{116}{-124}{8}
\sqblock{122}{122}{4}
\sqblock{114}{122}{4}
\sqblock{122}{114}{4}
\sqblock{106}{122}{4}
\sqblock{98}{122}{4}
\sqblock{98}{114}{4}
\sqblock{122}{106}{4}
\sqblock{114}{98}{4}
\sqblock{122}{98}{4}
\sqblock{90}{122}{4}
\sqblock{82}{122}{4}
\sqblock{90}{114}{4}
\sqblock{74}{122}{4}
\sqblock{66}{122}{4}
\sqblock{66}{114}{4}
\sqblock{66}{106}{4}
\sqblock{66}{98}{4}
\sqblock{74}{98}{4}
\sqblock{122}{90}{4}
\sqblock{114}{90}{4}
\sqblock{122}{82}{4}
\sqblock{98}{74}{4}
\sqblock{98}{66}{4}
\sqblock{106}{66}{4}
\sqblock{122}{74}{4}
\sqblock{114}{66}{4}
\sqblock{122}{66}{4}
\sqblock{58}{122}{4}
\sqblock{50}{122}{4}
\sqblock{58}{114}{4}
\sqblock{42}{122}{4}
\sqblock{34}{122}{4}
\sqblock{34}{114}{4}
\sqblock{58}{106}{4}
\sqblock{50}{98}{4}
\sqblock{58}{98}{4}
\sqblock{26}{122}{4}
\sqblock{18}{122}{4}
\sqblock{26}{114}{4}
\sqblock{10}{122}{4}
\sqblock{2}{122}{4}
\sqblock{2}{114}{4}
\sqblock{2}{106}{4}
\sqblock{2}{98}{4}
\sqblock{10}{98}{4}
\sqblock{10}{90}{4}
\sqblock{2}{90}{4}
\sqblock{2}{82}{4}
\sqblock{2}{74}{4}
\sqblock{2}{66}{4}
\sqblock{10}{66}{4}
\sqblock{26}{74}{4}
\sqblock{18}{66}{4}
\sqblock{26}{66}{4}
\sqblock{122}{58}{4}
\sqblock{114}{58}{4}
\sqblock{122}{50}{4}
\sqblock{106}{58}{4}
\sqblock{98}{58}{4}
\sqblock{98}{50}{4}
\sqblock{122}{42}{4}
\sqblock{114}{34}{4}
\sqblock{122}{34}{4}
\sqblock{74}{26}{4}
\sqblock{66}{26}{4}
\sqblock{66}{18}{4}
\sqblock{66}{10}{4}
\sqblock{66}{2}{4}
\sqblock{74}{2}{4}
\sqblock{90}{10}{4}
\sqblock{82}{2}{4}
\sqblock{90}{2}{4}
\sqblock{122}{26}{4}
\sqblock{114}{26}{4}
\sqblock{122}{18}{4}
\sqblock{98}{10}{4}
\sqblock{98}{2}{4}
\sqblock{106}{2}{4}
\sqblock{122}{10}{4}
\sqblock{114}{2}{4}
\sqblock{122}{2}{4}
\sqblock{-6}{122}{4}
\sqblock{-14}{122}{4}
\sqblock{-6}{114}{4}
\sqblock{-22}{122}{4}
\sqblock{-30}{122}{4}
\sqblock{-30}{114}{4}
\sqblock{-6}{106}{4}
\sqblock{-14}{98}{4}
\sqblock{-6}{98}{4}
\sqblock{-38}{122}{4}
\sqblock{-46}{122}{4}
\sqblock{-38}{114}{4}
\sqblock{-54}{122}{4}
\sqblock{-62}{122}{4}
\sqblock{-62}{114}{4}
\sqblock{-62}{106}{4}
\sqblock{-62}{98}{4}
\sqblock{-54}{98}{4}
\sqblock{-6}{90}{4}
\sqblock{-14}{90}{4}
\sqblock{-6}{82}{4}
\sqblock{-30}{74}{4}
\sqblock{-30}{66}{4}
\sqblock{-22}{66}{4}
\sqblock{-6}{74}{4}
\sqblock{-14}{66}{4}
\sqblock{-6}{66}{4}
\sqblock{-70}{122}{4}
\sqblock{-78}{122}{4}
\sqblock{-70}{114}{4}
\sqblock{-86}{122}{4}
\sqblock{-94}{122}{4}
\sqblock{-94}{114}{4}
\sqblock{-70}{106}{4}
\sqblock{-78}{98}{4}
\sqblock{-70}{98}{4}
\sqblock{-102}{122}{4}
\sqblock{-110}{122}{4}
\sqblock{-102}{114}{4}
\sqblock{-118}{122}{4}
\sqblock{-126}{122}{4}
\sqblock{-126}{114}{4}
\sqblock{-126}{106}{4}
\sqblock{-126}{98}{4}
\sqblock{-118}{98}{4}
\sqblock{-118}{90}{4}
\sqblock{-126}{90}{4}
\sqblock{-126}{82}{4}
\sqblock{-126}{74}{4}
\sqblock{-126}{66}{4}
\sqblock{-118}{66}{4}
\sqblock{-102}{74}{4}
\sqblock{-110}{66}{4}
\sqblock{-102}{66}{4}
\sqblock{-102}{58}{4}
\sqblock{-110}{58}{4}
\sqblock{-102}{50}{4}
\sqblock{-118}{58}{4}
\sqblock{-126}{58}{4}
\sqblock{-126}{50}{4}
\sqblock{-126}{42}{4}
\sqblock{-126}{34}{4}
\sqblock{-118}{34}{4}
\sqblock{-118}{26}{4}
\sqblock{-126}{26}{4}
\sqblock{-126}{18}{4}
\sqblock{-126}{10}{4}
\sqblock{-126}{2}{4}
\sqblock{-118}{2}{4}
\sqblock{-102}{10}{4}
\sqblock{-110}{2}{4}
\sqblock{-102}{2}{4}
\sqblock{-70}{26}{4}
\sqblock{-78}{26}{4}
\sqblock{-70}{18}{4}
\sqblock{-94}{10}{4}
\sqblock{-94}{2}{4}
\sqblock{-86}{2}{4}
\sqblock{-70}{10}{4}
\sqblock{-78}{2}{4}
\sqblock{-70}{2}{4}
\sqblock{-70}{-6}{4}
\sqblock{-78}{-6}{4}
\sqblock{-70}{-14}{4}
\sqblock{-86}{-6}{4}
\sqblock{-94}{-6}{4}
\sqblock{-94}{-14}{4}
\sqblock{-70}{-22}{4}
\sqblock{-78}{-30}{4}
\sqblock{-70}{-30}{4}
\sqblock{-102}{-6}{4}
\sqblock{-110}{-6}{4}
\sqblock{-102}{-14}{4}
\sqblock{-118}{-6}{4}
\sqblock{-126}{-6}{4}
\sqblock{-126}{-14}{4}
\sqblock{-126}{-22}{4}
\sqblock{-126}{-30}{4}
\sqblock{-118}{-30}{4}
\sqblock{-118}{-38}{4}
\sqblock{-126}{-38}{4}
\sqblock{-126}{-46}{4}
\sqblock{-126}{-54}{4}
\sqblock{-126}{-62}{4}
\sqblock{-118}{-62}{4}
\sqblock{-102}{-54}{4}
\sqblock{-110}{-62}{4}
\sqblock{-102}{-62}{4}
\sqblock{-102}{-70}{4}
\sqblock{-110}{-70}{4}
\sqblock{-102}{-78}{4}
\sqblock{-118}{-70}{4}
\sqblock{-126}{-70}{4}
\sqblock{-126}{-78}{4}
\sqblock{-126}{-86}{4}
\sqblock{-126}{-94}{4}
\sqblock{-118}{-94}{4}
\sqblock{-118}{-102}{4}
\sqblock{-126}{-102}{4}
\sqblock{-126}{-110}{4}
\sqblock{-126}{-118}{4}
\sqblock{-126}{-126}{4}
\sqblock{-118}{-126}{4}
\sqblock{-102}{-118}{4}
\sqblock{-110}{-126}{4}
\sqblock{-102}{-126}{4}
\sqblock{-70}{-102}{4}
\sqblock{-78}{-102}{4}
\sqblock{-70}{-110}{4}
\sqblock{-94}{-118}{4}
\sqblock{-94}{-126}{4}
\sqblock{-86}{-126}{4}
\sqblock{-70}{-118}{4}
\sqblock{-78}{-126}{4}
\sqblock{-70}{-126}{4}
\sqblock{-6}{-70}{4}
\sqblock{-14}{-70}{4}
\sqblock{-6}{-78}{4}
\sqblock{-22}{-70}{4}
\sqblock{-30}{-70}{4}
\sqblock{-30}{-78}{4}
\sqblock{-6}{-86}{4}
\sqblock{-14}{-94}{4}
\sqblock{-6}{-94}{4}
\sqblock{-54}{-102}{4}
\sqblock{-62}{-102}{4}
\sqblock{-62}{-110}{4}
\sqblock{-62}{-118}{4}
\sqblock{-62}{-126}{4}
\sqblock{-54}{-126}{4}
\sqblock{-38}{-118}{4}
\sqblock{-46}{-126}{4}
\sqblock{-38}{-126}{4}
\sqblock{-6}{-102}{4}
\sqblock{-14}{-102}{4}
\sqblock{-6}{-110}{4}
\sqblock{-30}{-118}{4}
\sqblock{-30}{-126}{4}
\sqblock{-22}{-126}{4}
\sqblock{-6}{-118}{4}
\sqblock{-14}{-126}{4}
\sqblock{-6}{-126}{4}
\sqblock{122}{-6}{4}
\sqblock{114}{-6}{4}
\sqblock{122}{-14}{4}
\sqblock{106}{-6}{4}
\sqblock{98}{-6}{4}
\sqblock{98}{-14}{4}
\sqblock{122}{-22}{4}
\sqblock{114}{-30}{4}
\sqblock{122}{-30}{4}
\sqblock{90}{-6}{4}
\sqblock{82}{-6}{4}
\sqblock{90}{-14}{4}
\sqblock{74}{-6}{4}
\sqblock{66}{-6}{4}
\sqblock{66}{-14}{4}
\sqblock{66}{-22}{4}
\sqblock{66}{-30}{4}
\sqblock{74}{-30}{4}
\sqblock{122}{-38}{4}
\sqblock{114}{-38}{4}
\sqblock{122}{-46}{4}
\sqblock{98}{-54}{4}
\sqblock{98}{-62}{4}
\sqblock{106}{-62}{4}
\sqblock{122}{-54}{4}
\sqblock{114}{-62}{4}
\sqblock{122}{-62}{4}
\sqblock{26}{-70}{4}
\sqblock{18}{-70}{4}
\sqblock{26}{-78}{4}
\sqblock{10}{-70}{4}
\sqblock{2}{-70}{4}
\sqblock{2}{-78}{4}
\sqblock{2}{-86}{4}
\sqblock{2}{-94}{4}
\sqblock{10}{-94}{4}
\sqblock{10}{-102}{4}
\sqblock{2}{-102}{4}
\sqblock{2}{-110}{4}
\sqblock{2}{-118}{4}
\sqblock{2}{-126}{4}
\sqblock{10}{-126}{4}
\sqblock{26}{-118}{4}
\sqblock{18}{-126}{4}
\sqblock{26}{-126}{4}
\sqblock{58}{-102}{4}
\sqblock{50}{-102}{4}
\sqblock{58}{-110}{4}
\sqblock{34}{-118}{4}
\sqblock{34}{-126}{4}
\sqblock{42}{-126}{4}
\sqblock{58}{-118}{4}
\sqblock{50}{-126}{4}
\sqblock{58}{-126}{4}
\sqblock{122}{-70}{4}
\sqblock{114}{-70}{4}
\sqblock{122}{-78}{4}
\sqblock{106}{-70}{4}
\sqblock{98}{-70}{4}
\sqblock{98}{-78}{4}
\sqblock{122}{-86}{4}
\sqblock{114}{-94}{4}
\sqblock{122}{-94}{4}
\sqblock{74}{-102}{4}
\sqblock{66}{-102}{4}
\sqblock{66}{-110}{4}
\sqblock{66}{-118}{4}
\sqblock{66}{-126}{4}
\sqblock{74}{-126}{4}
\sqblock{90}{-118}{4}
\sqblock{82}{-126}{4}
\sqblock{90}{-126}{4}
\sqblock{122}{-102}{4}
\sqblock{114}{-102}{4}
\sqblock{122}{-110}{4}
\sqblock{98}{-118}{4}
\sqblock{98}{-126}{4}
\sqblock{106}{-126}{4}
\sqblock{122}{-118}{4}
\sqblock{114}{-126}{4}
\sqblock{122}{-126}{4}
\sqblock{125}{125}{2}
\sqblock{121}{125}{2}
\sqblock{125}{121}{2}
\sqblock{117}{125}{2}
\sqblock{113}{125}{2}
\sqblock{113}{121}{2}
\sqblock{125}{117}{2}
\sqblock{121}{113}{2}
\sqblock{125}{113}{2}
\sqblock{109}{125}{2}
\sqblock{105}{125}{2}
\sqblock{109}{121}{2}
\sqblock{101}{125}{2}
\sqblock{97}{125}{2}
\sqblock{97}{121}{2}
\sqblock{97}{117}{2}
\sqblock{97}{113}{2}
\sqblock{101}{113}{2}
\sqblock{125}{109}{2}
\sqblock{121}{109}{2}
\sqblock{125}{105}{2}
\sqblock{113}{101}{2}
\sqblock{113}{97}{2}
\sqblock{117}{97}{2}
\sqblock{125}{101}{2}
\sqblock{121}{97}{2}
\sqblock{125}{97}{2}
\sqblock{93}{125}{2}
\sqblock{89}{125}{2}
\sqblock{93}{121}{2}
\sqblock{85}{125}{2}
\sqblock{81}{125}{2}
\sqblock{81}{121}{2}
\sqblock{93}{117}{2}
\sqblock{89}{113}{2}
\sqblock{93}{113}{2}
\sqblock{77}{125}{2}
\sqblock{73}{125}{2}
\sqblock{77}{121}{2}
\sqblock{69}{125}{2}
\sqblock{65}{125}{2}
\sqblock{65}{121}{2}
\sqblock{65}{117}{2}
\sqblock{65}{113}{2}
\sqblock{69}{113}{2}
\sqblock{69}{109}{2}
\sqblock{65}{109}{2}
\sqblock{65}{105}{2}
\sqblock{65}{101}{2}
\sqblock{65}{97}{2}
\sqblock{69}{97}{2}
\sqblock{77}{101}{2}
\sqblock{73}{97}{2}
\sqblock{77}{97}{2}
\sqblock{125}{93}{2}
\sqblock{121}{93}{2}
\sqblock{125}{89}{2}
\sqblock{117}{93}{2}
\sqblock{113}{93}{2}
\sqblock{113}{89}{2}
\sqblock{125}{85}{2}
\sqblock{121}{81}{2}
\sqblock{125}{81}{2}
\sqblock{101}{77}{2}
\sqblock{97}{77}{2}
\sqblock{97}{73}{2}
\sqblock{97}{69}{2}
\sqblock{97}{65}{2}
\sqblock{101}{65}{2}
\sqblock{109}{69}{2}
\sqblock{105}{65}{2}
\sqblock{109}{65}{2}
\sqblock{125}{77}{2}
\sqblock{121}{77}{2}
\sqblock{125}{73}{2}
\sqblock{113}{69}{2}
\sqblock{113}{65}{2}
\sqblock{117}{65}{2}
\sqblock{125}{69}{2}
\sqblock{121}{65}{2}
\sqblock{125}{65}{2}
\sqblock{61}{125}{2}
\sqblock{57}{125}{2}
\sqblock{61}{121}{2}
\sqblock{53}{125}{2}
\sqblock{49}{125}{2}
\sqblock{49}{121}{2}
\sqblock{61}{117}{2}
\sqblock{57}{113}{2}
\sqblock{61}{113}{2}
\sqblock{45}{125}{2}
\sqblock{41}{125}{2}
\sqblock{45}{121}{2}
\sqblock{37}{125}{2}
\sqblock{33}{125}{2}
\sqblock{33}{121}{2}
\sqblock{33}{117}{2}
\sqblock{33}{113}{2}
\sqblock{37}{113}{2}
\sqblock{61}{109}{2}
\sqblock{57}{109}{2}
\sqblock{61}{105}{2}
\sqblock{49}{101}{2}
\sqblock{49}{97}{2}
\sqblock{53}{97}{2}
\sqblock{61}{101}{2}
\sqblock{57}{97}{2}
\sqblock{61}{97}{2}
\sqblock{29}{125}{2}
\sqblock{25}{125}{2}
\sqblock{29}{121}{2}
\sqblock{21}{125}{2}
\sqblock{17}{125}{2}
\sqblock{17}{121}{2}
\sqblock{29}{117}{2}
\sqblock{25}{113}{2}
\sqblock{29}{113}{2}
\sqblock{13}{125}{2}
\sqblock{9}{125}{2}
\sqblock{13}{121}{2}
\sqblock{5}{125}{2}
\sqblock{1}{125}{2}
\sqblock{1}{121}{2}
\sqblock{1}{117}{2}
\sqblock{1}{113}{2}
\sqblock{5}{113}{2}
\sqblock{5}{109}{2}
\sqblock{1}{109}{2}
\sqblock{1}{105}{2}
\sqblock{1}{101}{2}
\sqblock{1}{97}{2}
\sqblock{5}{97}{2}
\sqblock{13}{101}{2}
\sqblock{9}{97}{2}
\sqblock{13}{97}{2}
\sqblock{13}{93}{2}
\sqblock{9}{93}{2}
\sqblock{13}{89}{2}
\sqblock{5}{93}{2}
\sqblock{1}{93}{2}
\sqblock{1}{89}{2}
\sqblock{1}{85}{2}
\sqblock{1}{81}{2}
\sqblock{5}{81}{2}
\sqblock{5}{77}{2}
\sqblock{1}{77}{2}
\sqblock{1}{73}{2}
\sqblock{1}{69}{2}
\sqblock{1}{65}{2}
\sqblock{5}{65}{2}
\sqblock{13}{69}{2}
\sqblock{9}{65}{2}
\sqblock{13}{65}{2}
\sqblock{29}{77}{2}
\sqblock{25}{77}{2}
\sqblock{29}{73}{2}
\sqblock{17}{69}{2}
\sqblock{17}{65}{2}
\sqblock{21}{65}{2}
\sqblock{29}{69}{2}
\sqblock{25}{65}{2}
\sqblock{29}{65}{2}
\sqblock{125}{61}{2}
\sqblock{121}{61}{2}
\sqblock{125}{57}{2}
\sqblock{117}{61}{2}
\sqblock{113}{61}{2}
\sqblock{113}{57}{2}
\sqblock{125}{53}{2}
\sqblock{121}{49}{2}
\sqblock{125}{49}{2}
\sqblock{109}{61}{2}
\sqblock{105}{61}{2}
\sqblock{109}{57}{2}
\sqblock{101}{61}{2}
\sqblock{97}{61}{2}
\sqblock{97}{57}{2}
\sqblock{97}{53}{2}
\sqblock{97}{49}{2}
\sqblock{101}{49}{2}
\sqblock{125}{45}{2}
\sqblock{121}{45}{2}
\sqblock{125}{41}{2}
\sqblock{113}{37}{2}
\sqblock{113}{33}{2}
\sqblock{117}{33}{2}
\sqblock{125}{37}{2}
\sqblock{121}{33}{2}
\sqblock{125}{33}{2}
\sqblock{77}{29}{2}
\sqblock{73}{29}{2}
\sqblock{77}{25}{2}
\sqblock{69}{29}{2}
\sqblock{65}{29}{2}
\sqblock{65}{25}{2}
\sqblock{65}{21}{2}
\sqblock{65}{17}{2}
\sqblock{69}{17}{2}
\sqblock{69}{13}{2}
\sqblock{65}{13}{2}
\sqblock{65}{9}{2}
\sqblock{65}{5}{2}
\sqblock{65}{1}{2}
\sqblock{69}{1}{2}
\sqblock{77}{5}{2}
\sqblock{73}{1}{2}
\sqblock{77}{1}{2}
\sqblock{93}{13}{2}
\sqblock{89}{13}{2}
\sqblock{93}{9}{2}
\sqblock{81}{5}{2}
\sqblock{81}{1}{2}
\sqblock{85}{1}{2}
\sqblock{93}{5}{2}
\sqblock{89}{1}{2}
\sqblock{93}{1}{2}
\sqblock{125}{29}{2}
\sqblock{121}{29}{2}
\sqblock{125}{25}{2}
\sqblock{117}{29}{2}
\sqblock{113}{29}{2}
\sqblock{113}{25}{2}
\sqblock{125}{21}{2}
\sqblock{121}{17}{2}
\sqblock{125}{17}{2}
\sqblock{101}{13}{2}
\sqblock{97}{13}{2}
\sqblock{97}{9}{2}
\sqblock{97}{5}{2}
\sqblock{97}{1}{2}
\sqblock{101}{1}{2}
\sqblock{109}{5}{2}
\sqblock{105}{1}{2}
\sqblock{109}{1}{2}
\sqblock{125}{13}{2}
\sqblock{121}{13}{2}
\sqblock{125}{9}{2}
\sqblock{113}{5}{2}
\sqblock{113}{1}{2}
\sqblock{117}{1}{2}
\sqblock{125}{5}{2}
\sqblock{121}{1}{2}
\sqblock{125}{1}{2}
\sqblock{-3}{125}{2}
\sqblock{-7}{125}{2}
\sqblock{-3}{121}{2}
\sqblock{-11}{125}{2}
\sqblock{-15}{125}{2}
\sqblock{-15}{121}{2}
\sqblock{-3}{117}{2}
\sqblock{-7}{113}{2}
\sqblock{-3}{113}{2}
\sqblock{-19}{125}{2}
\sqblock{-23}{125}{2}
\sqblock{-19}{121}{2}
\sqblock{-27}{125}{2}
\sqblock{-31}{125}{2}
\sqblock{-31}{121}{2}
\sqblock{-31}{117}{2}
\sqblock{-31}{113}{2}
\sqblock{-27}{113}{2}
\sqblock{-3}{109}{2}
\sqblock{-7}{109}{2}
\sqblock{-3}{105}{2}
\sqblock{-15}{101}{2}
\sqblock{-15}{97}{2}
\sqblock{-11}{97}{2}
\sqblock{-3}{101}{2}
\sqblock{-7}{97}{2}
\sqblock{-3}{97}{2}
\sqblock{-35}{125}{2}
\sqblock{-39}{125}{2}
\sqblock{-35}{121}{2}
\sqblock{-43}{125}{2}
\sqblock{-47}{125}{2}
\sqblock{-47}{121}{2}
\sqblock{-35}{117}{2}
\sqblock{-39}{113}{2}
\sqblock{-35}{113}{2}
\sqblock{-51}{125}{2}
\sqblock{-55}{125}{2}
\sqblock{-51}{121}{2}
\sqblock{-59}{125}{2}
\sqblock{-63}{125}{2}
\sqblock{-63}{121}{2}
\sqblock{-63}{117}{2}
\sqblock{-63}{113}{2}
\sqblock{-59}{113}{2}
\sqblock{-59}{109}{2}
\sqblock{-63}{109}{2}
\sqblock{-63}{105}{2}
\sqblock{-63}{101}{2}
\sqblock{-63}{97}{2}
\sqblock{-59}{97}{2}
\sqblock{-51}{101}{2}
\sqblock{-55}{97}{2}
\sqblock{-51}{97}{2}
\sqblock{-3}{93}{2}
\sqblock{-7}{93}{2}
\sqblock{-3}{89}{2}
\sqblock{-11}{93}{2}
\sqblock{-15}{93}{2}
\sqblock{-15}{89}{2}
\sqblock{-3}{85}{2}
\sqblock{-7}{81}{2}
\sqblock{-3}{81}{2}
\sqblock{-27}{77}{2}
\sqblock{-31}{77}{2}
\sqblock{-31}{73}{2}
\sqblock{-31}{69}{2}
\sqblock{-31}{65}{2}
\sqblock{-27}{65}{2}
\sqblock{-19}{69}{2}
\sqblock{-23}{65}{2}
\sqblock{-19}{65}{2}
\sqblock{-3}{77}{2}
\sqblock{-7}{77}{2}
\sqblock{-3}{73}{2}
\sqblock{-15}{69}{2}
\sqblock{-15}{65}{2}
\sqblock{-11}{65}{2}
\sqblock{-3}{69}{2}
\sqblock{-7}{65}{2}
\sqblock{-3}{65}{2}
\sqblock{-67}{125}{2}
\sqblock{-71}{125}{2}
\sqblock{-67}{121}{2}
\sqblock{-75}{125}{2}
\sqblock{-79}{125}{2}
\sqblock{-79}{121}{2}
\sqblock{-67}{117}{2}
\sqblock{-71}{113}{2}
\sqblock{-67}{113}{2}
\sqblock{-83}{125}{2}
\sqblock{-87}{125}{2}
\sqblock{-83}{121}{2}
\sqblock{-91}{125}{2}
\sqblock{-95}{125}{2}
\sqblock{-95}{121}{2}
\sqblock{-95}{117}{2}
\sqblock{-95}{113}{2}
\sqblock{-91}{113}{2}
\sqblock{-67}{109}{2}
\sqblock{-71}{109}{2}
\sqblock{-67}{105}{2}
\sqblock{-79}{101}{2}
\sqblock{-79}{97}{2}
\sqblock{-75}{97}{2}
\sqblock{-67}{101}{2}
\sqblock{-71}{97}{2}
\sqblock{-67}{97}{2}
\sqblock{-99}{125}{2}
\sqblock{-103}{125}{2}
\sqblock{-99}{121}{2}
\sqblock{-107}{125}{2}
\sqblock{-111}{125}{2}
\sqblock{-111}{121}{2}
\sqblock{-99}{117}{2}
\sqblock{-103}{113}{2}
\sqblock{-99}{113}{2}
\sqblock{-115}{125}{2}
\sqblock{-119}{125}{2}
\sqblock{-115}{121}{2}
\sqblock{-123}{125}{2}
\sqblock{-127}{125}{2}
\sqblock{-127}{121}{2}
\sqblock{-127}{117}{2}
\sqblock{-127}{113}{2}
\sqblock{-123}{113}{2}
\sqblock{-123}{109}{2}
\sqblock{-127}{109}{2}
\sqblock{-127}{105}{2}
\sqblock{-127}{101}{2}
\sqblock{-127}{97}{2}
\sqblock{-123}{97}{2}
\sqblock{-115}{101}{2}
\sqblock{-119}{97}{2}
\sqblock{-115}{97}{2}
\sqblock{-115}{93}{2}
\sqblock{-119}{93}{2}
\sqblock{-115}{89}{2}
\sqblock{-123}{93}{2}
\sqblock{-127}{93}{2}
\sqblock{-127}{89}{2}
\sqblock{-127}{85}{2}
\sqblock{-127}{81}{2}
\sqblock{-123}{81}{2}
\sqblock{-123}{77}{2}
\sqblock{-127}{77}{2}
\sqblock{-127}{73}{2}
\sqblock{-127}{69}{2}
\sqblock{-127}{65}{2}
\sqblock{-123}{65}{2}
\sqblock{-115}{69}{2}
\sqblock{-119}{65}{2}
\sqblock{-115}{65}{2}
\sqblock{-99}{77}{2}
\sqblock{-103}{77}{2}
\sqblock{-99}{73}{2}
\sqblock{-111}{69}{2}
\sqblock{-111}{65}{2}
\sqblock{-107}{65}{2}
\sqblock{-99}{69}{2}
\sqblock{-103}{65}{2}
\sqblock{-99}{65}{2}
\sqblock{-99}{61}{2}
\sqblock{-103}{61}{2}
\sqblock{-99}{57}{2}
\sqblock{-107}{61}{2}
\sqblock{-111}{61}{2}
\sqblock{-111}{57}{2}
\sqblock{-99}{53}{2}
\sqblock{-103}{49}{2}
\sqblock{-99}{49}{2}
\sqblock{-115}{61}{2}
\sqblock{-119}{61}{2}
\sqblock{-115}{57}{2}
\sqblock{-123}{61}{2}
\sqblock{-127}{61}{2}
\sqblock{-127}{57}{2}
\sqblock{-127}{53}{2}
\sqblock{-127}{49}{2}
\sqblock{-123}{49}{2}
\sqblock{-123}{45}{2}
\sqblock{-127}{45}{2}
\sqblock{-127}{41}{2}
\sqblock{-127}{37}{2}
\sqblock{-127}{33}{2}
\sqblock{-123}{33}{2}
\sqblock{-115}{37}{2}
\sqblock{-119}{33}{2}
\sqblock{-115}{33}{2}
\sqblock{-115}{29}{2}
\sqblock{-119}{29}{2}
\sqblock{-115}{25}{2}
\sqblock{-123}{29}{2}
\sqblock{-127}{29}{2}
\sqblock{-127}{25}{2}
\sqblock{-127}{21}{2}
\sqblock{-127}{17}{2}
\sqblock{-123}{17}{2}
\sqblock{-123}{13}{2}
\sqblock{-127}{13}{2}
\sqblock{-127}{9}{2}
\sqblock{-127}{5}{2}
\sqblock{-127}{1}{2}
\sqblock{-123}{1}{2}
\sqblock{-115}{5}{2}
\sqblock{-119}{1}{2}
\sqblock{-115}{1}{2}
\sqblock{-99}{13}{2}
\sqblock{-103}{13}{2}
\sqblock{-99}{9}{2}
\sqblock{-111}{5}{2}
\sqblock{-111}{1}{2}
\sqblock{-107}{1}{2}
\sqblock{-99}{5}{2}
\sqblock{-103}{1}{2}
\sqblock{-99}{1}{2}
\sqblock{-67}{29}{2}
\sqblock{-71}{29}{2}
\sqblock{-67}{25}{2}
\sqblock{-75}{29}{2}
\sqblock{-79}{29}{2}
\sqblock{-79}{25}{2}
\sqblock{-67}{21}{2}
\sqblock{-71}{17}{2}
\sqblock{-67}{17}{2}
\sqblock{-91}{13}{2}
\sqblock{-95}{13}{2}
\sqblock{-95}{9}{2}
\sqblock{-95}{5}{2}
\sqblock{-95}{1}{2}
\sqblock{-91}{1}{2}
\sqblock{-83}{5}{2}
\sqblock{-87}{1}{2}
\sqblock{-83}{1}{2}
\sqblock{-67}{13}{2}
\sqblock{-71}{13}{2}
\sqblock{-67}{9}{2}
\sqblock{-79}{5}{2}
\sqblock{-79}{1}{2}
\sqblock{-75}{1}{2}
\sqblock{-67}{5}{2}
\sqblock{-71}{1}{2}
\sqblock{-67}{1}{2}
\sqblock{-67}{-3}{2}
\sqblock{-71}{-3}{2}
\sqblock{-67}{-7}{2}
\sqblock{-75}{-3}{2}
\sqblock{-79}{-3}{2}
\sqblock{-79}{-7}{2}
\sqblock{-67}{-11}{2}
\sqblock{-71}{-15}{2}
\sqblock{-67}{-15}{2}
\sqblock{-83}{-3}{2}
\sqblock{-87}{-3}{2}
\sqblock{-83}{-7}{2}
\sqblock{-91}{-3}{2}
\sqblock{-95}{-3}{2}
\sqblock{-95}{-7}{2}
\sqblock{-95}{-11}{2}
\sqblock{-95}{-15}{2}
\sqblock{-91}{-15}{2}
\sqblock{-67}{-19}{2}
\sqblock{-71}{-19}{2}
\sqblock{-67}{-23}{2}
\sqblock{-79}{-27}{2}
\sqblock{-79}{-31}{2}
\sqblock{-75}{-31}{2}
\sqblock{-67}{-27}{2}
\sqblock{-71}{-31}{2}
\sqblock{-67}{-31}{2}
\sqblock{-99}{-3}{2}
\sqblock{-103}{-3}{2}
\sqblock{-99}{-7}{2}
\sqblock{-107}{-3}{2}
\sqblock{-111}{-3}{2}
\sqblock{-111}{-7}{2}
\sqblock{-99}{-11}{2}
\sqblock{-103}{-15}{2}
\sqblock{-99}{-15}{2}
\sqblock{-115}{-3}{2}
\sqblock{-119}{-3}{2}
\sqblock{-115}{-7}{2}
\sqblock{-123}{-3}{2}
\sqblock{-127}{-3}{2}
\sqblock{-127}{-7}{2}
\sqblock{-127}{-11}{2}
\sqblock{-127}{-15}{2}
\sqblock{-123}{-15}{2}
\sqblock{-123}{-19}{2}
\sqblock{-127}{-19}{2}
\sqblock{-127}{-23}{2}
\sqblock{-127}{-27}{2}
\sqblock{-127}{-31}{2}
\sqblock{-123}{-31}{2}
\sqblock{-115}{-27}{2}
\sqblock{-119}{-31}{2}
\sqblock{-115}{-31}{2}
\sqblock{-115}{-35}{2}
\sqblock{-119}{-35}{2}
\sqblock{-115}{-39}{2}
\sqblock{-123}{-35}{2}
\sqblock{-127}{-35}{2}
\sqblock{-127}{-39}{2}
\sqblock{-127}{-43}{2}
\sqblock{-127}{-47}{2}
\sqblock{-123}{-47}{2}
\sqblock{-123}{-51}{2}
\sqblock{-127}{-51}{2}
\sqblock{-127}{-55}{2}
\sqblock{-127}{-59}{2}
\sqblock{-127}{-63}{2}
\sqblock{-123}{-63}{2}
\sqblock{-115}{-59}{2}
\sqblock{-119}{-63}{2}
\sqblock{-115}{-63}{2}
\sqblock{-99}{-51}{2}
\sqblock{-103}{-51}{2}
\sqblock{-99}{-55}{2}
\sqblock{-111}{-59}{2}
\sqblock{-111}{-63}{2}
\sqblock{-107}{-63}{2}
\sqblock{-99}{-59}{2}
\sqblock{-103}{-63}{2}
\sqblock{-99}{-63}{2}
\sqblock{-99}{-67}{2}
\sqblock{-103}{-67}{2}
\sqblock{-99}{-71}{2}
\sqblock{-107}{-67}{2}
\sqblock{-111}{-67}{2}
\sqblock{-111}{-71}{2}
\sqblock{-99}{-75}{2}
\sqblock{-103}{-79}{2}
\sqblock{-99}{-79}{2}
\sqblock{-115}{-67}{2}
\sqblock{-119}{-67}{2}
\sqblock{-115}{-71}{2}
\sqblock{-123}{-67}{2}
\sqblock{-127}{-67}{2}
\sqblock{-127}{-71}{2}
\sqblock{-127}{-75}{2}
\sqblock{-127}{-79}{2}
\sqblock{-123}{-79}{2}
\sqblock{-123}{-83}{2}
\sqblock{-127}{-83}{2}
\sqblock{-127}{-87}{2}
\sqblock{-127}{-91}{2}
\sqblock{-127}{-95}{2}
\sqblock{-123}{-95}{2}
\sqblock{-115}{-91}{2}
\sqblock{-119}{-95}{2}
\sqblock{-115}{-95}{2}
\sqblock{-115}{-99}{2}
\sqblock{-119}{-99}{2}
\sqblock{-115}{-103}{2}
\sqblock{-123}{-99}{2}
\sqblock{-127}{-99}{2}
\sqblock{-127}{-103}{2}
\sqblock{-127}{-107}{2}
\sqblock{-127}{-111}{2}
\sqblock{-123}{-111}{2}
\sqblock{-123}{-115}{2}
\sqblock{-127}{-115}{2}
\sqblock{-127}{-119}{2}
\sqblock{-127}{-123}{2}
\sqblock{-127}{-127}{2}
\sqblock{-123}{-127}{2}
\sqblock{-115}{-123}{2}
\sqblock{-119}{-127}{2}
\sqblock{-115}{-127}{2}
\sqblock{-99}{-115}{2}
\sqblock{-103}{-115}{2}
\sqblock{-99}{-119}{2}
\sqblock{-111}{-123}{2}
\sqblock{-111}{-127}{2}
\sqblock{-107}{-127}{2}
\sqblock{-99}{-123}{2}
\sqblock{-103}{-127}{2}
\sqblock{-99}{-127}{2}
\sqblock{-67}{-99}{2}
\sqblock{-71}{-99}{2}
\sqblock{-67}{-103}{2}
\sqblock{-75}{-99}{2}
\sqblock{-79}{-99}{2}
\sqblock{-79}{-103}{2}
\sqblock{-67}{-107}{2}
\sqblock{-71}{-111}{2}
\sqblock{-67}{-111}{2}
\sqblock{-91}{-115}{2}
\sqblock{-95}{-115}{2}
\sqblock{-95}{-119}{2}
\sqblock{-95}{-123}{2}
\sqblock{-95}{-127}{2}
\sqblock{-91}{-127}{2}
\sqblock{-83}{-123}{2}
\sqblock{-87}{-127}{2}
\sqblock{-83}{-127}{2}
\sqblock{-67}{-115}{2}
\sqblock{-71}{-115}{2}
\sqblock{-67}{-119}{2}
\sqblock{-79}{-123}{2}
\sqblock{-79}{-127}{2}
\sqblock{-75}{-127}{2}
\sqblock{-67}{-123}{2}
\sqblock{-71}{-127}{2}
\sqblock{-67}{-127}{2}
\sqblock{-3}{-67}{2}
\sqblock{-7}{-67}{2}
\sqblock{-3}{-71}{2}
\sqblock{-11}{-67}{2}
\sqblock{-15}{-67}{2}
\sqblock{-15}{-71}{2}
\sqblock{-3}{-75}{2}
\sqblock{-7}{-79}{2}
\sqblock{-3}{-79}{2}
\sqblock{-19}{-67}{2}
\sqblock{-23}{-67}{2}
\sqblock{-19}{-71}{2}
\sqblock{-27}{-67}{2}
\sqblock{-31}{-67}{2}
\sqblock{-31}{-71}{2}
\sqblock{-31}{-75}{2}
\sqblock{-31}{-79}{2}
\sqblock{-27}{-79}{2}
\sqblock{-3}{-83}{2}
\sqblock{-7}{-83}{2}
\sqblock{-3}{-87}{2}
\sqblock{-15}{-91}{2}
\sqblock{-15}{-95}{2}
\sqblock{-11}{-95}{2}
\sqblock{-3}{-91}{2}
\sqblock{-7}{-95}{2}
\sqblock{-3}{-95}{2}
\sqblock{-51}{-99}{2}
\sqblock{-55}{-99}{2}
\sqblock{-51}{-103}{2}
\sqblock{-59}{-99}{2}
\sqblock{-63}{-99}{2}
\sqblock{-63}{-103}{2}
\sqblock{-63}{-107}{2}
\sqblock{-63}{-111}{2}
\sqblock{-59}{-111}{2}
\sqblock{-59}{-115}{2}
\sqblock{-63}{-115}{2}
\sqblock{-63}{-119}{2}
\sqblock{-63}{-123}{2}
\sqblock{-63}{-127}{2}
\sqblock{-59}{-127}{2}
\sqblock{-51}{-123}{2}
\sqblock{-55}{-127}{2}
\sqblock{-51}{-127}{2}
\sqblock{-35}{-115}{2}
\sqblock{-39}{-115}{2}
\sqblock{-35}{-119}{2}
\sqblock{-47}{-123}{2}
\sqblock{-47}{-127}{2}
\sqblock{-43}{-127}{2}
\sqblock{-35}{-123}{2}
\sqblock{-39}{-127}{2}
\sqblock{-35}{-127}{2}
\sqblock{-3}{-99}{2}
\sqblock{-7}{-99}{2}
\sqblock{-3}{-103}{2}
\sqblock{-11}{-99}{2}
\sqblock{-15}{-99}{2}
\sqblock{-15}{-103}{2}
\sqblock{-3}{-107}{2}
\sqblock{-7}{-111}{2}
\sqblock{-3}{-111}{2}
\sqblock{-27}{-115}{2}
\sqblock{-31}{-115}{2}
\sqblock{-31}{-119}{2}
\sqblock{-31}{-123}{2}
\sqblock{-31}{-127}{2}
\sqblock{-27}{-127}{2}
\sqblock{-19}{-123}{2}
\sqblock{-23}{-127}{2}
\sqblock{-19}{-127}{2}
\sqblock{-3}{-115}{2}
\sqblock{-7}{-115}{2}
\sqblock{-3}{-119}{2}
\sqblock{-15}{-123}{2}
\sqblock{-15}{-127}{2}
\sqblock{-11}{-127}{2}
\sqblock{-3}{-123}{2}
\sqblock{-7}{-127}{2}
\sqblock{-3}{-127}{2}
\sqblock{125}{-3}{2}
\sqblock{121}{-3}{2}
\sqblock{125}{-7}{2}
\sqblock{117}{-3}{2}
\sqblock{113}{-3}{2}
\sqblock{113}{-7}{2}
\sqblock{125}{-11}{2}
\sqblock{121}{-15}{2}
\sqblock{125}{-15}{2}
\sqblock{109}{-3}{2}
\sqblock{105}{-3}{2}
\sqblock{109}{-7}{2}
\sqblock{101}{-3}{2}
\sqblock{97}{-3}{2}
\sqblock{97}{-7}{2}
\sqblock{97}{-11}{2}
\sqblock{97}{-15}{2}
\sqblock{101}{-15}{2}
\sqblock{125}{-19}{2}
\sqblock{121}{-19}{2}
\sqblock{125}{-23}{2}
\sqblock{113}{-27}{2}
\sqblock{113}{-31}{2}
\sqblock{117}{-31}{2}
\sqblock{125}{-27}{2}
\sqblock{121}{-31}{2}
\sqblock{125}{-31}{2}
\sqblock{93}{-3}{2}
\sqblock{89}{-3}{2}
\sqblock{93}{-7}{2}
\sqblock{85}{-3}{2}
\sqblock{81}{-3}{2}
\sqblock{81}{-7}{2}
\sqblock{93}{-11}{2}
\sqblock{89}{-15}{2}
\sqblock{93}{-15}{2}
\sqblock{77}{-3}{2}
\sqblock{73}{-3}{2}
\sqblock{77}{-7}{2}
\sqblock{69}{-3}{2}
\sqblock{65}{-3}{2}
\sqblock{65}{-7}{2}
\sqblock{65}{-11}{2}
\sqblock{65}{-15}{2}
\sqblock{69}{-15}{2}
\sqblock{69}{-19}{2}
\sqblock{65}{-19}{2}
\sqblock{65}{-23}{2}
\sqblock{65}{-27}{2}
\sqblock{65}{-31}{2}
\sqblock{69}{-31}{2}
\sqblock{77}{-27}{2}
\sqblock{73}{-31}{2}
\sqblock{77}{-31}{2}
\sqblock{125}{-35}{2}
\sqblock{121}{-35}{2}
\sqblock{125}{-39}{2}
\sqblock{117}{-35}{2}
\sqblock{113}{-35}{2}
\sqblock{113}{-39}{2}
\sqblock{125}{-43}{2}
\sqblock{121}{-47}{2}
\sqblock{125}{-47}{2}
\sqblock{101}{-51}{2}
\sqblock{97}{-51}{2}
\sqblock{97}{-55}{2}
\sqblock{97}{-59}{2}
\sqblock{97}{-63}{2}
\sqblock{101}{-63}{2}
\sqblock{109}{-59}{2}
\sqblock{105}{-63}{2}
\sqblock{109}{-63}{2}
\sqblock{125}{-51}{2}
\sqblock{121}{-51}{2}
\sqblock{125}{-55}{2}
\sqblock{113}{-59}{2}
\sqblock{113}{-63}{2}
\sqblock{117}{-63}{2}
\sqblock{125}{-59}{2}
\sqblock{121}{-63}{2}
\sqblock{125}{-63}{2}
\sqblock{29}{-67}{2}
\sqblock{25}{-67}{2}
\sqblock{29}{-71}{2}
\sqblock{21}{-67}{2}
\sqblock{17}{-67}{2}
\sqblock{17}{-71}{2}
\sqblock{29}{-75}{2}
\sqblock{25}{-79}{2}
\sqblock{29}{-79}{2}
\sqblock{13}{-67}{2}
\sqblock{9}{-67}{2}
\sqblock{13}{-71}{2}
\sqblock{5}{-67}{2}
\sqblock{1}{-67}{2}
\sqblock{1}{-71}{2}
\sqblock{1}{-75}{2}
\sqblock{1}{-79}{2}
\sqblock{5}{-79}{2}
\sqblock{5}{-83}{2}
\sqblock{1}{-83}{2}
\sqblock{1}{-87}{2}
\sqblock{1}{-91}{2}
\sqblock{1}{-95}{2}
\sqblock{5}{-95}{2}
\sqblock{13}{-91}{2}
\sqblock{9}{-95}{2}
\sqblock{13}{-95}{2}
\sqblock{13}{-99}{2}
\sqblock{9}{-99}{2}
\sqblock{13}{-103}{2}
\sqblock{5}{-99}{2}
\sqblock{1}{-99}{2}
\sqblock{1}{-103}{2}
\sqblock{1}{-107}{2}
\sqblock{1}{-111}{2}
\sqblock{5}{-111}{2}
\sqblock{5}{-115}{2}
\sqblock{1}{-115}{2}
\sqblock{1}{-119}{2}
\sqblock{1}{-123}{2}
\sqblock{1}{-127}{2}
\sqblock{5}{-127}{2}
\sqblock{13}{-123}{2}
\sqblock{9}{-127}{2}
\sqblock{13}{-127}{2}
\sqblock{29}{-115}{2}
\sqblock{25}{-115}{2}
\sqblock{29}{-119}{2}
\sqblock{17}{-123}{2}
\sqblock{17}{-127}{2}
\sqblock{21}{-127}{2}
\sqblock{29}{-123}{2}
\sqblock{25}{-127}{2}
\sqblock{29}{-127}{2}
\sqblock{61}{-99}{2}
\sqblock{57}{-99}{2}
\sqblock{61}{-103}{2}
\sqblock{53}{-99}{2}
\sqblock{49}{-99}{2}
\sqblock{49}{-103}{2}
\sqblock{61}{-107}{2}
\sqblock{57}{-111}{2}
\sqblock{61}{-111}{2}
\sqblock{37}{-115}{2}
\sqblock{33}{-115}{2}
\sqblock{33}{-119}{2}
\sqblock{33}{-123}{2}
\sqblock{33}{-127}{2}
\sqblock{37}{-127}{2}
\sqblock{45}{-123}{2}
\sqblock{41}{-127}{2}
\sqblock{45}{-127}{2}
\sqblock{61}{-115}{2}
\sqblock{57}{-115}{2}
\sqblock{61}{-119}{2}
\sqblock{49}{-123}{2}
\sqblock{49}{-127}{2}
\sqblock{53}{-127}{2}
\sqblock{61}{-123}{2}
\sqblock{57}{-127}{2}
\sqblock{61}{-127}{2}
\sqblock{125}{-67}{2}
\sqblock{121}{-67}{2}
\sqblock{125}{-71}{2}
\sqblock{117}{-67}{2}
\sqblock{113}{-67}{2}
\sqblock{113}{-71}{2}
\sqblock{125}{-75}{2}
\sqblock{121}{-79}{2}
\sqblock{125}{-79}{2}
\sqblock{109}{-67}{2}
\sqblock{105}{-67}{2}
\sqblock{109}{-71}{2}
\sqblock{101}{-67}{2}
\sqblock{97}{-67}{2}
\sqblock{97}{-71}{2}
\sqblock{97}{-75}{2}
\sqblock{97}{-79}{2}
\sqblock{101}{-79}{2}
\sqblock{125}{-83}{2}
\sqblock{121}{-83}{2}
\sqblock{125}{-87}{2}
\sqblock{113}{-91}{2}
\sqblock{113}{-95}{2}
\sqblock{117}{-95}{2}
\sqblock{125}{-91}{2}
\sqblock{121}{-95}{2}
\sqblock{125}{-95}{2}
\sqblock{77}{-99}{2}
\sqblock{73}{-99}{2}
\sqblock{77}{-103}{2}
\sqblock{69}{-99}{2}
\sqblock{65}{-99}{2}
\sqblock{65}{-103}{2}
\sqblock{65}{-107}{2}
\sqblock{65}{-111}{2}
\sqblock{69}{-111}{2}
\sqblock{69}{-115}{2}
\sqblock{65}{-115}{2}
\sqblock{65}{-119}{2}
\sqblock{65}{-123}{2}
\sqblock{65}{-127}{2}
\sqblock{69}{-127}{2}
\sqblock{77}{-123}{2}
\sqblock{73}{-127}{2}
\sqblock{77}{-127}{2}
\sqblock{93}{-115}{2}
\sqblock{89}{-115}{2}
\sqblock{93}{-119}{2}
\sqblock{81}{-123}{2}
\sqblock{81}{-127}{2}
\sqblock{85}{-127}{2}
\sqblock{93}{-123}{2}
\sqblock{89}{-127}{2}
\sqblock{93}{-127}{2}
\sqblock{125}{-99}{2}
\sqblock{121}{-99}{2}
\sqblock{125}{-103}{2}
\sqblock{117}{-99}{2}
\sqblock{113}{-99}{2}
\sqblock{113}{-103}{2}
\sqblock{125}{-107}{2}
\sqblock{121}{-111}{2}
\sqblock{125}{-111}{2}
\sqblock{101}{-115}{2}
\sqblock{97}{-115}{2}
\sqblock{97}{-119}{2}
\sqblock{97}{-123}{2}
\sqblock{97}{-127}{2}
\sqblock{101}{-127}{2}
\sqblock{109}{-123}{2}
\sqblock{105}{-127}{2}
\sqblock{109}{-127}{2}
\sqblock{125}{-115}{2}
\sqblock{121}{-115}{2}
\sqblock{125}{-119}{2}
\sqblock{113}{-123}{2}
\sqblock{113}{-127}{2}
\sqblock{117}{-127}{2}
\sqblock{125}{-123}{2}
\sqblock{121}{-127}{2}
\sqblock{125}{-127}{2}
\pgfusepath{fill}}
\tikzset{trace/.style={line width=1.05pt,draw=ink,line cap=round,line join=round,
  preaction={draw=white,line width=2.6pt},-{Stealth[length=4.2pt,width=4.6pt]}}}
\begin{scope}[shift={(0.0cm,0)},x=3.2cm,y=3.2cm]
\fill[white] (-.68,.59) rectangle (.68,2.06);
\begin{scope}
\clip (-.68,.59) rectangle (.68,2.06);
\begin{scope}[x=.05cm,y=.05cm]
\pgfsetfillcolor{ice}
\zoomcells
\end{scope}
\draw[coral,line width=1.3pt] (0,1) -- (0,2);
\draw[draw=thin] (-.68,2)--(.68,2);
\foreach \s in {-1,1}{
\draw[trace] (\s*.62,1.38) -- (\s*.035,1.965);
}
\filldraw[draw=white,fill=coral,line width=.5pt] (0,2) circle[radius=2.5pt];
\end{scope}
\draw[draw=thin,line width=.45pt] (-.68,.59) rectangle (.68,2.06);
\node[below=4pt,ink] at (0,.59) {$y=2$ \enspace $\cdot$ \enspace two ends};
\end{scope}
\begin{scope}[shift={(5.1cm,0)},x=3.2cm,y=3.2cm]
\fill[white] (-.68,.59) rectangle (.68,2.06);
\begin{scope}
\clip (-.68,.59) rectangle (.68,2.06);
\begin{scope}[x=.05cm,y=.05cm]
\pgfsetfillcolor{ice}
\zoomcells
\end{scope}
\draw[coral,line width=1.3pt] (0,1) -- (0,2);
\draw[draw=thin] (-.68,2)--(.68,2);
\foreach \s in {-1,1}{
\draw[trace] (\s*.62,1.38) -- (\s*.50,1.50) -- (\s*.035,1.035);
}
\draw[trace,draw=sea] (0,.64)--(0,.95);
\filldraw[draw=white,fill=coral,line width=.5pt] (0,1) circle[radius=2.5pt];
\end{scope}
\draw[draw=thin,line width=.45pt] (-.68,.59) rectangle (.68,2.06);
\node[below=4pt,ink] at (0,.59) {$y=1$ \enspace $\cdot$ \enspace three ends};
\end{scope}
\begin{scope}[shift={(10.2cm,0)},x=3.2cm,y=3.2cm]
\fill[white] (-.68,.59) rectangle (.68,2.06);
\begin{scope}
\clip (-.68,.59) rectangle (.68,2.06);
\begin{scope}[x=.05cm,y=.05cm]
\pgfsetfillcolor{ice}
\zoomcells
\end{scope}
\draw[coral,line width=1.3pt] (0,1) -- (0,2);
\draw[draw=thin] (-.68,2)--(.68,2);
\foreach \s in {-1,1}{
\draw[trace] (\s*.50,1.50) -- (\s*.25,1.75) -- (\s*.035,1.535);
\draw[trace] (\s*.50,1.50) -- (\s*.25,1.25) -- (\s*.035,1.465);
}
\filldraw[draw=white,fill=coral,line width=.5pt] (0,1.5) circle[radius=2.5pt];
\end{scope}
\draw[draw=thin,line width=.45pt] (-.68,.59) rectangle (.68,2.06);
\node[below=4pt,ink] at (0,.59) {$y=3/2$ \enspace $\cdot$ \enspace four ends};
\end{scope}
\end{tikzpicture}
\endgroup

%% file: fig-grid.tex
\begin{tikzpicture}[line join=round,line cap=round,font=\sffamily\small]
\begin{scope}[shift={(0cm,0)},x=1.03cm,y=1.03cm]
\fill[fog!55] (-2,-2) rectangle (2,2);
\draw[slate,line width=.66pt] (-2,-2)--(-2,-1);
\draw[slate,line width=.66pt] (-2,-2)--(-1,-2);
\draw[slate,line width=.66pt] (-2,-1)--(-2,0);
\draw[slate,line width=.66pt] (-2,0)--(-2,1);
\draw[slate,line width=.66pt] (-2,0)--(-1,0);
\draw[slate,line width=.66pt] (-2,1)--(-2,2);
\draw[slate,line width=.66pt] (-2,2)--(-1,2);
\draw[slate,line width=.66pt] (-1,-2)--(0,-2);
\draw[slate,line width=.66pt] (-1,2)--(0,2);
\draw[slate,line width=.66pt] (0,-2)--(0,-1);
\draw[slate,line width=.66pt] (0,-2)--(1,-2);
\draw[slate,line width=.66pt] (0,1)--(0,2);
\draw[slate,line width=.66pt] (0,2)--(1,2);
\draw[slate,line width=.66pt] (1,-2)--(2,-2);
\draw[slate,line width=.66pt] (1,0)--(2,0);
\draw[slate,line width=.66pt] (1,2)--(2,2);
\draw[slate,line width=.66pt] (2,-2)--(2,-1);
\draw[slate,line width=.66pt] (2,-1)--(2,0);
\draw[slate,line width=.66pt] (2,0)--(2,1);
\draw[slate,line width=.66pt] (2,1)--(2,2);
\fill[slate] (-2,-2) circle[radius=1.5pt];
\fill[slate] (-2,-1) circle[radius=1.5pt];
\fill[slate] (-2,0) circle[radius=1.5pt];
\fill[slate] (-2,1) circle[radius=1.5pt];
\fill[slate] (-2,2) circle[radius=1.5pt];
\fill[slate] (-1,-2) circle[radius=1.5pt];
\fill[slate] (-1,0) circle[radius=1.5pt];
\fill[slate] (-1,2) circle[radius=1.5pt];
\fill[slate] (0,-2) circle[radius=1.5pt];
\fill[slate] (0,-1) circle[radius=1.5pt];
\fill[slate] (0,2) circle[radius=1.5pt];
\fill[slate] (1,-2) circle[radius=1.5pt];
\fill[slate] (1,0) circle[radius=1.5pt];
\fill[slate] (1,2) circle[radius=1.5pt];
\fill[slate] (2,-2) circle[radius=1.5pt];
\fill[slate] (2,-1) circle[radius=1.5pt];
\fill[slate] (2,0) circle[radius=1.5pt];
\fill[slate] (2,1) circle[radius=1.5pt];
\fill[slate] (2,2) circle[radius=1.5pt];
\draw[fill=white,draw=ink,line width=.9pt](0,1) circle[radius=2.35pt];
\node[ink,below=2.7pt] at (0,-2) {$h=1$\enspace$\cdot$\enspace one component};
\end{scope}
\begin{scope}[shift={(5.12cm,0)},x=1.03cm,y=1.03cm]
\fill[fog!55] (-2,-2) rectangle (2,2);
\draw[slate,line width=.66pt] (-2,-2)--(-2,-1.5);
\draw[slate,line width=.66pt] (-2,-2)--(-1.5,-2);
\draw[slate,line width=.66pt] (-2,-1.5)--(-2,-1);
\draw[slate,line width=.66pt] (-2,-1)--(-2,-0.5);
\draw[slate,line width=.66pt] (-2,-1)--(-1.5,-1);
\draw[slate,line width=.66pt] (-2,-0.5)--(-2,0);
\draw[slate,line width=.66pt] (-2,0)--(-2,0.5);
\draw[slate,line width=.66pt] (-2,0)--(-1.5,0);
\draw[slate,line width=.66pt] (-2,0.5)--(-2,1);
\draw[slate,line width=.66pt] (-2,1)--(-2,1.5);
\draw[slate,line width=.66pt] (-2,1)--(-1.5,1);
\draw[slate,line width=.66pt] (-2,1.5)--(-2,2);
\draw[slate,line width=.66pt] (-2,2)--(-1.5,2);
\draw[slate,line width=.66pt] (-1.5,-2)--(-1,-2);
\draw[slate,line width=.66pt] (-1.5,0)--(-1,0);
\draw[slate,line width=.66pt] (-1.5,2)--(-1,2);
\draw[slate,line width=.66pt] (-1,-2)--(-1,-1.5);
\draw[slate,line width=.66pt] (-1,-2)--(-0.5,-2);
\draw[slate,line width=.66pt] (-1,-0.5)--(-1,0);
\draw[slate,line width=.66pt] (-1,0)--(-1,0.5);
\draw[slate,line width=.66pt] (-1,1.5)--(-1,2);
\draw[slate,line width=.66pt] (-1,2)--(-0.5,2);
\draw[slate,line width=.66pt] (-0.5,-2)--(0,-2);
\draw[slate,line width=.66pt] (-0.5,-1)--(0,-1);
\draw[sea,line width=1.15pt] (-0.5,1)--(0,1);
\draw[slate,line width=.66pt] (-0.5,2)--(0,2);
\draw[slate,line width=.66pt] (0,-2)--(0,-1.5);
\draw[slate,line width=.66pt] (0,-2)--(0.5,-2);
\draw[slate,line width=.66pt] (0,-1.5)--(0,-1);
\draw[slate,line width=.66pt] (0,-1)--(0.5,-1);
\draw[slate,line width=.66pt] (0,1)--(0,1.5);
\draw[coral,line width=1.15pt] (0,1)--(0.5,1);
\draw[slate,line width=.66pt] (0,1.5)--(0,2);
\draw[slate,line width=.66pt] (0,2)--(0.5,2);
\draw[slate,line width=.66pt] (0.5,-2)--(1,-2);
\draw[slate,line width=.66pt] (0.5,2)--(1,2);
\draw[slate,line width=.66pt] (1,-2)--(1,-1.5);
\draw[slate,line width=.66pt] (1,-2)--(1.5,-2);
\draw[slate,line width=.66pt] (1,-0.5)--(1,0);
\draw[slate,line width=.66pt] (1,0)--(1,0.5);
\draw[slate,line width=.66pt] (1,0)--(1.5,0);
\draw[slate,line width=.66pt] (1,1.5)--(1,2);
\draw[slate,line width=.66pt] (1,2)--(1.5,2);
\draw[slate,line width=.66pt] (1.5,-2)--(2,-2);
\draw[slate,line width=.66pt] (1.5,-1)--(2,-1);
\draw[slate,line width=.66pt] (1.5,0)--(2,0);
\draw[slate,line width=.66pt] (1.5,1)--(2,1);
\draw[slate,line width=.66pt] (1.5,2)--(2,2);
\draw[slate,line width=.66pt] (2,-2)--(2,-1.5);
\draw[slate,line width=.66pt] (2,-1.5)--(2,-1);
\draw[slate,line width=.66pt] (2,-1)--(2,-0.5);
\draw[slate,line width=.66pt] (2,-0.5)--(2,0);
\draw[slate,line width=.66pt] (2,0)--(2,0.5);
\draw[slate,line width=.66pt] (2,0.5)--(2,1);
\draw[slate,line width=.66pt] (2,1)--(2,1.5);
\draw[slate,line width=.66pt] (2,1.5)--(2,2);
\fill[slate] (-2,-2) circle[radius=1.15pt];
\fill[slate] (-2,-1.5) circle[radius=1.15pt];
\fill[slate] (-2,-1) circle[radius=1.15pt];
\fill[slate] (-2,-0.5) circle[radius=1.15pt];
\fill[slate] (-2,0) circle[radius=1.15pt];
\fill[slate] (-2,0.5) circle[radius=1.15pt];
\fill[slate] (-2,1) circle[radius=1.15pt];
\fill[slate] (-2,1.5) circle[radius=1.15pt];
\fill[slate] (-2,2) circle[radius=1.15pt];
\fill[slate] (-1.5,-2) circle[radius=1.15pt];
\fill[slate] (-1.5,-1) circle[radius=1.15pt];
\fill[slate] (-1.5,0) circle[radius=1.15pt];
\fill[slate] (-1.5,1) circle[radius=1.15pt];
\fill[slate] (-1.5,2) circle[radius=1.15pt];
\fill[slate] (-1,-2) circle[radius=1.15pt];
\fill[slate] (-1,-1.5) circle[radius=1.15pt];
\fill[slate] (-1,-0.5) circle[radius=1.15pt];
\fill[slate] (-1,0) circle[radius=1.15pt];
\fill[slate] (-1,0.5) circle[radius=1.15pt];
\fill[slate] (-1,1.5) circle[radius=1.15pt];
\fill[slate] (-1,2) circle[radius=1.15pt];
\fill[slate] (-0.5,-2) circle[radius=1.15pt];
\fill[slate] (-0.5,-1) circle[radius=1.15pt];
\fill[sea] (-0.5,1) circle[radius=1.15pt];
\fill[slate] (-0.5,2) circle[radius=1.15pt];
\fill[slate] (0,-2) circle[radius=1.15pt];
\fill[slate] (0,-1.5) circle[radius=1.15pt];
\fill[slate] (0,-1) circle[radius=1.15pt];
\fill[slate] (0,1.5) circle[radius=1.15pt];
\fill[slate] (0,2) circle[radius=1.15pt];
\fill[slate] (0.5,-2) circle[radius=1.15pt];
\fill[slate] (0.5,-1) circle[radius=1.15pt];
\fill[coral] (0.5,1) circle[radius=1.15pt];
\fill[slate] (0.5,2) circle[radius=1.15pt];
\fill[slate] (1,-2) circle[radius=1.15pt];
\fill[slate] (1,-1.5) circle[radius=1.15pt];
\fill[slate] (1,-0.5) circle[radius=1.15pt];
\fill[slate] (1,0) circle[radius=1.15pt];
\fill[slate] (1,0.5) circle[radius=1.15pt];
\fill[slate] (1,1.5) circle[radius=1.15pt];
\fill[slate] (1,2) circle[radius=1.15pt];
\fill[slate] (1.5,-2) circle[radius=1.15pt];
\fill[slate] (1.5,-1) circle[radius=1.15pt];
\fill[slate] (1.5,0) circle[radius=1.15pt];
\fill[slate] (1.5,1) circle[radius=1.15pt];
\fill[slate] (1.5,2) circle[radius=1.15pt];
\fill[slate] (2,-2) circle[radius=1.15pt];
\fill[slate] (2,-1.5) circle[radius=1.15pt];
\fill[slate] (2,-1) circle[radius=1.15pt];
\fill[slate] (2,-0.5) circle[radius=1.15pt];
\fill[slate] (2,0) circle[radius=1.15pt];
\fill[slate] (2,0.5) circle[radius=1.15pt];
\fill[slate] (2,1) circle[radius=1.15pt];
\fill[slate] (2,1.5) circle[radius=1.15pt];
\fill[slate] (2,2) circle[radius=1.15pt];
\draw[fill=white,draw=ink,line width=.9pt](0,1) circle[radius=2.35pt];
\node[ink,below=2.7pt] at (0,-2) {$h=1/2$\enspace$\cdot$\enspace three components};
\end{scope}
\begin{scope}[shift={(10.24cm,0)},x=1.03cm,y=1.03cm]
\fill[fog!55] (-2,-2) rectangle (2,2);
\draw[slate,line width=.66pt] (-2,-2)--(-2,-1.75);
\draw[slate,line width=.66pt] (-2,-2)--(-1.75,-2);
\draw[slate,line width=.66pt] (-2,-1.75)--(-2,-1.5);
\draw[slate,line width=.66pt] (-2,-1.5)--(-2,-1.25);
\draw[slate,line width=.66pt] (-2,-1.5)--(-1.75,-1.5);
\draw[slate,line width=.66pt] (-2,-1.25)--(-2,-1);
\draw[slate,line width=.66pt] (-2,-1)--(-2,-0.75);
\draw[slate,line width=.66pt] (-2,-1)--(-1.75,-1);
\draw[slate,line width=.66pt] (-2,-0.75)--(-2,-0.5);
\draw[slate,line width=.66pt] (-2,-0.5)--(-2,-0.25);
\draw[slate,line width=.66pt] (-2,-0.5)--(-1.75,-0.5);
\draw[slate,line width=.66pt] (-2,-0.25)--(-2,0);
\draw[slate,line width=.66pt] (-2,0)--(-2,0.25);
\draw[slate,line width=.66pt] (-2,0)--(-1.75,0);
\draw[slate,line width=.66pt] (-2,0.25)--(-2,0.5);
\draw[slate,line width=.66pt] (-2,0.5)--(-2,0.75);
\draw[slate,line width=.66pt] (-2,0.5)--(-1.75,0.5);
\draw[slate,line width=.66pt] (-2,0.75)--(-2,1);
\draw[slate,line width=.66pt] (-2,1)--(-2,1.25);
\draw[slate,line width=.66pt] (-2,1)--(-1.75,1);
\draw[slate,line width=.66pt] (-2,1.25)--(-2,1.5);
\draw[slate,line width=.66pt] (-2,1.5)--(-2,1.75);
\draw[slate,line width=.66pt] (-2,1.5)--(-1.75,1.5);
\draw[slate,line width=.66pt] (-2,1.75)--(-2,2);
\draw[slate,line width=.66pt] (-2,2)--(-1.75,2);
\draw[slate,line width=.66pt] (-1.75,-2)--(-1.5,-2);
\draw[slate,line width=.66pt] (-1.75,-1)--(-1.5,-1);
\draw[slate,line width=.66pt] (-1.75,0)--(-1.5,0);
\draw[slate,line width=.66pt] (-1.75,1)--(-1.5,1);
\draw[slate,line width=.66pt] (-1.75,2)--(-1.5,2);
\draw[slate,line width=.66pt] (-1.5,-2)--(-1.5,-1.75);
\draw[slate,line width=.66pt] (-1.5,-2)--(-1.25,-2);
\draw[slate,line width=.66pt] (-1.5,-1.25)--(-1.5,-1);
\draw[slate,line width=.66pt] (-1.5,-1)--(-1.5,-0.75);
\draw[slate,line width=.66pt] (-1.5,-0.25)--(-1.5,0);
\draw[slate,line width=.66pt] (-1.5,0)--(-1.5,0.25);
\draw[slate,line width=.66pt] (-1.5,0)--(-1.25,0);
\draw[slate,line width=.66pt] (-1.5,0.75)--(-1.5,1);
\draw[slate,line width=.66pt] (-1.5,1)--(-1.5,1.25);
\draw[slate,line width=.66pt] (-1.5,1.75)--(-1.5,2);
\draw[slate,line width=.66pt] (-1.5,2)--(-1.25,2);
\draw[slate,line width=.66pt] (-1.25,-2)--(-1,-2);
\draw[slate,line width=.66pt] (-1.25,-1.5)--(-1,-1.5);
\draw[slate,line width=.66pt] (-1.25,-0.5)--(-1,-0.5);
\draw[slate,line width=.66pt] (-1.25,0)--(-1,0);
\draw[slate,line width=.66pt] (-1.25,0.5)--(-1,0.5);
\draw[slate,line width=.66pt] (-1.25,1.5)--(-1,1.5);
\draw[slate,line width=.66pt] (-1.25,2)--(-1,2);
\draw[slate,line width=.66pt] (-1,-2)--(-1,-1.75);
\draw[slate,line width=.66pt] (-1,-2)--(-0.75,-2);
\draw[slate,line width=.66pt] (-1,-1.75)--(-1,-1.5);
\draw[slate,line width=.66pt] (-1,-1.5)--(-0.75,-1.5);
\draw[slate,line width=.66pt] (-1,-0.5)--(-1,-0.25);
\draw[slate,line width=.66pt] (-1,-0.25)--(-1,0);
\draw[slate,line width=.66pt] (-1,0)--(-1,0.25);
\draw[slate,line width=.66pt] (-1,0.25)--(-1,0.5);
\draw[slate,line width=.66pt] (-1,1.5)--(-1,1.75);
\draw[slate,line width=.66pt] (-1,1.5)--(-0.75,1.5);
\draw[slate,line width=.66pt] (-1,1.75)--(-1,2);
\draw[slate,line width=.66pt] (-1,2)--(-0.75,2);
\draw[slate,line width=.66pt] (-0.75,-2)--(-0.5,-2);
\draw[slate,line width=.66pt] (-0.75,2)--(-0.5,2);
\draw[slate,line width=.66pt] (-0.5,-2)--(-0.5,-1.75);
\draw[slate,line width=.66pt] (-0.5,-2)--(-0.25,-2);
\draw[slate,line width=.66pt] (-0.5,-1.25)--(-0.5,-1);
\draw[slate,line width=.66pt] (-0.5,-1)--(-0.25,-1);
\draw[sea,line width=1.15pt] (-0.5,1)--(-0.5,1.25);
\draw[sea,line width=1.15pt] (-0.5,1)--(-0.25,1);
\draw[slate,line width=.66pt] (-0.5,1.75)--(-0.5,2);
\draw[slate,line width=.66pt] (-0.5,2)--(-0.25,2);
\draw[slate,line width=.66pt] (-0.25,-2)--(0,-2);
\draw[slate,line width=.66pt] (-0.25,-1.5)--(0,-1.5);
\draw[slate,line width=.66pt] (-0.25,-1)--(0,-1);
\draw[sea,line width=1.15pt] (-0.25,1)--(0,1);
\draw[slate,line width=.66pt] (-0.25,1.5)--(0,1.5);
\draw[slate,line width=.66pt] (-0.25,2)--(0,2);
\draw[slate,line width=.66pt] (0,-2)--(0,-1.75);
\draw[slate,line width=.66pt] (0,-2)--(0.25,-2);
\draw[slate,line width=.66pt] (0,-1.75)--(0,-1.5);
\draw[slate,line width=.66pt] (0,-1.5)--(0,-1.25);
\draw[slate,line width=.66pt] (0,-1.5)--(0.25,-1.5);
\draw[slate,line width=.66pt] (0,-1.25)--(0,-1);
\draw[slate,line width=.66pt] (0,-1)--(0.25,-1);
\draw[slate,line width=.66pt] (0,1)--(0,1.25);
\draw[coral,line width=1.15pt] (0,1)--(0.25,1);
\draw[slate,line width=.66pt] (0,1.25)--(0,1.5);
\draw[slate,line width=.66pt] (0,1.5)--(0,1.75);
\draw[slate,line width=.66pt] (0,1.5)--(0.25,1.5);
\draw[slate,line width=.66pt] (0,1.75)--(0,2);
\draw[slate,line width=.66pt] (0,2)--(0.25,2);
\draw[slate,line width=.66pt] (0.25,-2)--(0.5,-2);
\draw[slate,line width=.66pt] (0.25,-1)--(0.5,-1);
\draw[coral,line width=1.15pt] (0.25,1)--(0.5,1);
\draw[slate,line width=.66pt] (0.25,2)--(0.5,2);
\draw[slate,line width=.66pt] (0.5,-2)--(0.5,-1.75);
\draw[slate,line width=.66pt] (0.5,-2)--(0.75,-2);
\draw[slate,line width=.66pt] (0.5,-1.25)--(0.5,-1);
\draw[coral,line width=1.15pt] (0.5,1)--(0.5,1.25);
\draw[slate,line width=.66pt] (0.5,1.75)--(0.5,2);
\draw[slate,line width=.66pt] (0.5,2)--(0.75,2);
\draw[slate,line width=.66pt] (0.75,-2)--(1,-2);
\draw[slate,line width=.66pt] (0.75,-1.5)--(1,-1.5);
\draw[slate,line width=.66pt] (0.75,1.5)--(1,1.5);
\draw[slate,line width=.66pt] (0.75,2)--(1,2);
\draw[slate,line width=.66pt] (1,-2)--(1,-1.75);
\draw[slate,line width=.66pt] (1,-2)--(1.25,-2);
\draw[slate,line width=.66pt] (1,-1.75)--(1,-1.5);
\draw[slate,line width=.66pt] (1,-1.5)--(1.25,-1.5);
\draw[slate,line width=.66pt] (1,-0.5)--(1,-0.25);
\draw[slate,line width=.66pt] (1,-0.5)--(1.25,-0.5);
\draw[slate,line width=.66pt] (1,-0.25)--(1,0);
\draw[slate,line width=.66pt] (1,0)--(1,0.25);
\draw[slate,line width=.66pt] (1,0)--(1.25,0);
\draw[slate,line width=.66pt] (1,0.25)--(1,0.5);
\draw[slate,line width=.66pt] (1,0.5)--(1.25,0.5);
\draw[slate,line width=.66pt] (1,1.5)--(1,1.75);
\draw[slate,line width=.66pt] (1,1.5)--(1.25,1.5);
\draw[slate,line width=.66pt] (1,1.75)--(1,2);
\draw[slate,line width=.66pt] (1,2)--(1.25,2);
\draw[slate,line width=.66pt] (1.25,-2)--(1.5,-2);
\draw[slate,line width=.66pt] (1.25,0)--(1.5,0);
\draw[slate,line width=.66pt] (1.25,2)--(1.5,2);
\draw[slate,line width=.66pt] (1.5,-2)--(1.5,-1.75);
\draw[slate,line width=.66pt] (1.5,-2)--(1.75,-2);
\draw[slate,line width=.66pt] (1.5,-1.25)--(1.5,-1);
\draw[slate,line width=.66pt] (1.5,-1)--(1.5,-0.75);
\draw[slate,line width=.66pt] (1.5,-1)--(1.75,-1);
\draw[slate,line width=.66pt] (1.5,-0.25)--(1.5,0);
\draw[slate,line width=.66pt] (1.5,0)--(1.5,0.25);
\draw[slate,line width=.66pt] (1.5,0)--(1.75,0);
\draw[slate,line width=.66pt] (1.5,0.75)--(1.5,1);
\draw[slate,line width=.66pt] (1.5,1)--(1.5,1.25);
\draw[slate,line width=.66pt] (1.5,1)--(1.75,1);
\draw[slate,line width=.66pt] (1.5,1.75)--(1.5,2);
\draw[slate,line width=.66pt] (1.5,2)--(1.75,2);
\draw[slate,line width=.66pt] (1.75,-2)--(2,-2);
\draw[slate,line width=.66pt] (1.75,-1.5)--(2,-1.5);
\draw[slate,line width=.66pt] (1.75,-1)--(2,-1);
\draw[slate,line width=.66pt] (1.75,-0.5)--(2,-0.5);
\draw[slate,line width=.66pt] (1.75,0)--(2,0);
\draw[slate,line width=.66pt] (1.75,0.5)--(2,0.5);
\draw[slate,line width=.66pt] (1.75,1)--(2,1);
\draw[slate,line width=.66pt] (1.75,1.5)--(2,1.5);
\draw[slate,line width=.66pt] (1.75,2)--(2,2);
\draw[slate,line width=.66pt] (2,-2)--(2,-1.75);
\draw[slate,line width=.66pt] (2,-1.75)--(2,-1.5);
\draw[slate,line width=.66pt] (2,-1.5)--(2,-1.25);
\draw[slate,line width=.66pt] (2,-1.25)--(2,-1);
\draw[slate,line width=.66pt] (2,-1)--(2,-0.75);
\draw[slate,line width=.66pt] (2,-0.75)--(2,-0.5);
\draw[slate,line width=.66pt] (2,-0.5)--(2,-0.25);
\draw[slate,line width=.66pt] (2,-0.25)--(2,0);
\draw[slate,line width=.66pt] (2,0)--(2,0.25);
\draw[slate,line width=.66pt] (2,0.25)--(2,0.5);
\draw[slate,line width=.66pt] (2,0.5)--(2,0.75);
\draw[slate,line width=.66pt] (2,0.75)--(2,1);
\draw[slate,line width=.66pt] (2,1)--(2,1.25);
\draw[slate,line width=.66pt] (2,1.25)--(2,1.5);
\draw[slate,line width=.66pt] (2,1.5)--(2,1.75);
\draw[slate,line width=.66pt] (2,1.75)--(2,2);
\fill[slate] (-2,-2) circle[radius=.81pt];
\fill[slate] (-2,-1.75) circle[radius=.81pt];
\fill[slate] (-2,-1.5) circle[radius=.81pt];
\fill[slate] (-2,-1.25) circle[radius=.81pt];
\fill[slate] (-2,-1) circle[radius=.81pt];
\fill[slate] (-2,-0.75) circle[radius=.81pt];
\fill[slate] (-2,-0.5) circle[radius=.81pt];
\fill[slate] (-2,-0.25) circle[radius=.81pt];
\fill[slate] (-2,0) circle[radius=.81pt];
\fill[slate] (-2,0.25) circle[radius=.81pt];
\fill[slate] (-2,0.5) circle[radius=.81pt];
\fill[slate] (-2,0.75) circle[radius=.81pt];
\fill[slate] (-2,1) circle[radius=.81pt];
\fill[slate] (-2,1.25) circle[radius=.81pt];
\fill[slate] (-2,1.5) circle[radius=.81pt];
\fill[slate] (-2,1.75) circle[radius=.81pt];
\fill[slate] (-2,2) circle[radius=.81pt];
\fill[slate] (-1.75,-2) circle[radius=.81pt];
\fill[slate] (-1.75,-1.5) circle[radius=.81pt];
\fill[slate] (-1.75,-1) circle[radius=.81pt];
\fill[slate] (-1.75,-0.5) circle[radius=.81pt];
\fill[slate] (-1.75,0) circle[radius=.81pt];
\fill[slate] (-1.75,0.5) circle[radius=.81pt];
\fill[slate] (-1.75,1) circle[radius=.81pt];
\fill[slate] (-1.75,1.5) circle[radius=.81pt];
\fill[slate] (-1.75,2) circle[radius=.81pt];
\fill[slate] (-1.5,-2) circle[radius=.81pt];
\fill[slate] (-1.5,-1.75) circle[radius=.81pt];
\fill[slate] (-1.5,-1.25) circle[radius=.81pt];
\fill[slate] (-1.5,-1) circle[radius=.81pt];
\fill[slate] (-1.5,-0.75) circle[radius=.81pt];
\fill[slate] (-1.5,-0.25) circle[radius=.81pt];
\fill[slate] (-1.5,0) circle[radius=.81pt];
\fill[slate] (-1.5,0.25) circle[radius=.81pt];
\fill[slate] (-1.5,0.75) circle[radius=.81pt];
\fill[slate] (-1.5,1) circle[radius=.81pt];
\fill[slate] (-1.5,1.25) circle[radius=.81pt];
\fill[slate] (-1.5,1.75) circle[radius=.81pt];
\fill[slate] (-1.5,2) circle[radius=.81pt];
\fill[slate] (-1.25,-2) circle[radius=.81pt];
\fill[slate] (-1.25,-1.5) circle[radius=.81pt];
\fill[slate] (-1.25,-0.5) circle[radius=.81pt];
\fill[slate] (-1.25,0) circle[radius=.81pt];
\fill[slate] (-1.25,0.5) circle[radius=.81pt];
\fill[slate] (-1.25,1.5) circle[radius=.81pt];
\fill[slate] (-1.25,2) circle[radius=.81pt];
\fill[slate] (-1,-2) circle[radius=.81pt];
\fill[slate] (-1,-1.75) circle[radius=.81pt];
\fill[slate] (-1,-1.5) circle[radius=.81pt];
\fill[slate] (-1,-0.5) circle[radius=.81pt];
\fill[slate] (-1,-0.25) circle[radius=.81pt];
\fill[slate] (-1,0) circle[radius=.81pt];
\fill[slate] (-1,0.25) circle[radius=.81pt];
\fill[slate] (-1,0.5) circle[radius=.81pt];
\fill[slate] (-1,1.5) circle[radius=.81pt];
\fill[slate] (-1,1.75) circle[radius=.81pt];
\fill[slate] (-1,2) circle[radius=.81pt];
\fill[slate] (-0.75,-2) circle[radius=.81pt];
\fill[slate] (-0.75,-1.5) circle[radius=.81pt];
\fill[slate] (-0.75,1.5) circle[radius=.81pt];
\fill[slate] (-0.75,2) circle[radius=.81pt];
\fill[slate] (-0.5,-2) circle[radius=.81pt];
\fill[slate] (-0.5,-1.75) circle[radius=.81pt];
\fill[slate] (-0.5,-1.25) circle[radius=.81pt];
\fill[slate] (-0.5,-1) circle[radius=.81pt];
\fill[sea] (-0.5,1) circle[radius=.81pt];
\fill[sea] (-0.5,1.25) circle[radius=.81pt];
\fill[slate] (-0.5,1.75) circle[radius=.81pt];
\fill[slate] (-0.5,2) circle[radius=.81pt];
\fill[slate] (-0.25,-2) circle[radius=.81pt];
\fill[slate] (-0.25,-1.5) circle[radius=.81pt];
\fill[slate] (-0.25,-1) circle[radius=.81pt];
\fill[sea] (-0.25,1) circle[radius=.81pt];
\fill[slate] (-0.25,1.5) circle[radius=.81pt];
\fill[slate] (-0.25,2) circle[radius=.81pt];
\fill[slate] (0,-2) circle[radius=.81pt];
\fill[slate] (0,-1.75) circle[radius=.81pt];
\fill[slate] (0,-1.5) circle[radius=.81pt];
\fill[slate] (0,-1.25) circle[radius=.81pt];
\fill[slate] (0,-1) circle[radius=.81pt];
\fill[slate] (0,1.25) circle[radius=.81pt];
\fill[slate] (0,1.5) circle[radius=.81pt];
\fill[slate] (0,1.75) circle[radius=.81pt];
\fill[slate] (0,2) circle[radius=.81pt];
\fill[slate] (0.25,-2) circle[radius=.81pt];
\fill[slate] (0.25,-1.5) circle[radius=.81pt];
\fill[slate] (0.25,-1) circle[radius=.81pt];
\fill[coral] (0.25,1) circle[radius=.81pt];
\fill[slate] (0.25,1.5) circle[radius=.81pt];
\fill[slate] (0.25,2) circle[radius=.81pt];
\fill[slate] (0.5,-2) circle[radius=.81pt];
\fill[slate] (0.5,-1.75) circle[radius=.81pt];
\fill[slate] (0.5,-1.25) circle[radius=.81pt];
\fill[slate] (0.5,-1) circle[radius=.81pt];
\fill[coral] (0.5,1) circle[radius=.81pt];
\fill[coral] (0.5,1.25) circle[radius=.81pt];
\fill[slate] (0.5,1.75) circle[radius=.81pt];
\fill[slate] (0.5,2) circle[radius=.81pt];
\fill[slate] (0.75,-2) circle[radius=.81pt];
\fill[slate] (0.75,-1.5) circle[radius=.81pt];
\fill[slate] (0.75,1.5) circle[radius=.81pt];
\fill[slate] (0.75,2) circle[radius=.81pt];
\fill[slate] (1,-2) circle[radius=.81pt];
\fill[slate] (1,-1.75) circle[radius=.81pt];
\fill[slate] (1,-1.5) circle[radius=.81pt];
\fill[slate] (1,-0.5) circle[radius=.81pt];
\fill[slate] (1,-0.25) circle[radius=.81pt];
\fill[slate] (1,0) circle[radius=.81pt];
\fill[slate] (1,0.25) circle[radius=.81pt];
\fill[slate] (1,0.5) circle[radius=.81pt];
\fill[slate] (1,1.5) circle[radius=.81pt];
\fill[slate] (1,1.75) circle[radius=.81pt];
\fill[slate] (1,2) circle[radius=.81pt];
\fill[slate] (1.25,-2) circle[radius=.81pt];
\fill[slate] (1.25,-1.5) circle[radius=.81pt];
\fill[slate] (1.25,-0.5) circle[radius=.81pt];
\fill[slate] (1.25,0) circle[radius=.81pt];
\fill[slate] (1.25,0.5) circle[radius=.81pt];
\fill[slate] (1.25,1.5) circle[radius=.81pt];
\fill[slate] (1.25,2) circle[radius=.81pt];
\fill[slate] (1.5,-2) circle[radius=.81pt];
\fill[slate] (1.5,-1.75) circle[radius=.81pt];
\fill[slate] (1.5,-1.25) circle[radius=.81pt];
\fill[slate] (1.5,-1) circle[radius=.81pt];
\fill[slate] (1.5,-0.75) circle[radius=.81pt];
\fill[slate] (1.5,-0.25) circle[radius=.81pt];
\fill[slate] (1.5,0) circle[radius=.81pt];
\fill[slate] (1.5,0.25) circle[radius=.81pt];
\fill[slate] (1.5,0.75) circle[radius=.81pt];
\fill[slate] (1.5,1) circle[radius=.81pt];
\fill[slate] (1.5,1.25) circle[radius=.81pt];
\fill[slate] (1.5,1.75) circle[radius=.81pt];
\fill[slate] (1.5,2) circle[radius=.81pt];
\fill[slate] (1.75,-2) circle[radius=.81pt];
\fill[slate] (1.75,-1.5) circle[radius=.81pt];
\fill[slate] (1.75,-1) circle[radius=.81pt];
\fill[slate] (1.75,-0.5) circle[radius=.81pt];
\fill[slate] (1.75,0) circle[radius=.81pt];
\fill[slate] (1.75,0.5) circle[radius=.81pt];
\fill[slate] (1.75,1) circle[radius=.81pt];
\fill[slate] (1.75,1.5) circle[radius=.81pt];
\fill[slate] (1.75,2) circle[radius=.81pt];
\fill[slate] (2,-2) circle[radius=.81pt];
\fill[slate] (2,-1.75) circle[radius=.81pt];
\fill[slate] (2,-1.5) circle[radius=.81pt];
\fill[slate] (2,-1.25) circle[radius=.81pt];
\fill[slate] (2,-1) circle[radius=.81pt];
\fill[slate] (2,-0.75) circle[radius=.81pt];
\fill[slate] (2,-0.5) circle[radius=.81pt];
\fill[slate] (2,-0.25) circle[radius=.81pt];
\fill[slate] (2,0) circle[radius=.81pt];
\fill[slate] (2,0.25) circle[radius=.81pt];
\fill[slate] (2,0.5) circle[radius=.81pt];
\fill[slate] (2,0.75) circle[radius=.81pt];
\fill[slate] (2,1) circle[radius=.81pt];
\fill[slate] (2,1.25) circle[radius=.81pt];
\fill[slate] (2,1.5) circle[radius=.81pt];
\fill[slate] (2,1.75) circle[radius=.81pt];
\fill[slate] (2,2) circle[radius=.81pt];
\draw[fill=white,draw=ink,line width=.9pt](0,1) circle[radius=2.35pt];
\node[ink,below=2.7pt] at (0,-2) {$h=1/4$\enspace$\cdot$\enspace three components};
\end{scope}
\end{tikzpicture}

%% file: fig-turns.tex
\begin{tikzpicture}[font=\small\sffamily,line cap=round,line join=round]
\begin{scope}[x=3.18cm,y=3.18cm]
 \clip (-1.04,.55) rectangle (1.04,1.78);
 \fill[fog] (-1.04,.55) rectangle (1.04,1.78);
 \fill[ice] (-1,.55) rectangle (1,1);
 \foreach \s in {-1,1}{
  \fill[ice] (\s*.5,.5) rectangle (\s*1.5,1.5);
  \fill[ice] (\s*.25,1.25) rectangle (\s*.75,1.75);
  \fill[ice] (\s*.125,1.125) rectangle (\s*.375,1.375);
  \fill[ice] (\s*.3125,1.0625) rectangle (\s*.4375,1.1875);
  \fill[ice] (\s*.40625,1.15625) rectangle (\s*.46875,1.21875);
  \draw[sea,densely dashed,line width=.6pt] (0,1)--(0,1.78);
  \draw[coral,line width=1.35pt] (0,1)--(\s*.5,1)--(\s*.5,1.25)
   --(\s*.375,1.25)--(\s*.375,1.1875)--(\s*.40625,1.1875)
   --(\s*.40625,1.203125)--(\s*.3984375,1.203125);
  \filldraw[fill=ink,draw=white,line width=.35pt] (\s*.4,1.2) circle[radius=2pt];
 }
 \filldraw[fill=coral,draw=white,line width=.4pt] (0,1) circle[radius=2.2pt];
 \node[ink] at (0,.79) {root};
 \node[ink] at (-.80,1.14) {$B$};
 \node[ink] at (.80,1.14) {$A$};
 \node[ink] at (-.5,1.54) {$c^{-\infty}$};
 \node[ink] at (.5,1.54) {$c^{+\infty}$};
 \draw[ink,thin] (.18,.945) rectangle (.71,1.31);
\end{scope}
\draw[draw=thin] (-3.3072,1.749) rectangle (3.3072,5.6604);
\draw[draw=thin,densely dashed] (2.2578,4.1658)--(4.08,5.6604)
 (2.2578,3.0051)--(4.08,1.749);
\begin{scope}[shift={(4.08,1.749)},x=10.717cm,y=10.717cm]
\begin{scope}[shift={(-.18,-.945)}]
 \clip (.18,.945) rectangle (.71,1.31);
 \fill[fog] (.18,.945) rectangle (.71,1.31);
 \fill[ice] (.18,.945) rectangle (.71,1);
 \fill[ice] (.5,.945) rectangle (.71,1.31);
 \fill[ice] (.25,1.25) rectangle (.71,1.31);
 \fill[ice] (.18,1.125) rectangle (.375,1.31);
 \fill[ice] (.3125,1.0625) rectangle (.4375,1.1875);
 \fill[ice] (.40625,1.15625) rectangle (.46875,1.21875);
 \draw[coral,line width=1.3pt] (.18,1)--(.5,1)--(.5,1.25)--(.375,1.25)
     --(.375,1.1875)--(.40625,1.1875)--(.40625,1.203125)
     --(.3984375,1.203125)--(.3984375,1.19921875)--(.400390625,1.19921875);
 \foreach \x/\y/\u/\v in {.27/1/.39/1,.5/1.03/.5/1.14,.48/1.25/.424/1.25,
   .375/1.24/.375/1.205,.376/1.1875/.403/1.1875}
   \draw[coral,line width=1.2pt,-{Stealth[length=4pt,width=5pt]}] (\x,\y)--(\u,\v);
 \node[ink] at (.564,1.108) {$A$};
 \node[ink] at (.44,1.28) {$AB$};
 \node[ink] at (.274,1.213) {$ABA^{-1}$};
 \node[ink] at (.393,1.146) {$c$};
 \filldraw[fill=ink,draw=white,line width=.35pt] (.4,1.2) circle[radius=2pt];
\end{scope}
\end{scope}
\draw[draw=thin] (4.08,1.749) rectangle (9.76,5.6604);
\end{tikzpicture}

%% file: governance.tex
\midtitle{Scope of the construction}
{\small The author has previously described the recursive centers, the
finite deletion and area formulas, and examples of coincident and
distinct word limits. We derive them here from Section~\ref{sec:geometry}.
The additional question is how many prime ends land at each point
and how to recover that number from the complement. The accompanying
provenance statement records the earlier accounts.\par}
\midtitle{Contributions and scope of review}
{\small Mingli Yuan developed the dyadic construction and proposed
studying its intrinsic hyperbolic geometry and the dual role of the
complement. He has checked and understood the original construction.
The new proofs await full human review. OpenAI Codex developed
mathematical arguments, checked examples, prepared the diagrams from
the defining coordinates and drafted the English text. The text is
primarily AI-generated. The arguments have not been formally verified.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.\par}